%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,includefoot,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,tabularx,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,100}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksdepth=2,linktoc=all]{hyperref}
\hypersetup{pdftitle={The third Brauer--Thrall conjecture over arbitrary fields.
 Maximal families of indecomposable modules and their direct sums}}
\setlist[enumerate]{label=(\roman*),leftmargin=2.3em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.65em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\el}{endol}
\DeclareMathOperator{\Filt}{Filt}
\DeclareMathOperator{\ind}{ind}
\newcommand{\ord}{\mathcal O}
\newcommand{\ideal}{\mathcal I}
\newcommand{\KK}{k(t)}
\newcommand{\cf}{\mathrm{cf}}
\newcommand{\tens}{\otimes_k}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\FF}{\mathbb F}
\newcommand{\equivto}{\;\Longleftrightarrow\;}
\makeatletter
\renewcommand*\l@section[2]{\vskip .35em\@dottedtocline{1}{0em}{2em}{#1}{#2}}
\makeatother
\usepackage{paperstyle}
\title{\vspace{-1.3em}\LARGE The third Brauer--Thrall conjecture\\
over arbitrary fields\\[.25em]
\large Maximal families of indecomposable modules and their direct sums}
\author{Claude Fable 5.2, GPT-6.2 Astra, GPT-6.3 Astra\\ Tomoya Kobayashi}
\date{\vspace{-1em}\small December 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a finite-dimensional algebra of infinite representation
type over an arbitrary field has, in every infinite dimension, as many
isomorphism classes of indecomposable modules as there are isomorphism
classes of modules of that dimension, namely the cardinality of the
field raised to the power of the dimension. In particular, Simson's
conjectures $1_\infty$ and $2_\infty$ on large indecomposable modules
hold for finite-dimensional algebras. The modules are built from one
finite-dimensional module over the extension of the algebra to a
rational function field in one variable, by letting the variable act
through modules over a localization of the polynomial ring. We show
that, modulo maps factoring through direct sums of copies of a
fixed finite module, every homomorphism between two modules built in
this way satisfies one polynomial equation in two variables. We
choose these parameter modules with marked subspaces so that the
solutions are multiplications by functions of the parameter. This
describes all homomorphisms between arbitrary direct sums of the
resulting family, modulo maps factoring through direct sums of copies
of the fixed finite module. Taking a Leavitt algebra as coefficient algebra, we obtain
indecomposable modules whose finite direct powers become isomorphic
exactly beyond a prescribed threshold and with a prescribed period.
With coefficients in a discrete valuation ring we obtain, in
infinite dimensions at least the cardinality of the field, maximal families with
local endomorphism rings. Over imperfect fields the existence of the
initial module rests on a criterion for finite representation type over separably
closed fields, following Tang. Whether every such algebra has maximal families
with local endomorphism rings in smaller dimensions over imperfect
fields remains open.
\end{abstract}
\begingroup\small
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup
\clearpage
\input{introduction}
\input{parameter}
\input{control}
\input{separation}
\input{sums}
\input{powers}

\input{local}
\input{jets}
\input{perfect}
\input{uniform}
\input{questions}
\clearpage
\appendix
\input{finite}
\input{slots}
\input{covers}
\input{descent}
\input{mixed}
\input{verification}
\input{references}

\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

Let $k$ be a field and let $A$ be a finite-dimensional $k$-algebra of
infinite representation type, so that $A$ has infinitely many
isomorphism classes of finite-dimensional indecomposable modules.
For an infinite cardinal $\kappa$, a module of dimension $\kappa$ is
given by the action of a basis of $A$ on a space with a basis of
size $\kappa$, so there are at most $|k|^\kappa$ isomorphism classes
of $A$-modules of dimension $\kappa$. We prove that the indecomposable
modules alone attain this bound, over every field and in every infinite
dimension (Theorem~\ref{thm:count}). In particular $A$ has
indecomposable modules of every infinite dimension, so the conjecture
that Iovanov \cite[\S6.1]{Iov} calls the third Brauer--Thrall
conjecture holds. Simson's Conjectures $1_\infty$ and $2_\infty$
\cite[pp.~96--97]{Sim03} also hold for finite-dimensional algebras
over any field (Corollary~\ref{cor:simson}). The modules are
constructed together with a description of all homomorphisms between
arbitrary direct sums of them, modulo maps factoring through direct
sums of copies of a fixed finite module (Theorem~\ref{thm:sums}). With other coefficient algebras
the same construction gives indecomposables with prescribed behaviour
of direct powers (Theorem~\ref{thm:powers}). With coefficients in a
discrete valuation ring it gives, in every infinite dimension
$\kappa\ge|k|$,
$|k|^\kappa$ pairwise nonisomorphic indecomposables of dimension
$\kappa$ with local endomorphism rings (Theorem~\ref{thm:local}).

\subsection{The Brauer--Thrall conjectures and large indecomposable modules}

The first Brauer--Thrall conjecture asserts that an algebra whose
finite-dimensional indecomposables have bounded dimension has finite
representation type. Roiter proved it for finite-dimensional algebras
over any field \cite{Roi68}, and Auslander proved it for Artin rings,
with length in place of dimension \cite{Aus74}; see also
\cite[Corollary 7.32]{RS}. The second conjecture asserts that,
over an infinite field, an algebra of infinite representation type has
infinitely many indecomposables in each of infinitely many finite
dimensions. Over algebraically closed fields it was proved by Bautista
\cite{Bau85}, using Bongartz's results in \cite{Bon85}; for its history
see \cite[\S5.1]{Bongartz}. Tang proved it over arbitrary infinite fields
\cite[Theorem 1.2]{Tang}.

Infinite representation type is also detected by infinite-dimensional
modules. If an Artin algebra has finite representation type, every
module is a direct sum of finitely generated indecomposable modules
\cite[Corollary 4.4]{RT75} (see also \cite[Corollary 4.8]{Aus74}).
Conversely, Auslander showed that an Artin algebra whose indecomposable
modules are all finitely generated has finite representation type
\cite{Aus76}. Thus every finite-dimensional algebra of infinite
representation type has an indecomposable module of infinite dimension,
and one asks how large such modules can be and how many there are.

Simson stated two conjectures on this question for rings
\cite[pp.~96--97]{Sim03}. Conjecture $1_\infty$ asserts that a right
Artinian or right Noetherian ring that is not right pure semisimple has,
for every infinite cardinal $\lambda$, an indecomposable module of
cardinality at least $\lambda$. Conjecture $2_\infty$ asserts that such a
ring has a strictly increasing sequence of infinite cardinals
$\lambda_n$ such that the set of isomorphism classes of indecomposable
modules of cardinality $\lambda_n$ has cardinality greater than
$\lambda_n$. A finite-dimensional algebra is right pure semisimple if
and only if it has finite representation type \cite[p.~96]{Sim03}.
Iovanov \cite[\S6.1, Conjecture 6.1]{Iov} states the version for
finite-dimensional algebras of infinite representation type, the
existence of indecomposable modules of dimension at least $\lambda$
for every cardinal $\lambda$, and calls it the third Brauer--Thrall
conjecture, with reference to Simson's question.

Ringel showed that the category of all modules over a connected tame
hereditary algebra contains a full exact subcategory equivalent to the
category of all modules over some wild hereditary algebra
\cite{Rin79}, so these algebras have
arbitrarily large indecomposable modules \cite[\S6.1]{Iov}. For the
Kronecker algebra over an arbitrary field and every infinite $\kappa$,
G\"obel and Simson \cite{GS} constructed $2^\kappa$
representations of dimension $\kappa$, indexed by the subsets of
$\kappa$. Their endomorphism rings are $k$, and there are nonzero
homomorphisms only in the directions given by inclusion of the subsets
\cite[Theorem 5.6]{Eno}. Over an
algebraically closed field, Enomoto constructed a representation
embedding into $\operatorname{Mod}A$ that commutes with direct sums and
filtered colimits and preserves infinite dimensions
\cite[Theorem A]{Eno}. He obtained, for every infinite $\kappa$, a family
of $2^\kappa$ indecomposables of dimension $\kappa$ whose endomorphism
rings have residue field $k$ and nilpotent radicals
\cite[Corollary 1.1]{Eno}.

\subsection{Main results}

Throughout, $k$ is an arbitrary field and $A$ is a finite-dimensional
$k$-algebra. A \emph{finite} module is one of finite dimension over its
ground field, and for a field extension $E/k$ we write $A_E=E\tens A$.
The remaining conventions are collected at the end of this
introduction.

\begin{mainthm}[Maximal cardinality]\label{thm:count}
Suppose $A$ has infinite representation type. For every infinite cardinal
$\kappa$,
\[
 \#\{\,[M]\mid M\ \text{indecomposable over }A,\ \dim_k M=\kappa\,\}
       =|k|^\kappa .
\]
The same formula holds for right modules.
\end{mainthm}

The upper bound $|k|^\kappa$ counts all modules of dimension $\kappa$,
so Theorem~\ref{thm:count} is an exact count; the proof is in
Section~\ref{sec:sums}. We call a family of $|k|^\kappa$ pairwise
nonisomorphic indecomposable modules of dimension $\kappa$ a
\emph{maximal family}. By the upper bound there are no more
isomorphism classes of modules of dimension $\kappa$.
Corollary~\ref{cor:simson} deduces Simson's Conjectures $1_\infty$ and
$2_\infty$ from Theorem~\ref{thm:count}, for left and for right
modules. Over an imperfect field the proof uses
Theorem~\ref{thm:layer} of Appendix~\ref{sec:finite}
(Section~\ref{sec:intro-comparison}).

The modules of Theorem~\ref{thm:count} come from a single construction
that also describes all homomorphisms between their direct sums up to
a nilpotent ideal. For a ring $S$ write $J(S)$ for its Jacobson radical
and $\ell_A$ for length as an $A$-module. For a finite $A$-module
$W_0$, let $\Add W_0$ be the class of direct summands of arbitrary
direct sums of copies of $W_0$. Let $[\Add W_0]$ be the ideal of the
category of $A$-modules consisting of the homomorphisms that factor
through a module in $\Add W_0$. For an ideal $\ideal$ and modules
$M,N$ we write $\ideal(M,N)$ for its component.
For a set $I$ and a ring $S$, let $\Mat^{\cf}_I(S)$ be the ring of square
matrices indexed by $I$ over $S$ with finitely many nonzero entries in
each column. Write $\KK$ for the rational function field. For a
nonzero $c\in k[t]$ and $R=k[t,1/c]$, an $R$-order in a
finite-dimensional division algebra $\Delta$ over $\KK=\operatorname{Frac}R$
is a unital $R$-subalgebra of $\Delta$ that is finite over $R$ and spans
$\Delta$ over $\KK$.

\begin{mainthm}[Homomorphisms between direct sums]\label{thm:sums}
Under the hypotheses of Theorem~\ref{thm:count} there are
a nonzero $c\in k[t]$, an order $\ord$ over $R=k[t,1/c]$ in a
finite-dimensional division algebra over $\KK$, and a finite $A$-module
$W_0$ with the following properties. Put $h=1+\ell_A W_0$.
For every infinite cardinal $\kappa$ and every nonzero unital $k$-algebra
$B$ of dimension at most $\kappa$, there are pairwise nonisomorphic modules
$M_f$, indexed by the functions $f\colon\kappa\to k$, of dimension $\kappa$.
For arbitrary sets $I_f$ put $M=\bigoplus_f M_f^{(I_f)}$. Then
\begin{equation}\label{eq:realization}
 \frac{\End_A M}{\ideal(M,M)}
 \ \cong\ \prod_{f\,:\, I_f\ne\varnothing}
       \Mat^{\cf}_{I_f}(\ord\tens B),
 \qquad \ideal=[\Add W_0],\qquad \ideal^h=0
\end{equation}
on the full subcategory of these sums. The isomorphisms are compatible
with rectangular matrices of maps. On each $M_f$ the copy $1\otimes B$
lifts to a unital $B$-action commuting with $A$.

For $B=k$, $\ideal(M,M)=J(\End_A M)$ for every sum.
The $M_f$ are then indecomposable and their multiplicities in arbitrary
sums are unique. In general $M_f$ is indecomposable precisely when
$\ord\tens B$ has no idempotents other than $0$ and $1$.
\end{mainthm}

With $B=k$ the modules $M_f$ give the lower bound in
Theorem~\ref{thm:count}, since there are $|k|^\kappa$ functions
$f\colon\kappa\to k$. We call $f$ the \emph{label} of $M_f$ and $|I_f|$
its \emph{multiplicity} in $M$. For fixed $\kappa$ and $B$, the
full subcategory in Theorem~\ref{thm:sums} has as objects the sums $M$
for all choices of the sets $I_f$. Compatibility with rectangular matrices means that for
a second sum $N=\bigoplus_f M_f^{(I'_f)}$ the quotient
$\Hom_A(M,N)/\ideal(M,N)$ is identified with the product over $f$ of
the $I'_f\times I_f$ matrices over $\ord\tens B$ with finitely many
nonzero entries in each column, and that composition of maps
corresponds to multiplication of matrices. The relation $\ideal^h=0$
means that a composite of $h$ maps between such sums, each factoring
through $\Add W_0$, is zero. On the category of all $A$-modules the
ideal $\ideal$ contains $1_{W_0}$. Thus Theorem~\ref{thm:sums}
determines every homomorphism between arbitrary direct sums of the
$M_f$ up to the nilpotent ideal $[\Add W_0]$, which is fixed before
$\kappa$ and $B$ are chosen.

For $B=k$ each $\End_AM_f/J(\End_AM_f)$ is isomorphic to $\ord$. The
order $\ord$ is not a division ring (Section~\ref{sec:control}, after
\eqref{eq:order}), so these endomorphism rings are not local. The
direct summands of sums of the $M_f$ correspond to families of
projective right $\ord\tens B$-modules
(Corollary~\ref{cor:projectives}), and Question~\ref{q:order} asks
when one can take $\ord=R$. The integer $h$ is at most the least
dimension $r$ of a moving module (Definition~\ref{def:moving} and
Proposition~\ref{prop:factor}), and $r$ is bounded by a function of
$\dim_kA$ alone (Theorem~\ref{thm:uniform}).

Taking for $B$ a Leavitt algebra (Section~\ref{sec:powers}) gives the
following theorem.

\begin{mainthm}[Prescribed direct powers]\label{thm:powers}
For every $\kappa$ as in Theorem~\ref{thm:count}, and every pair of integers
$m\ge2$, $d\ge1$, there are $|k|^\kappa$ pairwise nonisomorphic
indecomposables $M$ of dimension $\kappa$ for which
\[
 M^{\oplus a}\cong M^{\oplus b}
 \equivto a\ge m\ \text{ and }\ d\mid(b-a)
 \qquad(1\le a<b<\infty).
\]
Their endomorphism radicals have $h$-th power zero. Two arbitrary sums
from this family are isomorphic precisely when, at each label, the
multiplicities agree or are both finite, at least $m$, and congruent
modulo $d$.
\end{mainthm}

For every ring that is not right pure semisimple, Simson showed that
there are two nonisomorphic modules each isomorphic to a direct summand
of the other, two nonisomorphic modules $U,V$ with
$U^{\oplus2}\cong V^{\oplus2}$, and a module $U$ and an integer $q\ge2$
with $U^{\oplus a}\cong U^{\oplus b}$ exactly when $a\equiv b\pmod q$
\cite[Theorem 2.2]{Sim03}. Modules with the last property occur among
the modules of Brenner and Ringel \cite[\S1, (vi)]{BR}. In these
periodicity statements the relation holds from one copy on, so
$U\cong U^{\oplus(1+q)}$ and $U$ is decomposable.
Theorem~\ref{thm:powers} prescribes both the threshold and the period
with indecomposable modules. With $m=d=2$ it gives negative answers to
the first two of Kaplansky's test problems as stated in
\cite[p.~3, (I) and (II)]{AGS}, for $A$-modules of every infinite
dimension (Remark~\ref{rem:kaplansky}).

\begin{mainthm}[Local family]\label{thm:local}
Under the same hypothesis on $A$, for infinite $\kappa\ge |k|$ one can
attain the bound in Theorem~\ref{thm:count} with local endomorphism rings.
They all map onto a common local algebra finite free over a discrete
valuation ring, with kernel of $h$-th power zero. Their residue
division algebra is finite-dimensional over $k$ and independent of
$\kappa$. Their Jacobson radicals are not nilpotent.
\end{mainthm}

The hypothesis $\kappa\ge|k|$ comes from the coefficient ring used in
Section~\ref{sec:local}, a discrete valuation ring of dimension $|k|$
over an infinite field $k$. For finite $k$ it holds for every infinite
$\kappa$. For perfect $k$, Theorem~\ref{thm:perfect} gives, for every
infinite $\kappa$, $|k|^\kappa$ indecomposables of dimension $\kappa$
with local endomorphism rings. Their residue division algebras split
over one finite Galois extension of $k$ of degree $d$, and the radical
of the endomorphism ring of every finite direct sum of them has
$d\max(30,4\dim_kA)$-th power zero. The remaining case, an imperfect
field and $\kappa<|k|$, is Question~\ref{q:local}.

The construction also gives results on finite-dimensional modules. By
Corollary~\ref{cor:endol}, $A$ has infinitely many finite indecomposables
of one endolength, and hence a generic module by \cite[9.6,
Theorem]{CB92} (Corollary~\ref{cor:generic}); both statements also
follow from \cite[Theorem 1.3]{Tang}. Theorem~\ref{thm:jets} gives, for
infinite $k$, positive integers $a,b$ and a vector $\mathbf v$ such
that for every $N\ge1$ there are exactly $|k|$ isomorphism classes of
indecomposables $X$ with
$(\dim_kX,\el_AX,[X]_{\rm comp})=(aN,bN,N\mathbf v)$, where
$\el_A$ is the endolength and $[X]_{\rm comp}$ the vector of composition
multiplicities. One can choose $|k|$ sequences $(X_N)$ of such modules
along which the Loewy length of $\End_AX_N$ is at least $N$ and the
residue division algebra of $\End_AX_N$ does not depend on $N$. Over a
finite field $\Fq$ the same theorem gives, for a constant $C$, all
large $\ell$ in an arithmetic progression and every $N$, at least
$(q^\ell-Cq^{\ell/2})/(C\ell)$ classes in dimension $\ell N$ times a
fixed integer, with endomorphism residue field $\FF_{q^\ell}$. This
lower bound grows with $\ell$ and does not depend on $N$. Finally,
Theorem~\ref{thm:uniform} gives a total recursive function of $n=\dim_kA$
that bounds, for every field and every algebra of dimension $n$, the
least moving dimension in infinite type, and the number and dimensions
of the indecomposables in finite type. For fixed $n$, infinite
representation type is defined by one existential first-order formula
in the structure constants. Theorem~\ref{thm:uniform-perfect} bounds
the degree $d$ of Theorem~\ref{thm:perfect} over all perfect fields,
and the constants of Theorem~\ref{thm:jets} over all finite fields, by
a recursive function of $\dim_kA$.

\subsection{Obstructions to descent and to counting}

Over an algebraically closed field, Bongartz's representation embedding
gives a functor on finite $k[T]$-modules that is tensoring with a
bimodule free of finite rank over $k[T]$ \cite[Theorem 6(i)]{Bongartz},
and Enomoto's embedding \cite[Theorem A]{Eno} reaches modules of
infinite dimension. Over an arbitrary field $k$ one may apply these
results to $A_{\bar k}$ and try to descend. If $k$ is perfect, the
bimodule of Enomoto's embedding descends to a finite Galois extension
of $k$ (Section~\ref{sec:perfect}). Over an imperfect field the purely
inseparable part of the descent remains
(Section~\ref{sec:questions}).
Example~\ref{ex:inseparable} gives a $k$-algebra of finite
representation type that acquires infinite type after a purely
inseparable extension of $k$. For the separable closure $s=k^{\rm sep}$,
on the other hand, finite type of $A_s$ implies finite type of $A$, and
infinitely many isomorphism classes in one finite dimension over $A_s$
give a moving module over $\KK$ (Theorem~\ref{thm:finiteinput} and
Proposition~\ref{prop:parameter}). Our proof therefore starts over
$k^{\rm sep}$, and the infinite-dimensional modules of
Theorems~\ref{thm:count}--\ref{thm:local} are constructed over $k$
itself from one moving module over $\KK$.

The second obstruction is the count. If $|k|\le2^\kappa$, for instance
if $k$ is finite or $\kappa\ge|k|$, then $|k|^\kappa=2^\kappa$. If
$|k|>2^\kappa$, then $|k|^\kappa\ge|k|>2^\kappa$. The families of
\cite[Theorem 5.6 and Corollary 1.1]{Eno} are indexed by subsets of
$\kappa$ and have $2^\kappa$ members. When $|k|>2^\kappa$ a family
indexed by subsets therefore cannot attain the bound of
Theorem~\ref{thm:count}, however the embedding is obtained. Our
families are indexed by functions $f\colon\kappa\to k$, and the
scalars $f(j)$ enter through one of the marked subspaces of
Section~\ref{sec:separation} (Lemma~\ref{lem:marks}).

\subsection{The idea of the proof}

We describe the construction for $A=k[X,Y]/(X,Y)^2$
(Example~\ref{ex:two}) and indicate what changes in general.

\emph{A moving module and its constant radical image.} Put $K=\KK$. On
$V=K^2$ let $X(a,b)=(0,a)$ and $Y(a,b)=(0,ta)$. This module is
\emph{moving} in the sense of Definition~\ref{def:moving}: for independent
variables $x,y$, the modules $V(x)$ and $V(y)$ are not isomorphic over
$k(x,y)$. Its dimension $2$ is the least possible, since $X$ and $Y$
annihilate every one-dimensional module. Over a purely transcendental
extension in finitely many variables every finite module is either
constant, that is, extended from $k$, or moving
(Lemma~\ref{lem:constant}). Hence every module of dimension less than
the least moving dimension $r$ is constant. In particular the image of
the radical of $\End_{A_K}V$ is constant. In the example it is the
second coordinate, a copy of the simple module $W_0=k$.

\emph{Every map satisfies a polynomial equation in two variables.} For a
$k[t]$-module $U$, that is, a $k$-space with an operator $S$, let
$T(U)=U^{2}$ with $X(a,b)=(0,a)$ and $Y(a,b)=(0,Sa)$. Every
$A$-homomorphism $T(U)\to T(U')$ has the form
\[
 (a,b)\longmapsto(ua,\,va+ub),\qquad S'u=uS,
\]
with $v$ an arbitrary $k$-linear map. The maps with $u=0$ form the ideal
$[\Add W_0]$, whose square is zero. If $x$ acts on $\Hom_k(U,U')$ by
composition with $S'$ on the left and $y$ by composition with $S$ on the
right, the remaining entry satisfies $(x-y)u=0$. In general the same
construction $T(U)=U^r$ uses the action matrices of a moving module of
least dimension, for modules $U$ over $R=k[t,1/c]$. The maps that factor through $\Add W_0$ are exactly
those with image in $W_0\tens U'$, and they form an ideal with $h$-th
power zero (Proposition~\ref{prop:factor}). After deleting the rows of
$W_0$, the remaining entries of every $A$-map satisfy $P(x,y)u=0$ for one
nonzero polynomial $P$ with $P(t,t)=0$, all of whose irreducible factors
involve both variables (Proposition~\ref{prop:polynomial}).

\emph{Parameter modules on which the solutions are multiplications.} In
the example the problem is now to find $k[t]$-modules $U_f$ whose
$k[t]$-linear maps, that is, the solutions of $(x-y)u=0$, are zero
between different labels and are the multiplications by $R$ at each
label. Let
$L$ be a space of dimension $\kappa$ with basis $(e_j)_{j<\kappa}$ and
put $H=L\oplus L$. For each $f$ we mark the two axes, the diagonal,
five subspaces of the first axis given by Corner's proposition
\cite[p.~56]{Corner}, and the graph of $e_j\mapsto f(j)e_j$. A
$k$-linear map $H\to H$ respecting these marks for $f$ and $g$ is zero
if $f\ne g$ and a scalar if $f=g$ (Section~\ref{sec:separation}). Over $R$ we
add the graph of multiplication by $t$ between the two summands of
$R\tens H$. Choose distinct irreducible polynomials $p_i$, one for each
mark. The parameter module $U_f$ is spanned over $R$ by $R\tens H$ and
the vectors of the $i$-th mark multiplied by powers of $1/p_i$
(equation~\eqref{eq:Uf}). The $p_i$ are chosen so that every
irreducible factor $Q$ of $P$ has a zero $(\alpha,\beta)$ with
$p_i(\beta)=0$ and $c(\alpha)\prod_{j\ne i}p_j(\alpha)\ne0$
(Lemma~\ref{lem:primes}). Every solution of $P(x,y)u=0$ then carries
each mark into the corresponding mark, and the solutions are zero
between different labels and the multiplications by $R\tens B$ at one
label (Proposition~\ref{prop:separation}). Section~\ref{sec:sums}
assembles these facts into Theorem~\ref{thm:sums}.

\emph{Existence of a moving module.} By
Proposition~\ref{prop:parameter}, a moving module over $\KK$ exists as
soon as $A_s$ has infinitely many isomorphism classes of modules in
one finite dimension for some separable extension $s/k$. For perfect
$k$ one takes $s=\bar k$ and \cite[Theorem 6(i)]{Bongartz}. For
imperfect $k$ one takes $s=k^{\rm sep}$ and Theorem~\ref{thm:layer} of
Appendix~\ref{sec:finite}.

\subsection{Comparison with earlier results}\label{sec:intro-comparison}

Table~\ref{tab:comparison} places the hypotheses and conclusions of the
closest earlier results next to those of this paper. Here $\kappa$ is
an infinite cardinal and all modules are indecomposable.

\begin{table}[!ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}
 >{\raggedright\arraybackslash}p{0.2\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Result & Hypotheses & Conclusion\\
\midrule
\multicolumn{3}{@{}l}{\emph{Modules of infinite dimension}}\\
\cite{GS}, as formulated in \cite[Theorem 5.6]{Eno} & Kronecker
 algebra, any $k$ &
 $2^\kappa$ representations of dimension $\kappa$ with endomorphism
 ring $k$, indexed by subsets of $\kappa$\\
\cite[Theorem A and Corollary 1.1]{Eno} & $k$ algebraically closed &
 representation embedding commuting with direct sums and filtered
 colimits; $2^\kappa$ modules of dimension $\kappa$ with residue field
 $k$ and $J^n=0$, $n\le\max(30,4\dim_kA)$\\
Theorems \ref{thm:count} and \ref{thm:sums} & any $k$ &
 $|k|^\kappa$ modules of dimension $\kappa$; all maps between all sums
 modulo $[\Add W_0]$ as in~\eqref{eq:realization}; $\End/J\cong\ord$\\
Theorem~\ref{thm:local} & any $k$, $\kappa\ge|k|$ &
 $|k|^\kappa$ modules with local endomorphism rings, residue division
 algebra finite over $k$, radical not nilpotent\\
Theorem~\ref{thm:perfect} & $k$ perfect &
 $|k|^\kappa$ modules with local endomorphism rings, residues split
 over a Galois extension of degree $d$; $J^{d\max(30,4\dim_kA)}=0$ on
 finite sums\\
\midrule
\multicolumn{3}{@{}l}{\emph{Finite-dimensional modules}}\\
\cite{Smalo} & Artin algebra &
 an infinite number $\mu$ of modules of one length implies $\mu$ of
 them in infinitely many lengths\\
\cite[Theorem 7.34]{RS}, due to Smal\o\ & $k$ infinite &
 infinitely many in dimension $d$ implies infinitely many in each
 dimension $nd$\\
\cite[Definition 1.7 and Theorem 1.8]{BPS} & $k$ perfect &
 infinitely many of endolength $d_i$ for a strictly increasing sequence
 $(d_i)$\\
\cite[Corollary 8.6]{Tang} & $k$ infinite, infinitely many of one
 endolength & for each $n$, $|k|$ modules with
 $an\le\el\le\dim\le a'n$ for constants $a,a'$\\
Theorem~\ref{thm:jets}(i) & $k$ infinite & for each $N$, exactly $|k|$
 modules with dimension $aN$, endolength $bN$, composition vector
 $N\mathbf v$; $|k|$ sequences $(X_N)$ with Loewy length of
 $\End_AX_N$ at least $N$ and residue division algebra independent
 of $N$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Bounds in terms of the algebra}}\\
\cite[Lemma 3.2]{Kasjan} & $k$ algebraically closed, any $A$ &
 finite type finitely axiomatizable for fixed $\dim_kA$; in finite
 type, number and dimensions of indecomposables bounded by functions
 of $\dim_kA$\\
\cite[Theorem 6(ii)]{Bongartz} & $k$ algebraically closed, $A$ basic &
 embedding by a bimodule of rank at most $\max(30,4\dim_kA)$\\
Theorem~\ref{thm:uniform} & any $k$, any $A$ & a recursive function of
 $\dim_kA$ bounding number and dimensions of indecomposables in finite
 type and $r\ge h$ in infinite type; infinite type defined by one
 existential formula; no explicit estimate\\
\bottomrule
\end{tabularx}
\caption{Hypotheses and conclusions of earlier results and of this
paper. The algebra $A$ has infinite representation type unless the row
says otherwise. For \cite{Tang} we state the case of a field; there the
field is the residue field of a commutative local Artin ring.}
\label{tab:comparison}
\end{table}

When $\kappa\ge|k|$, Enomoto's $2^\kappa$ modules of dimension
$\kappa$ over an algebraically closed field already attain the bound
$|k|^\kappa$. The proof of Theorem~\ref{thm:perfect} combines Enomoto's
embedding and its nilpotence bound with the Kronecker representations
of Lemma~\ref{lem:kronecker}, which for $|k|\ge\kappa$ are indexed by
functions rather than subsets.

Gregory and Prest call a representation embedding controlled when the
homomorphisms between images are the images of homomorphisms plus maps
factoring through a fixed class of modules, the latter lying in the
radical \cite[\S4, before Remark 4.1]{GP}. Theorem~\ref{thm:sums}
assumes that $A$ has infinite representation type. Its conclusion
concerns the full subcategory of the sums of the $M_f$: the fixed class
is $\Add W_0$, and the quotient by $[\Add W_0]$ is a product of
column-finite matrix rings over $\ord\tens B$. Tang characterized
finite representation type of Artin algebras by a bound on the Loewy
lengths of the endomorphism rings of the finite indecomposables
\cite[Theorem 1.1]{TangLL}; along the sequences of
Theorem~\ref{thm:jets} these Loewy lengths grow at least linearly.
Bergman determined the monoid of finitely generated projectives over a
Leavitt algebra over a field \cite[Theorem 6.1]{Bergman}; the proof of
Theorem~\ref{thm:powers} needs the threshold and the period over
$\ord\tens B$ (Lemmas~\ref{lem:threshold} and~\ref{lem:period}). Two
methods are taken from earlier work. Corner's five subspaces
\cite[p.~56]{Corner} give the scalar endomorphisms in
Section~\ref{sec:separation}. Elements of a completion of $k[t]$ were
used as coefficients in realization problems by Brenner and Ringel
\cite[Proposition 1 and its proof]{BR}, and Section~\ref{sec:local}
substitutes $p(\beta)$ into series of this kind, for an irreducible
polynomial $p$ and suitable roots $\beta$ of $P(x,Y)$ in $Y$.

\emph{Dependence on Tang's work.} Over an imperfect field the proof of
Theorem~\ref{thm:count} uses Theorem~\ref{thm:layer} of
Appendix~\ref{sec:finite}: over a separably closed field, an algebra
with only finitely many indecomposables in each finite dimension has
finite representation type. This is the field case of
\cite[Theorem 1.4]{Tang}, and we use its contrapositive, which gives
infinitely many indecomposables in one finite dimension over $k^{\rm
sep}$ also when $k^{\rm sep}$ is not algebraically closed. The subspace
theorem (Theorem~\ref{thm:subspace} of Appendix~\ref{sec:finite}),
which is the field case of \cite[Theorem 4.2 and Lemma 4.3]{Tang}, and
the reduction of Theorem~\ref{thm:layer} to it are due to Tang.
Appendices~\ref{sec:finite}, \ref{sec:slots}, \ref{sec:descent}
and~\ref{sec:mixed} follow \cite[Sections~3--6]{Tang}, with changes in
the normalization, in the treatment of division corners
(Theorem~\ref{thm:division} of Appendix~\ref{sec:descent}, proved
through the separated sources of Proposition~\ref{prop:sources} in
Appendix~\ref{sec:covers}) and in the final quadratic case.
Appendix~\ref{sec:covers} proves, by finite covers, the algebraically
closed case of the subspace theorem (Theorem~\ref{thm:closed} of
Appendix~\ref{sec:covers}), which Appendix~\ref{sec:descent} uses.
This case is equivalent to the contrapositive of an assertion of
\cite[Lemma~3.7]{Tang}. Over a perfect field the appendices are not
needed (proof of Theorem~\ref{thm:finiteinput}).

\subsection{Limits and open questions}

Section~\ref{sec:questions} treats local endomorphism rings over an
imperfect field in dimension $\kappa<|k|$, the case left open by
Theorems~\ref{thm:local} and~\ref{thm:perfect} (Question~\ref{q:local}).
By Corollary~\ref{cor:torsion}, the construction of
Section~\ref{sec:local} gives modules of dimension below $|k|$ with
local endomorphism rings only from parameter modules that are not
torsion-free, and no module $T(U)$ of uncountable dimension below $|k|$
has a local endomorphism ring. The endomorphism rings of the modules
$T(R[1/p]/R)$ of dimension $\aleph_0$ are not determined. If $A$ maps onto
$k[X,Y]/(X,Y)^2$, then $A$ has maximal families with local
endomorphism rings in every infinite dimension, over every field
(Proposition~\ref{prop:square-zero}). Simson's conjectures for Artin
algebras that are not algebras over a field and for right Artinian
rings are Question~\ref{q:artin}. Right Noetherian rings are not
treated here. Questions~\ref{q:explicit} and~\ref{q:order} ask for an
explicit bound in Theorem~\ref{thm:uniform} and for the algebras with
$\ord=R$.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:parameter} passes from infinite representation type to
a moving module over $\KK$ (Theorem~\ref{thm:finiteinput}) and derives
Corollaries~\ref{cor:endol} and~\ref{cor:generic}.
Section~\ref{sec:control} shows that the maps factoring through
$\Add W_0$ form a nilpotent ideal and derives the polynomial relation,
and Section~\ref{sec:separation} solves it on the parameter modules. Section~\ref{sec:sums} proves
Theorems~\ref{thm:sums} and~\ref{thm:count}, deduces Simson's
conjectures (Corollary~\ref{cor:simson}), describes the direct summands
of the sums (Corollary~\ref{cor:projectives}) and gives maximal
families with prescribed behaviour of the endomorphism radicals
(Corollary~\ref{cor:radbehaviour} and Example~\ref{ex:index}).
Sections~\ref{sec:powers} and~\ref{sec:local} prove
Theorems~\ref{thm:powers} and~\ref{thm:local}.
Section~\ref{sec:jets} constructs finite-dimensional indecomposables in
arithmetic progressions, Section~\ref{sec:perfect} gives local
endomorphism rings in every infinite dimension over perfect fields, and
Section~\ref{sec:uniform} gives the bounds in terms of $\dim_kA$.
Section~\ref{sec:questions} treats local endomorphism rings in
dimension below $|k|$, including the maximal families of
Proposition~\ref{prop:square-zero}, and states the open questions.
Appendix~\ref{sec:finite} reduces Theorem~\ref{thm:layer} to the
subspace theorem. Appendix~\ref{sec:slots} orders the slots and chooses
the ties, Appendix~\ref{sec:covers} treats the algebraically closed
case through finite covers, Appendix~\ref{sec:descent} treats matched
types and division corners, and Appendix~\ref{sec:mixed} completes the
mixed case of the subspace theorem. Appendix~\ref{sec:verification}
states which parts of the paper have been checked by machine, read
independently or tested by computation.

\medskip\noindent\textbf{Conventions and notation.}
We work in ZFC. Throughout, $k$ is a field and $A$ is a
finite-dimensional associative unital $k$-algebra on which $k$ acts
centrally. Modules are unital left modules unless specified otherwise.
A finite module is one of finite dimension over its ground field.
Indecomposable modules are nonzero. The algebra $A$ has infinite
representation type if it has infinitely many isomorphism classes of
finite indecomposable modules. For a field extension $E/k$ we write
$A_E=E\tens A$.

%% file: parameter.tex
\section{From infinite representation type to a moving module}\label{sec:parameter}

Recall that $A_E=E\tens A$ for a field extension $E/k$.
A finite $A_E$-module is \emph{constant} if it is obtained by
extension of scalars from $k$.
\begin{definition}\label{def:moving}
Let $\mathbf t$ be a nonempty finite tuple of indeterminates. A finite
$A_{k(\mathbf t)}$-module $V$ is \emph{moving} if
$V(\mathbf x)\not\cong V(\mathbf y)$ over $k(\mathbf x,\mathbf y)$
for two independent copies of the tuple. We use $r$ for the least
dimension of such a module in one variable, when one exists.
\end{definition}

\begin{lemma}\label{lem:constant}
Over a purely transcendental extension in finitely many variables a
finite module is either constant or moving. If it is moving, there is
a moving module of the same dimension in one variable.
\end{lemma}
\begin{proof}
We first show that extension of scalars from $k$ to $k(t)$ preserves
Hom spaces, radicals and indecomposability of finite modules.
Finite Hom spaces commute with field extension by the matrix equations
for a homomorphism. A finite division $k$-algebra stays a division
algebra over $k(t)$, since the result is a central localization of a
polynomial ring without zero divisors and is finite-dimensional over
$k(t)$. Thus the radical of a finite algebra commutes with this extension
by nilpotence and the matrix description of the semisimple quotient.
Iterating over the variables, finite indecomposables remain
indecomposable over a purely transcendental extension in finitely
many variables.

Let $V$ be a finite $A_{k(\mathbf t)}$-module, and suppose that
$V(\mathbf x)\cong V(\mathbf y)$; we show that $V$ is constant.
Specialize
$\mathbf y$ to a tuple in a finite extension $E/k$, keeping all
denominators and the determinant of an isomorphism nonzero as
functions of $\mathbf x$.
This is possible over the infinite algebraic closure by retaining one
nonzero coefficient of each of finitely many polynomials. If $U$ is
the specialized module, restriction to $k(\mathbf x)$ gives
\[
 V(\mathbf x)^{\oplus [E:k]}
   \cong (\operatorname{Res}_{E/k}U)_{k(\mathbf x)}.
\]
By Krull--Schmidt and the first paragraph, every indecomposable
summand of the right-hand side is obtained from an indecomposable
$A$-module by extension of scalars. Hence each summand on the left is
constant, and so is $V$.

Now suppose that $V(\mathbf x)\not\cong V(\mathbf y)$. We construct a
moving module of the same dimension in one variable by substituting
powers of one variable for the variables. The $A$-maps
$V(\mathbf y)\to V(\mathbf x)$ are the solutions of a linear system
over $k(\mathbf x,\mathbf y)$. Fix a maximal nonzero minor of its
coefficient matrix, allowing the empty minor. Where this minor and the
denominators do not vanish, Gaussian elimination gives a basis
$\varphi_1,\dots,\varphi_q$ of the solution space. Regard
$\det(\lambda_1\varphi_1+\dots+\lambda_q\varphi_q)$ as a polynomial in
new indeterminates $\lambda_j$. It is identically zero, since
otherwise it would be nonzero at some values of the $\lambda_j$ in the
infinite field $k(\mathbf x,\mathbf y)$, giving an isomorphism. This
identity survives every substitution preserving the pivot and
denominators, and after such a substitution the $\varphi_j$ still span
the solutions. Substitute $x_i=x^{N^{i-1}}$, $y_i=y^{N^{i-1}}$ for $N$ larger than
every individual degree in the finite list of polynomials to be kept
nonzero. Base-$N$ expansion prevents collisions of monomials. This
produces the required one-parameter module, even over a finite field.
\end{proof}

\begin{proposition}\label{prop:parameter}
Suppose that for a separable extension $s/k$ some fixed finite dimension
contains infinitely many isomorphism classes over $A_s$. Then $A$ admits
a moving module over $\KK$.
\end{proposition}
\begin{proof}
We find a finite separable extension $L$ of a purely transcendental
extension $F$ of $k$ and a finite $A_L$-module whose restriction to
$A_F$ is moving.
Use the affine representation scheme of that dimension, given by the
multiplication table and unit of $A$. Choose a minimal $k$-closed subset
$Y$ containing infinitely many isomorphism classes of $s$-points.
It exists by Noetherianity and is irreducible. Give it the reduced
structure. Every nonempty $k$-open subset retains infinitely many classes.
For $C=k[Y]$ and $L=\operatorname{Frac} C$ we have an injection
$C\hookrightarrow\prod_{z\in Y(s)}s$ by evaluation.

In characteristic $p>0$ the map
$C\tens k^{1/p}\to\prod_{z\in Y(s)}(s\tens k^{1/p})$
is still injective. Indeed one can express any given tensor using
finitely many linearly independent elements of $k^{1/p}$ and test
its coefficients separately. Each target factor is reduced by
separability, so $L\tens k^{1/p}$ is reduced. Thus $L/k$ admits a
separating transcendence basis \cite[Tag 030W and its proof]{Stacks}.
This also holds in characteristic zero. Write $L/F$ finite separable
with $F=k(\mathbf t)$, where the tuple is nonempty because $Y(s)$
is infinite.

Let $X$ be the generic representation over $L$, and let
$\operatorname{Res}_{L/F}X$ be the $A_F$-module obtained by
restriction. Suppose that $\operatorname{Res}_{L/F}X$ were constant,
say $\operatorname{Res}_{L/F}X\cong(U_0)_F$ for a finite $A$-module
$U_0$. Then separability would give a splitting
$X\to (U_0)_L\to X$ with composite $1_X$. Indeed multiplication after
extension of a restriction is split using the separability idempotent.
Clearing the denominators of both maps gives the splitting over a
nonempty open subset of $Y$. Every representation there over $s$ is a
summand of $(U_0)_s$, contradicting Krull--Schmidt and minimality.
Hence $\operatorname{Res}_{L/F}X$ is not constant. By
Lemma~\ref{lem:constant} it is moving, and the same lemma gives a
moving module of the same dimension in one variable, that is, over
$\KK$.
\end{proof}

\begin{theorem}[Infinitely many indecomposables in one dimension over $k^{\rm sep}$]\label{thm:finiteinput}
If $A$ has infinite representation type, then $A_{k^{\rm sep}}$ has
infinitely many indecomposables in some fixed finite dimension.
Consequently $r$ exists.
\end{theorem}
\begin{proof}
Put $s=k^{\rm sep}$. We first show that $A_s$ has infinite type.
If $A_s$ had finite type, an additive generator
$G$ would be defined over some finite separable $L/k$ in $s$.
For every finite $A$-module $U$, membership of $1_{U_L}$ in the image of
\[
 \Hom_{A_L}(G_L,U_L)\otimes_L\Hom_{A_L}(U_L,G_L)
       \longrightarrow \End_{A_L} U_L
\]
can be tested after extending to $s$. Hence $U_L\in\add G_L$.
After restriction to $k$, a linear functional $L\to k$ taking $1$ to
$1$ splits off $U$. Thus every finite indecomposable $A$-module is a
summand of a finite direct sum of copies of the restriction of $G_L$
to $k$. By Krull--Schmidt it is
isomorphic to one of the finitely many indecomposable summands of this
finite module, so $A$ would have finite type.

For the representation-infinite $A_s$, apply
Theorem~\ref{thm:layer} in Appendix~\ref{sec:finite}. If $k$ is perfect one may skip all the
appendices. Indeed $s$ is then algebraically closed, and by
\cite[Theorem 6(i)]{Bongartz} tensoring with a bimodule free of finite
rank on the right sends the pairwise distinct one-dimensional
$s[t]$-modules to pairwise nonisomorphic indecomposables of a fixed
dimension. In both cases
Proposition~\ref{prop:parameter} applies.
\end{proof}

Write $\el_A X=\ell_{\End_A X}X$ for a finite module $X$, with the
endomorphism ring acting by evaluation, and call it the
\emph{endolength} of $X$. Corollaries~\ref{cor:endol}
and~\ref{cor:generic} below also follow from \cite[Theorem 1.3]{Tang}.

\begin{corollary}\label{cor:endol}
There are infinitely many finite indecomposable $A$-modules of one
endolength if $A$ has infinite representation type.
\end{corollary}
\begin{proof}
Let $n$ be a dimension in which $A_s$, for $s=k^{\rm sep}$, has
infinitely many indecomposables (Theorem~\ref{thm:finiteinput}). We
show that the restrictions to $A$ of forms of these modules over
finite separable extensions of $k$ have infinitely many pairwise
nonisomorphic indecomposable summands, each of endolength at most $n$.
For each of these modules $X$ choose a finite separable extension
$L/k$ inside $s$ and an $A_L$-module $X_L$ with $(X_L)_s\cong X$.
The restriction of $X_L$ to $A$ has endolength at most $n$ because
every submodule for its full endomorphism ring is an $L$-subspace.
This bound passes to summands, since for an idempotent $e$ of a ring
$H$ the exact functor $e(-)$ takes simples to simples or zero over
$eHe$. If only finitely many indecomposables occurred this way,
their extensions to $s$ would contain all the original modules as
summands by separability, which is impossible. Since only $n$
endolengths are possible, infinitely many of these summands have the
same endolength.
\end{proof}

A \emph{generic} module \cite{CB92} is an indecomposable module of infinite
length that has finite length over its endomorphism ring.

\begin{corollary}\label{cor:generic}
If $A$ has infinite representation type, then $A$ has a generic
module.
\end{corollary}
\begin{proof}
By \cite[9.6, Theorem]{CB92}, applied to the Artin algebra $A$ over
$k$, the existence of a generic module is equivalent to the existence
of infinitely many pairwise nonisomorphic finite indecomposable
modules of one endolength. Apply Corollary~\ref{cor:endol}.
\end{proof}

\begin{example}\label{ex:inseparable}
The choice of separable extension matters. Let $k=\FF_p(u,v)$ and
$L=k(u^{1/p},v^{1/p})$. As a $k$-algebra $L$ has finite type, whereas
$L\tens L\cong L[X,Y]/(X^p,Y^p)$ has infinite type. In dimension two
let $X$ be a single nilpotent Jordan block and $Y=\lambda X$ for
$\lambda\in L$. The centralizer is local and an isomorphism forces equal
parameters. Restricting to the field $L$ loses this family altogether.
\end{example}

%% file: control.tex
\section{\texorpdfstring{Maps factoring through $\Add W_0$ and the polynomial relation}{Maps factoring through Add W0 and the polynomial relation}}\label{sec:control}

Fix a moving $A_K$-module $V$ of least dimension $r$, with $K=k(t)$.
It is indecomposable, since a decomposition would have a moving summand.
Set
\[
 Z=\End_{A_K}V,\qquad J=J(Z),\qquad \Delta=Z/J,\qquad W=JV.
\]
Here $Z$ is local, $\Delta$ is a division algebra, and $W\subsetneq V$
by nilpotence. Lemma~\ref{lem:constant} shows that every module of
dimension below $r$ over a rational function field in finitely many
variables is constant. Hence $W$, of dimension less than $r$, is
constant. Choose a finite
$A$-module $W_0$ with $W\cong(W_0)_K$, identify $W$ with $(W_0)_K$,
and write $w=\dim_k W_0$.
In a basis beginning with a $k$-basis of $W_0$, all the action matrices
$C_a(t)$ have constant upper left block and zero lower left block.

\begin{lemma}\label{lem:image}
Every map $V(y)\to V(x)$ over $A_{k(x,y)}$ has image in $W(x)$.
Every $A_K$-map $W\to V$ lands in $W$, and every $A_K$-map $p:V\to W$
restricts on $W$ to an element of $J(\End_{A_K} W)$.
\end{lemma}
\begin{proof}
For the first assertion let $\phi:V(y)\to V(x)$ be an
$A_{k(x,y)}$-map. We show that $\im\phi$ is the image of an element of
the radical of $\End_{A_{k(x,y)}}V(x)$. Since $V$ is moving, $\phi$ is
not an isomorphism, so $\im\phi$ has dimension less than $r$. By
Lemma~\ref{lem:constant} it is constant. Write
$\phi$ as a surjection onto $(B_0)_{k(x,y)}$ followed by an injection
into $V(x)$, for a finite $A$-module $B_0$. Exchange $x$ and $y$
in the surjection alone. Composing with the same injection gives a
nonunit endomorphism of $V(x)$ with image exactly $\im\phi$.
The radical commutes with the remaining purely transcendental extension
$k(x)\subset k(x,y)$
by the proof of Lemma~\ref{lem:constant}. Hence
$\End_{A_{k(x,y)}}V(x)$ is local with radical obtained from $J$ by
extension of scalars, this nonunit lies in that radical, and
$\im\phi\subseteq W(x)$.

For the second assertion let $\psi:W\to V$ be an $A_K$-map. Precompose
$\psi$ with every element of $J$, corestricted to $W$. The composites are
endomorphisms of $V$ of rank less than $r$ and hence lie in $J$.
Since the images of the elements of $J$ span $W=JV$, the image of $\psi$
is spanned by the images of these composites, which lie in $JV=W$.
For the third assertion write $i:W\hookrightarrow V$.
For any $g\in\End_{A_K}W$ the endomorphism $igp$ of $V$ is a nonunit
and therefore nilpotent, say $(igp)^n=0$. Then $gpi$ is nilpotent,
since $(gpi)^{n+1}=gp(igp)^ni=0$. Hence $1-gpi$ is invertible for
every $g\in\End_{A_K}W$, which means that $pi\in J(\End_{A_K}W)$.
\end{proof}

Invert a nonzero polynomial $c$ so that the action matrices of a basis
of $A$ are defined over $R=k[t,1/c]$. We enlarge $c$ by finitely many
factors below, before choosing any infinite-dimensional objects. For
an arbitrary $R$-module $U$, which we call a \emph{parameter module},
put
\[
             T(U)=U^r,\qquad W(U)=W_0\tens U\subset T(U)
\]
with $a\in A$ acting by $C_a(t)$ on $T(U)$. The functor $T$ commutes
with direct sums. Maps between its values will be \emph{all} $A$-maps.

\begin{proposition}\label{prop:factor}
After enlarging $c$, a map $T(U)\to T(U')$ factors through $\Add W_0$
if and only if its image lies in $W(U')$. On these objects the ideal
$\ideal$ of such maps satisfies
$\ideal^{\,1+\ell_A W_0}=0$, where $1+\ell_A W_0\le r$.
\end{proposition}
\begin{proof}
We first describe, over an arbitrary $R$-module, the solutions of a
linear system with coefficients in $K$.
A finite matrix over $K$ can be reduced to an identity block and zero
by invertible row and column operations. Invert the denominators of
these operations and their inverses. The kernel over any $R$-module is
now given by the same kernel columns with arbitrary coefficients.
Linear conditions holding on these columns over $K$ already hold
over $R$. This observation avoids any flatness assumption on $U$.

Apply it to the linear systems over $K$ whose solutions are the
$A_K$-maps $W\to V$ and $V\to W$, the subject of the last two
assertions of Lemma~\ref{lem:image}.
For any $k$-space $E$ the entries of an $A$-map $W_0\tens E\to T(U)$
belong to $\Hom_k(E,U)$ with $t$ acting by postcomposition.
In the reverse direction the entries belong to $\Hom_k(U,E)$ with
$t$ acting by precomposition. These are exactly the two systems just
reduced, since the module coordinates have finite size. Thus, for
$J_0=J(\End_A W_0)$,
\begin{align*}
 \im(W_0\tens E\longrightarrow T(U))&\subseteq W(U),\\
 (T(U)\longrightarrow W_0\tens E)|_{W(U)}
      &\in J_0\tens\Hom_k(U,E).
\end{align*}
For the second line we have used radical base change and expanded
the restricted kernel columns in a $k$-basis of $J_0$.

The first line gives one implication, also for summands, and $W(U')$
itself gives the converse. In a composite the first map in $\ideal$
lands in the indicated copy of $W(U')$. Each successive map in
$\ideal$ sends the layer $J_0^j W_0\tens U'$ into the layer with
index $j+1$ in the next target. The chain $J_0^jW_0$ strictly
decreases until zero because $J_0$ is nilpotent. This proves the bound,
including $W_0=0$.
\end{proof}

\begin{proposition}[Elimination]\label{prop:polynomial}
After a further enlargement of $c$ there is a nonzero $P\in k[x,y]$
with $P(t,t)=0$, all of whose irreducible factors involve both variables,
with the following property. On $H=\Hom_k(U,U')$ let $x$ act by
postcomposition with $t$ and $y$ by precomposition with $t$.
In an $A$-map $T(U)\to T(U')$ write $Y$ for the first $w$ output rows
and $Z'$ for the remaining rows. Then
\[
                          P(x,y)Z'_{ij}=0.
\]
Moreover, whenever $Z'$ occurs, it has a complementary block $Y$ given by fixed
$R\tens R$-linear combinations of its entries.
\end{proposition}
Here $Z'$ \emph{occurs} if it is the block of remaining rows of some
$A$-map $T(U)\to T(U')$, and a \emph{complementary block} is a block
$Y$ of $w$ rows such that the rows $Y$ and $Z'$ together form an
$A$-map.
\begin{proof}
We eliminate the first $w$ rows from the equations that define an
$A$-map, and then isolate each remaining unknown by an adjugate.
The two actions commute and make $H$ an $R\tens R$-module. After
listing the entries as vectors, the intertwining equations have the form
\[
                    D(y)Y+E(x,y)Z'=0.
\]
Indeed the action on the output $W$ is constant. Reduce $D$ over
$k(y)$ as in the first paragraph of the proof of
Proposition~\ref{prop:factor}, inverting its finitely many
denominators in $R$.
In the new coordinates the system for $Y$ is solvable exactly when
$L(x,y)Z'=0$, where $L(x,y)$ is the matrix of the equations in which
$Y$ no longer appears. Solving on the pivot rows and setting the free
unknowns to zero gives the claimed complementary block for all
parameter modules $U,U'$. Over $k(x,y)$ the kernel of $L$ is zero,
since by Lemma~\ref{lem:image} every $A_{k(x,y)}$-map
$V(y)\to V(x)$ has image in $W(x)$ and hence zero remaining rows.
Take a square submatrix of $L$ formed by rows, with nonzero
determinant, and multiply the corresponding equations by its
adjugate. Clearing
denominators and inverting the factors involving just $x$ or just $y$
gives $P$, retaining the multiplicities of all mixed factors.
Finally take $U=U'=R$. The
identity on $T(R)$ has the diagonal entry $1_R$ in a remaining row
since $w<r$. Applying the annihilation equation to it gives $P(t,t)=0$.
\end{proof}

We refer to the condition that all irreducible factors of $P$ involve
both variables as the \emph{mixed-factor property} of $P$.
From now on $R$ and $P$ denote this ring and this polynomial, except
where a different meaning is introduced explicitly. Put
\begin{equation}\label{eq:order}
 Z_R=Z\cap\Mat_r(R),\qquad
 \ord=Z_R/(Z_R\cap J)\ \subseteq\ \Delta .
\end{equation}
This is an $R$-order, since denominators of each element of $Z$ can
be cleared and finite torsion-free modules over $R$ are free.
Its radical is zero. Indeed for $0\ne a\in\ord$, choose $b\in\ord$
with $ab=d\in R\setminus0$ by clearing the denominators of $a^{-1}$
in $\Delta$. At any irreducible of $k[t]$ dividing neither $d$ nor
$c$, reduction gives a nonzero finite algebra in which the image of
$a$ has a right inverse. Such irreducibles exist: by Euclid's argument
$k[t]$ has infinitely many monic irreducibles, and only finitely many
of them divide $c$ or a numerator of $d$. This excludes $a$ from
$J(\ord)$.
The order $\ord$ is not a division ring. Indeed $R=k[t,1/c]$ is not
a field, and $\ord$ is finite over $R$, hence integral over it. If a
nonzero nonunit $a$ of $R$ were invertible in $\ord$, then
$a^{-1}\in K$ would be integral over the integrally closed ring $R$,
hence in $R$.

%% file: separation.tex
\section{Separating the parameters by marked subspaces}\label{sec:separation}

We need to control $k$-linear maps annihilated by the operator
$P(x,y)$, even when $P$ has repeated or inseparable factors.
For instance in characteristic $p$ the equation $(x-y)^p u=0$ merely
asks that $u$ intertwine the $p$-th powers of the two operators.
We choose the parameter modules so that the stronger conclusion of
Proposition~\ref{prop:separation} holds.
The constructions and proofs of this section use only that $c$ is a
nonzero polynomial with $R=k[t,1/c]$ and that $P$ is a nonzero
polynomial with $P(t,t)=0$ and the mixed-factor property.
Example~\ref{ex:index} applies them to $P=x-y$ and $c=1$.

\subsection{Constant and variable subspaces}

Fix $\kappa$ and $B$ as in Theorem~\ref{thm:sums}.
We use a special case of a proposition of Corner
\cite[p.~56, Proposition]{Corner}. In that proposition, a free
abelian group $F$ of infinite rank carries five families of direct
summands indexed by subsets of the rank. For a commutative ring and a
module $N$ over it, the proposition determines the endomorphisms of
$F\otimes_{\mathbb Z}N$ that carry the summands for one subset,
tensored with $N$, into those for another. With ring and module equal
to $k$ and both subsets empty it gives the following: for every
infinite set $I$ there are five subspaces of $k^{(I)}$ such that every
nonzero $k$-linear endomorphism preserving all five is a scalar
multiple of the identity. Here the summands remain subspaces after
tensoring with $k$, since they are split. Fix a $k$-space $L$ of
dimension $\kappa$ and five such subspaces of $L$, the \emph{Corner
subspaces}.

Choose a basis $(e_j)_{j<\kappa}$ of $L$ and set $H=L\oplus L$.
A \emph{mark} is a specified subspace, and a map respects marks when
it carries each one into the corresponding subspace. For
$f:\kappa\to k$ the marks on $H$ for $f$ are the following nine
subspaces:
\begin{enumerate}
\item[(1)--(2)] the two axes $L\oplus0$ and $0\oplus L$;
\item[(3)] the diagonal;
\item[(4)--(8)] the five Corner subspaces, placed in the first axis;
\item[(9)] the graph of $e_j\mapsto f(j)e_j$.
\end{enumerate}
A $k$-linear map $H\to H$ respecting the marks for $f$ and $g$
preserves the axes and the diagonal,
so it has the form $(v,v)$ on the two
summands, with $v$ scalar by the five Corner subspaces. By the
graph~(9), this scalar vanishes if $f\ne g$.

On $H_B=H\tens B$ extend these marks by tensoring with $B$.
Choose a list $(b_j)_{j<\kappa}$ containing a basis of $B$, padded
with zeros if necessary, and add
\begin{enumerate}
\item[(10)] the graph of the operator on $L\tens B$
given by $e_j\otimes b\mapsto e_j\otimes bb_j$.
\end{enumerate}
The marks (1)--(10) are the \emph{constant marks}. Finally, over $R$
add
\begin{enumerate}
\item[(11)] the \emph{variable mark}, the graph of multiplication by
$t$ from the first summand of $R\tens H_B$ to the second.
\end{enumerate}
For $1\le i\le 11$ write $H_{i,f}\subset R\tens H_B$ for the $R$-span
of the $i$-th constant mark if $i\le10$, and for the variable mark if
$i=11$. Each $H_{i,f}$ is a proper submodule of $R\tens H_B$.

\begin{lemma}\label{lem:marks}
Let $E$ be an extension field of $k$. A $k$-linear map
$H_B\to E\tens H_B$ respecting the constant marks for $f,g$ after
extension in the target vanishes if $f\ne g$. If $f=g$ it is
$w\otimes b\mapsto w\otimes a b$ for one $a\in E\tens B$, with
the coefficient factors placed in the indicated order.
\end{lemma}
Here $ab$ is the product in $E\tens B$; thus for $f=g$ the map
multiplies the coefficient $b\in B$ on the left by $a$.
\begin{proof}
Let $u$ be such a map. We first show, for each fixed $b\in B$, that
the map $w\mapsto u(w\otimes b)$ on $H$ is zero if $f\ne g$, and has
the form $w\mapsto w\otimes a(b)$ for one $a(b)\in E\tens B$ if
$f=g$. Apply any $k$-linear functional on $E\tens B$
to the output of $w\mapsto u(w\otimes b)$. The result is a $k$-linear
map $H\to H$ respecting the marks (1)--(9) for $f$ and $g$, so it is
zero or a scalar. Choose a basis of $H$ and expand $u(w\otimes b)$ for
the basis vectors $w$, with coefficients in $E\tens B$. Every
functional kills the off-diagonal coefficients and the differences of
diagonal coefficients, and in the case $f\ne g$ also the diagonal
coefficients. Since functionals separate points, these coefficients
vanish, which gives the claim with $a(b)$ the common diagonal
coefficient. If $f=g$, the graph~(10) gives
$a(bb_j)=a(b)b_j$ for all $j$. Since the $b_j$ contain a basis of
$B$, linearity gives $a(b)=a(1)b$, and we take $a=a(1)$.
\end{proof}

\subsection{Locations of the poles}

\begin{lemma}\label{lem:primes}
There are distinct monic irreducibles $p_i\in k[t]$ prime to $c$,
one for each mark, such that for every irreducible factor $Q$ of
$P$ and every $i$ there is a pair in $\bar k^2$ satisfying
\begin{equation}\label{eq:point}
 Q(\alpha,\beta)=p_i(\beta)=0,\qquad
 c(\alpha)\prod_{j\ne i}p_j(\alpha)\ne0.
\end{equation}
\end{lemma}
\begin{proof}
We choose the $p_i$ one at a time, keeping a finite forbidden subset
of $\bar k$.
Start the forbidden set with the roots of $c$. At stage $i$
choose $\beta\in\bar k$ such that neither $\beta$ nor any of its
$k$-conjugates lies in that set. Also
avoid the roots of the leading $x$-coefficients of all $Q$, and
those of $Q(a,y)$ for all forbidden $a$. None of the latter polynomials
is identically zero, since otherwise the minimal polynomial of $a$
would divide $Q$ in $k[x,y]$. The set to avoid is finite, even when
$k$ is finite. For each $Q$ take a root $\alpha$ of $Q(x,\beta)$.
Use the minimal polynomial of $\beta$ as $p_i$ and add all its roots
and all the chosen $\alpha$ to the forbidden set. Subsequent choices
preserve~\eqref{eq:point}.
\end{proof}

Put $K_x=k(x)$, $K_y=k(y)$,
\[
  C=K_x[y]/(P),\quad
  D_i=k\left[x,\frac{1}{c(x)\prod_{j\ne i}p_j(x)}\right],
  \quad S_i=\im(D_i[y]\to C).
\]
Every nonzero polynomial in $k[y]$ is invertible in $C$ by Gauss's
lemma and the mixed-factor property. Thus $C$ is also a $K_y$-algebra.
No reducedness is assumed.

\begin{lemma}\label{lem:vanish}
Write $p=p_i(y)$, $q=p^{-1}\in C$ and $l=\deg_y P$.
If $\phi:C\to K_x$ is $K_x$-linear and
$\phi(q^n y^j)\in D_i$ for $n\ge0$, $0\le j<l$, then $\phi=0$.
\end{lemma}
\begin{proof}
For $b\in S_i$, $1-pb$ is a unit of $C$. Otherwise a representative
in $D_i[y]$ would be divisible in $K_x[y]$ by some irreducible factor
$Q$ of $P$. Since $Q$ is primitive over $k[x]$, divisibility already
holds in $D_i[y]$. Evaluation at~\eqref{eq:point} in this last ring
gives $1=0$.

The vectors $v_n=(\phi(q^n y^j))_{0\le j<l}$ lie in the Noetherian
module $D_i^l$. For some $n$, $v_{n+1}=\sum_{a=0}^n d_a v_a$
with $d_a\in D_i$. Since $1,y,\ldots,y^{l-1}$ is a $K_x$-basis,
\[
 \phi(q^{n+1}z)=\phi(q^n b z)\quad(z\in C),
                 \qquad b=\sum_{a=0}^n d_a p^{n-a}\in S_i.
\]
Replace $z$ by $p^{n+1}z$ and use that $1-pb$ is a unit.
\end{proof}

\subsection{The parameter modules}

Inside $K\tens H_B$ take
\begin{equation}\label{eq:Uf}
        U_f=R\tens H_B+\sum_i R[1/p_i]H_{i,f}.
\end{equation}
This is a faithful $R$-module. Its $k$-dimension is exactly $\kappa$:
it contains the constant vectors and only finitely many countably
generated coefficient spaces are used. We call $f$ the \emph{label} of
$U_f$ and of $T(U_f)$.

\begin{proposition}\label{prop:separation}
For $x,y$ acting as in Proposition~\ref{prop:polynomial},
\[
 \{u\in\Hom_k(U_f,U_g):P(x,y)u=0\}=
 \begin{cases}
  0 & f\ne g,\\
  R\tens B & f=g ,
 \end{cases}
\]
where the second space acts by left multiplication on the coefficients.
\end{proposition}
\begin{proof}
Let $u$ satisfy $P(x,y)u=0$. We extend $u$ to $K_y\tens H_B$, show
that the extension carries each mark over $K_y$ into the
corresponding mark over $K_x$, apply Lemma~\ref{lem:marks}, and
finally show that the resulting coefficient lies in $R\tens B$.
Embed the target in $K_x\tens H_B$. The map $a\otimes v\mapsto a u(v)$
on $K_x\tens U_f$ annihilates all multiples of $P$ by the operator
equation applied to each input. It therefore induces a $K_x$-linear map
\[
 \widetilde u:C\otimes_{k[y]} U_f
          \cong C\otimes_{K_y}(K_y\tens H_B)\longrightarrow K_x\tens H_B.
\]
Here localization of $U_f$ gives the full space because it lies inside
that space and contains its constant vectors. Put
$\bar u(v)=\widetilde u(1\otimes v)$ on $K_y\tens H_B$.
This extension of $u$ is so far only $k$-linear.

For mark $i$ choose a polynomial generator $w$ of the input mark,
meaning any constant marked vector or a vector $(v,yv)$ of the
variable mark~(11). Use an output functional $\lambda$ over $K_x$ obtained from
a $k$-linear functional annihilating the corresponding constant mark.
For the variable mark use $(a,b)\mapsto b-xa$ followed by a coordinate
functional. The common kernel of these functionals for this $i$ is
the output mark over $K_x$. Moreover $\lambda(U_g)\subseteq D_i$, since the summand where
$p_i$ was inverted is annihilated and all other denominators are allowed.
Apply Lemma~\ref{lem:vanish} to
$z\mapsto\lambda(\widetilde u(z\otimes w))$.
The values tested in that lemma are those of $\lambda\circ u$ at
$p_i(y)^{-n}y^jw\in U_f$.
It follows that $\bar u$ carries the $K_y$-span of each mark into the
corresponding $K_x$-span.

For each $z\in K_y$ apply Lemma~\ref{lem:marks} to $v\mapsto\bar u(zv)$
on constant vectors. Different labels give zero. At the same label
we obtain $a_z\in K_x\tens B$. The variable mark gives
$a_{yz}=x a_z$. Passing to polynomials and then their inverses yields
$a_z=z(x)a_1$. Thus one coefficient $a_1$ acts on the whole space.

Finally $a_1\in D_i\tens B$ for every $i$. For an original mark (1)--(9) on
$H$ use a constant vector $w\otimes1$ and a functional on $H$ killing
the mark and taking $w$ to $1$. For either additional graph, (10) or (11), use a
basis vector on the second axis tensored with $1$, and subtract from
the second component the graph operator applied to the first.
These tests on the image recover every coordinate of $a_1$ with
the denominators allowed in $D_i$. As $\bigcap_iD_i=R$ we have
$a_1\in R\tens B$. Conversely every such multiplication preserves
all marks, commutes with $t$ and is killed by $P(x,y)$ since
$P(t,t)=0$.
\end{proof}

%% file: sums.tex
\section{\texorpdfstring{Homomorphisms between direct sums, and the proofs of Theorems~\ref{thm:count} and~\ref{thm:sums}}{Homomorphisms between direct sums, and the proofs of Theorems A and B}}\label{sec:sums}

For a sum $M=\bigoplus_f M_f^{(I_f)}$ as in Theorem~\ref{thm:sums} we
call $|I_f|$ the \emph{multiplicity} of $M_f$ in $M$.

\begin{proof}[Proof of Theorem~\ref{thm:sums}]
We first show that maps between different labels lie in $\ideal$.
Put $M_f=T(U_f)$. These modules have dimension $\kappa$ by
\eqref{eq:Uf}. By Propositions~\ref{prop:polynomial}
and~\ref{prop:separation}, for different labels all remaining rows
$Z'$ vanish. Thus every map between different labels belongs to
$\ideal$ by Proposition~\ref{prop:factor}.

We next compute $\End_AM_f$ modulo $\ideal$ for one label $f$.
By Propositions~\ref{prop:polynomial} and~\ref{prop:separation} the
remaining rows of an
endomorphism of $M_f$ are multiplications by elements
of $R\tens B$. Choose the complementary block of
Proposition~\ref{prop:polynomial}.
Precomposition and postcomposition with $t$ preserve these multiplications,
so every entry of this complementary block is again a multiplication.
The action of $R\tens B$ is faithful, as one sees by evaluating at
a single nonzero $w_*\in H$ tensored with $1_B$. The matrix over
$R\tens B$ formed by the complementary block and the remaining rows
therefore commutes with the action matrices. Expanding
its entries in a $k$-basis of $B$ identifies this centralizer with
$Z_R\tens B$. Conversely every element of the centralizer acts on $M_f$.
The original map and the map given by this matrix have the same
remaining rows, so they differ by a map with image in $W(U_f)$. We have obtained an algebra surjection
\[
 Z_R\tens B\longrightarrow \End_A M_f/\ideal(M_f,M_f).
\]
Its kernel is $(Z_R\cap J)\tens B$. Indeed over $K$ an element of $Z$
has its last $r-w$ rows zero precisely when it belongs to $J$, by the
definition of $W$ and the fact that $Z$ is local. Apply this coefficient
by coefficient. This proves the single-label formula, including the
lift of $1\otimes B$.

For a map between arbitrary sums, take the component maps from one
source copy to all target copies. A nonzero class in the quotient
is detected by a nonzero entry of the remaining rows. That entry is
nonzero on $w_*\otimes1_B$. Testing this vector in each of the $r$
input coordinates gives just $r$ vectors in the target direct sum,
each with finite support. Hence only finitely many components in
the column can be nonzero \emph{in the quotient}. This step is needed
because the source copy need not be finitely generated.

Every column-finite matrix of quotient maps lifts by lifting its entries
with the same support. A map with all quotient entries zero lands in
the direct sum of the $W(U_g)$, hence belongs to $\ideal$ since $T$
and $W(-)$ commute with sums. To compute a composite, subtract
column-finite lifts from both maps. The differences lie in the ideal,
and products of the lifts use only finite sums on each column.
This proves~\eqref{eq:realization} for endomorphisms and its rectangular
version. Nilpotence follows from Proposition~\ref{prop:factor}.

Since the single-copy quotient is nonzero and all cross-label maps
vanish there, different labels cannot be isomorphic. Idempotents lift
modulo a nilpotent ideal, and an idempotent in such an ideal is zero.
Applying this also to complementary idempotents proves the criterion
for indecomposability.

If $B=k$, the order $\ord$ is a subring of a division algebra and has
zero radical by~\eqref{eq:order} and the argument following it. Each
column-finite matrix ring over $\ord$ has zero radical. Indeed,
multiplying a radical element with a nonzero entry by matrix units on
both sides would give a nonzero element in the radical of a diagonal
corner, which is isomorphic to $\ord$.
The product also has zero radical. The nilpotent kernel is therefore
exactly the radical. An isomorphism of sums gives inverse rectangular
matrices over $\ord$ at each label. Tensoring the corresponding free
right modules with $\Delta$ gives equality of their ranks, including
infinite ranks. Conversely one may permute copies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Theorems~\ref{thm:finiteinput} and~\ref{thm:sums} with $B=k$ give
the lower bound. The upper bound holds for all modules of dimension
$\kappa$. Indeed, on a space with a fixed basis of size $\kappa$ the
action of a finite basis of $A$ can be prescribed in at most
$\max(|k|,\kappa)^\kappa=|k|^\kappa$ ways, since
$\kappa\le2^\kappa\le|k|^\kappa$ and $\kappa^2=\kappa$.
Finite-dimensional $k$-duality transfers
infinite representation type to $A^{\rm op}$. Right $A$-modules are
left $A^{\rm op}$-modules, so applying the construction to
$A^{\rm op}$ proves the right-module assertion, and the other
results on $A$-modules hold for right modules as well, with
$A^{\rm op}$ and the data chosen for it in place of $A$. Only finite
modules are dualized here.
\end{proof}

\begin{corollary}\label{cor:simson}
Suppose $A$ has infinite representation type. For every infinite
cardinal $\kappa\ge|k|$ there are $2^\kappa$ pairwise nonisomorphic
indecomposable $A$-modules of cardinality $\kappa$, and likewise for
right modules. In particular Conjectures $1_\infty$ and $2_\infty$ of
\cite[pp.~96--97]{Sim03} hold for finite-dimensional algebras over a
field.
\end{corollary}
\begin{proof}
A vector space of dimension $\kappa\ge|k|$ has cardinality $\kappa$,
and $|k|^\kappa=2^\kappa$ because $|k|\le2^{|k|}\le2^\kappa$. Thus
Theorem~\ref{thm:count} gives the first assertion. The conjectures
concern rings that are not right pure semisimple, and a
finite-dimensional algebra with this property has infinite
representation type \cite[p.~96]{Sim03}. Conjecture $1_\infty$ asks
for an indecomposable module of cardinality at least $\lambda$, for
every infinite cardinal $\lambda$. Take $\kappa\ge\max(\lambda,|k|)$.
Conjecture $2_\infty$ asks for a strictly increasing sequence of
infinite cardinals $\lambda_n$ such that more than $\lambda_n$
isomorphism classes of indecomposable modules have cardinality
$\lambda_n$. Every strictly increasing sequence of infinite cardinals
$\lambda_n\ge|k|$ has this property, since $2^{\lambda_n}>\lambda_n$.
\end{proof}

\begin{corollary}\label{cor:projectives}
With $\kappa,B$ fixed, the summands of sums of the $M_f$, up to
isomorphism, correspond to families of projective right
$\ord\tens B$-modules indexed by $f$, up to componentwise isomorphism.
\end{corollary}
\begin{proof}
Each family of projectives is obtained from idempotents on free modules.
Lift the resulting idempotent of~\eqref{eq:realization} through the
nilpotent ideal. Morphisms between images map onto the corresponding
rectangular corners, by lifting a matrix and compressing by the two
idempotents. Inverse maps in the quotient lift to maps whose composites
are units, since they differ from identities by elements of nilpotent
ideals. They therefore give an isomorphism. The converse follows
by passing to the quotient.
\end{proof}

\begin{corollary}\label{cor:radbehaviour}
In each infinite dimension there are maximal families of
indecomposables with each of the following properties, separately.
\begin{enumerate}
\item For any prescribed $n\ge1$, the radical of each endomorphism
ring has nilpotence index between $n$ and $hn$.
\item The radical is locally nilpotent but is not nilpotent.
\item The module admits a faithful commuting action of the free
algebra on $\kappa$ generators, and the endomorphism radical has
$h$-th power zero.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case take $B=k[s]/(s^n)$. In the second take the
unitization of $\bigoplus_{n\ge2}s k[s]/(s^n)$ with zero cross-products.
In each quotient $\ord\tens B$ the extended augmentation ideal is the
radical, since it is locally nilpotent and the quotient by it is $\ord$.
It contains no nonzero idempotent. For an idempotent $e$ of
$\ord\tens B$ the image of $e$ in the quotient $\ord$, a subring of a division
algebra, is $0$ or $1$, so $e$ or $1-e$ lies in this ideal and is zero.
Thus Theorem~\ref{thm:sums} gives indecomposability. In the second case a finite list of radical
elements has sufficiently long products in $\ideal$, so products
$h$ times as long vanish. Nonvanishing of each radical power is
detected in the quotient. In the third case take the stated free
algebra as $B$. Over the domain $\ord$ the highest words in degree
lexicographic order multiply without cancellation. Thus degrees add,
and for a generator $X$ and nonzero $b$, $1-Xb$ cannot be a unit.
The quotient is a domain with zero radical. Apply Theorem~\ref{thm:sums}.
\end{proof}

\begin{example}\label{ex:two}
Take $A=k[X,Y]/(X,Y)^2$ and on $K^2$ let
$X(a,b)=(0,a)$ and $Y(a,b)=(0,ta)$. This moving module has least
dimension two since both generators kill every one-dimensional
module. Here $W_0$ is the unique simple module. If $t$ acts by $S$ on
a parameter module $U$ and by $S'$ on $U'$, the entire Hom space
$\Hom_A(T(U),T(U'))$ is given by
\[
        (a,b)\longmapsto (ua,va+ub),\qquad S'u=uS ,
\]
with $v$ arbitrary $k$-linear. The maps with $u=0$ form precisely
$[\Add W_0]$, whose square is zero. For the parameter modules $U_f$
with $B=k$ the quotient at each label is $R$. For a single Jordan block of size $N$ with
eigenvalue in $k$ it is $k[z]/(z^N)$, whose own radical is nonzero
when $N>1$. Thus even for this algebra the parameter module determines
whether $[\Add W_0]$ exhausts the radical.
\end{example}

\begin{example}[Exact radical index]\label{ex:index}
For any integer $s\ge2$ let
$A^{(s)}=k[X,Y]/(X^s,XY,Y^2)$. This algebra admits maximal families
in every infinite dimension for which the endomorphism radical
of every nonempty sum has nilpotence index exactly $s$.
Indeed use Proposition~\ref{prop:separation} for $P=x-y$, $c=1$
and $B=k$. On $k[X]/(X^s)\tens U_f$ let $X$ act on the first
factor and $Y$ act by $X^{s-1}\otimes t$.
Maps between two such modules have the form
\[
        \sum_{j=0}^{s-1} X^j\otimes u_j,\qquad
        u_j\in\Hom_k(U_f,U_g),\qquad t u_0=u_0 t .
\]
Indeed $X$-linearity gives the displayed expansion and the relation
on $u_0$ is precisely $Y$-linearity. On arbitrary sums the constant
terms therefore give the product of column-finite matrix rings
over $k[t]$, by the finite-support argument in the third paragraph
of the proof of Theorem~\ref{thm:sums}. The kernel
raises the $X$-adic filtration and contains multiplication by $X$.
Thus it is the radical and has the asserted index. At a single
label the quotient $k[t]$ has only trivial idempotents, and distinct
labels are separated by the quotient. For $s>2$, restricting the
modules constructed for $A^{(2)}$ along the quotient map
$A^{(s)}\to A^{(2)}$ gives maximal families for $A^{(s)}$ with index
two.
Thus the nilpotence index of the radical depends on the chosen family
and is not determined by the algebra.
\end{example}

%% file: powers.tex
\section{The threshold and the period of direct powers}\label{sec:powers}

Fix $m\ge2$ and $n=m+d$ with $d>0$. Let $B$ be the Leavitt algebra
on the entries of an $m$-by-$n$ matrix $X$ and an $n$-by-$m$ matrix
$Y$ with relations $XY=1_m$ and $YX=1_n$. It has at most countable
$k$-dimension. By \cite[Theorem 6.1]{Bergman} the monoid of
finitely generated projective $B$-modules is generated by the class
$[B]$ with the single relation $m[B]=n[B]$. Hence $B^a\cong B^b$ if
and only if $a=b$, or $a,b\ge m$ and $d\mid b-a$. We need the same
lower threshold and the same period over $\ord\tens B$, where this
theorem does not apply directly. Restricting scalars from
$\Delta\tens B$ to $K\tens B$ multiplies all ranks by $\dim_K\Delta$
and could lose the period. Lemmas~\ref{lem:threshold}
and~\ref{lem:period} therefore work over $D\tens B$ for a division
$k$-algebra $D$.

\begin{lemma}\label{lem:words}
For any division $k$-algebra $D$ the algebra $S=D\tens B$ is a domain.
Degrees in the word-length filtration add on nonzero products.
\end{lemma}
\begin{proof}
We first show that the reduced words, those to which none of the
reductions below applies, form a basis of $S$ over $D$. We then show
that the highest terms of a product do not cancel.
Write $x_{ij},y_{ji}$ for the generators, which commute with the
coefficients from $D$. Use the reductions
\[
 x_{in}y_{nj}\ \longmapsto\ \delta_{ij}-\sum_{s<n}x_{is}y_{sj},
 \qquad
 y_{jm}x_{mi}\ \longmapsto\ \delta_{ji}-\sum_{u<m}y_{ju}x_{ui}.
\]
These decrease length followed by lexicographic order, ranking letters
in each row by their second index. The only overlaps have length
three. For $x_{in}y_{nm}x_{mj}$ both reductions give, after reducing
the remaining pair,
\[
 \sum_{s<n,\,u<m}x_{is}y_{su}x_{uj}
 +\bigl(\mathbf1_{i=m}+\mathbf1_{j=n}-1\bigr)x_{ij}.
\]
Interchange $X,Y$ and $m,n$ for the other overlap. Disjoint reductions
commute, so induction gives unique normal forms. The normal form
map kills each relation in every word context by reducing there first.
Thus reduced words form a basis over $D$, including the empty word.

In multiplying terms of maximal lengths $a,b>0$, only their junction
can require reduction in degree $a+b$. A replacement of equal length
changes no index involved with either outside neighbour. Fix the prefix
of length $a-1$, the suffix of length $b-1$, the two letter types
and the outside indices of the junction. Like types need no reduction.
At an $X,Y$ junction the coefficients indexed by the two inside
indices form an outer product $(u_s v_t)_{s,t\le n}$.
All inside indices are available since compatibility with the neighbours
is independent of them. The sole relation at this degree is the
diagonal sum, so the kernel consists of multiples of the identity
matrix. A nonzero outer product has rank one over $D$ and cannot be
such a matrix. The $Y,X$ junction uses $m$ in place of $n$.
Any two nonzero highest words give a nonzero block. Degree zero
is immediate from division coefficients.
\end{proof}

\begin{lemma}[The lower threshold]\label{lem:threshold}
If $S^b$ can be generated as a right module by $a<m$ vectors, then
$b\le a$.
\end{lemma}
\begin{proof}
We first work over the associated graded algebra $C$ of $S$ for the
word-length filtration, and then pass back to $S$.
The algebra $C$ has just the homogeneous quadratic
relations $XY=YX=0$. Indeed the same reductions with constants
suppressed have the same reduced words in each degree.
Write $V=C^b$ and use right $D$-spaces. A homogeneous last-letter
relation $\sum_Z w_Z Z=0$ in degree $t$, summed over the letters,
has for each fixed $j$ the form
\begin{equation}\label{eq:last}
  w_{y_{kj}}=\sum_{i=1}^m a_i x_{ik}\quad(1\le k\le n),
                \qquad a_i\in V_{t-2},
\end{equation}
and analogously with $X,Y$ interchanged. To see this, lift to free
words. A quadratic relation followed by a nonempty word already
vanishes in the prefix quotient of degree $t-1$. The remaining
relations are those on the last two letters, giving~\eqref{eq:last}.
Negative degrees are zero.

We claim that fewer than $m$ nonzero homogeneous vectors in $V$,
none in the right span of the others, freely generate their span.
Let $\Phi:E\to V$ be the map from the graded free module with
these generators in their given degrees, and put $N=\im\Phi$.
Take a nonzero homogeneous kernel element of least degree $t$.
No coordinate is a nonzero scalar by irredundancy. Consequently it
is $\sum_Z h_Z Z$ for $h_Z\in E_{t-1}$. Fix $j$ and put
$w_k=\Phi(h_{y_{kj}})$. Use~\eqref{eq:last} for these $w_k$.

Since $N_{t-1}/N_{t-2}C_1$ is spanned by the chosen generators
of degree $t-1$, it has dimension less than $m$. Take $c_k\in D$,
not all zero, such that $\sum_k w_k c_k\in N_{t-2} C_1$.
Write the latter element as a sum of last letters with coefficients
in $N_{t-2}$. Choose $k$ with $c_k\ne0$. Comparing the last letters
$x_{ik}$ by the interchanged form of~\eqref{eq:last} gives
\[
 a_i c_k-b_i=\sum_j q_j y_{ji},\qquad b_i\in N_{t-2},\
                         q_j\in V_{t-3}.
\]
Multiply by $x_{i\ell}$ and sum over $i$. Using $YX=0$ gives
$w_\ell c_k=\sum_i b_i x_{i\ell}$ for every $\ell$.
Thus the same coefficients $b_i c_k^{-1}\in N_{t-2}$ work for
all $\ell$ in~\eqref{eq:last}. Lift them to $E_{t-2}$.
Injectivity of $\Phi$ in degree $t-1$ proves the corresponding
formulas for the $h_{y_{\ell j}}$ in $E$. Their contribution
vanishes by $XY=0$. Treat every $j$ and interchange the letter
types, using the strict bound on the number of generators for
both. The kernel element vanishes, proving the claim.

Return to generators of $S^b$. If a leading homogeneous vector belongs
to the right span of the others, subtract a lift of a homogeneous
expression for it, lowering its degree or deleting a generator.
This terminates, since each step lowers the sum over the generators
of one plus the degree. The remaining
leading vectors freely generate their span. Hence in a nontrivial
linear combination the highest possible degree is attained.
The constant unit vectors must therefore be spanned by degree-zero
generators over $D$, giving $b\le a$.
\end{proof}

\begin{lemma}[The period]\label{lem:period}
Inverse rectangular matrices of sizes $a$-by-$b$ and $b$-by-$a$
over $S$ imply $d\mid b-a$.
\end{lemma}
\begin{proof}
We represent $S$ by operators modulo finite rank and compare
indices.
Put $s=d+1$. Let $V$ be the free right $D$-space on the finite
words in $s$ symbols, including the empty word. Prefixing symbol
$i$ gives $U_i$ and deleting that prefix when present, with zero
otherwise, gives $V_i$. Modulo finite-rank maps,
$V_iU_j=\delta_{ij}$ and $\sum_i U_i V_i=1$.
The row and column so obtained, augmented by $m-1$ identity
blocks, give a representation of $B$ in this quotient. Left
coefficient multiplication commutes with these maps and extends
the representation to $S$. All generators commute modulo finite
rank with each operator appending a symbol at the right. Only
the empty word can create a discrepancy.

Lift the image of the rectangular isomorphism to $T:V^a\to V^b$.
An inverse modulo finite rank implies that its kernel and cokernel
are finite-dimensional over $D$. The index
$\ind T=\dim_D\ker T-\dim_D\coker T$ is additive on direct sums
and on composition, the latter by the kernel--cokernel exact
sequence. Finite-rank perturbations preserve it since the two
maps agree on a common finite-codimensional subspace and restriction
subtracts the same codimension from both indices.

Let $J_a:(V^a)^s\to V^a$ append the $i$-th symbol on the $i$-th
summand and add. Its index is $-a$. The identity
$T J_a=J_b T^{\oplus s}$ modulo finite rank gives
$\ind T-a=-b+s\ind T$, hence $b-a=d\ind T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}]
Apply Theorem~\ref{thm:sums} with this $B$. The algebra $\ord\tens B$
embeds in $\Delta\tens B$. It is a domain by Lemma~\ref{lem:words}
and has zero radical, since $1-x_{11}z$ has positive degree for
$0\ne z\in\ord\tens B$ and cannot be invertible. This gives
indecomposability and the asserted radical bound. The lifted $B$-action
gives the isomorphism of powers $m$ and $m+d$. Adding identity blocks
and iterating proves sufficiency. Conversely an isomorphism of finite
powers induces inverse rectangular matrices over $\ord\tens B$ and
therefore over $\Delta\tens B$. Lemmas~\ref{lem:threshold}
and~\ref{lem:period} give necessity.

Finally the rectangular version of~\eqref{eq:realization} separates
the labels for arbitrary sums. Finitely many columns cannot cover
infinitely many rows. For an infinite set of columns the union of
their finite supports has cardinal at most that of the set of
columns. Apply this also to the inverse. Zero multiplicity is detected
by the zero module over the nonzero coefficient ring. This proves
necessity in all cases, and the individual isomorphisms can be summed.
\end{proof}

\begin{remark}\label{rem:kaplansky}
Take $m=d=2$ in Theorem~\ref{thm:powers} and put $G=M^{\oplus2}$,
$H=M^{\oplus3}$. Then $G\not\cong H$, whereas
$G^{\oplus2}\cong H^{\oplus2}$. Moreover $H\cong G\oplus M$ and
$G\cong M^{\oplus4}\cong H\oplus M$, so each of $G$ and $H$ is a
direct summand of the other. Thus the answers to the first two test
problems of \cite[p.~3, (I) and (II)]{AGS} are negative for
$A$-modules of every infinite dimension.
\end{remark}

%% file: local.tex
\section{A maximal family with local endomorphism rings}\label{sec:local}

We prove Theorem~\ref{thm:local}. Keep the polynomial $P$, the order
$\ord$ and the bound $h$ from Section~\ref{sec:control}. We now use
only $B=k$ and omit the extra constant graph used to encode $B$.
The new ingredient is the ring $S$ of those elements of a completion
of $k[t]$ that are algebraic over $K$. After extension of scalars to
$S$ the order has an idempotent whose corner ring is local. For
infinite $k$ the ring $S$ has dimension $|k|$, and this is the source
of the hypothesis $\kappa\ge|k|$. For finite $k$ every infinite
cardinal $\kappa$ satisfies $\kappa\ge|k|$. In
Section~\ref{sec:local-series} one family of power series has to
satisfy a transcendence condition at all selected roots of $P(x,Y)$
simultaneously, and $P$ need not be reduced.

\subsection{The coefficient ring}\label{sec:local-coeff}

Choose an irreducible $p\in k[t]$ prime to $c$. Write $D=k[t]_{(p)}$,
let $\widehat D$ be its completion and $F$ the fraction field of the
completion. Let $E$ consist of the elements of $F$ algebraic over $K$,
and set $S=E\cap\widehat D$. The restriction of the valuation has
value group $\mathbb Z$ since $p\in S$. Thus $S$ is a discrete
valuation ring with uniformizer $p$, fraction field $E$ and residue
field $k[t]/(p)$. Its cardinality is at most $\max(|k|,\aleph_0)$.
For infinite $k$ its dimension over $k$ is $|k|$, since it contains
the linearly independent elements $1/(t-a)$ for the $a\in k$ with
$p(a)\ne0$.
The ring $S$ is Henselian. Indeed a coprime monic factorization of the
reduction modulo $p$ of a monic polynomial over $S$ lifts over
$\widehat D$ by successive correction
modulo powers of $p$ using the Bezout identity. The coefficients of the
monic factors are algebraic over $E$, since they are polynomials in
the roots of the original polynomial. They are then algebraic over $K$ and lie
in $\widehat D$, so they belong to $E\cap\widehat D=S$. Since
$S\cap p\widehat D=pS$, the lifted factors reduce to the given ones
modulo $pS$.

Set $\Lambda=\ord\otimes_R S$. This is finite free over $S$.
The ideal $p\Lambda$ lies in $J(\Lambda)$. Indeed, for every
$b\in\Lambda$ the determinant over $S$ of left multiplication by
$1-pb$ is congruent to $1$ modulo $p$, hence a unit of $S$, so
$1-pb$ is invertible.
Choose a primitive idempotent $\bar e$ of $\Lambda/p\Lambda$. We lift
it to an idempotent $e\in\Lambda$ as follows. Left multiplication by
any lift of $\bar e$ has characteristic polynomial reducing to
$X^i(X-1)^j$.
Lift this coprime factorization and take the polynomial projector onto
the second factor given by the Chinese remainder theorem and
Cayley--Hamilton. This projector reduces to the given idempotent. The cases of zero exponents use the
constant projectors. Thus $e\Lambda e$ is local, since its reduction
is local and the reduction kernel lies in the radical.
It is nonzero finite free over $S$ and its radical contains $pe$,
which is not nilpotent.

\subsection{Series at the roots of \texorpdfstring{$P(x,Y)$}{P(x,Y)}}\label{sec:local-series}

We write $x$ for the element $t$ of $F$. In Lemma~\ref{lem:localS}
the maps take values in $F\tens H$, and $x$ acts on these values.
In a finite splitting field over $F$ of $P(x,Y)$ take the distinct roots
$\beta$ such that $p(\beta)^n\to0$ in the finite-dimensional vector
space topology. They include $x$. No root is algebraic over $k$,
by the mixed-factor property. Thus $p(\beta)\ne0$, and substitution
$z\mapsto p(\beta)$ embeds $k[[z]]$ into this splitting field.
Indeed constants in $k$ are bounded, and the formal inverse of a
unit series also converges.

Choose one series $\xi_i(z)\in k[[z]]$ for each mark so that
\begin{equation}\label{eq:trans}
 \xi_i(p(\beta))\text{ is transcendental over }
       F_i=E\bigl(\xi_j(p(x)):j\ne i\bigr)
 \quad\text{for every selected root }\beta.
\end{equation}
We construct such series for arbitrary $k$. Over the countable prime field
$k_0$ take a countably infinite list of series algebraically independent
over $k_0(z)$ by successively avoiding countable algebraic closures
inside the uncountable series ring. Independence persists over $k(z)$
by expanding a putative relation in a $k_0$-basis of the span of its
coefficients after clearing denominators. At each indicated substitution
the list stays independent over $k(p(\beta))$, hence over the field
generated by $E$ and all the roots, which is algebraic over
$k(p(\beta))$. Indeed $\beta$ is algebraic over $k(p(\beta))$ and
$x$ is algebraic over $k(\beta)$ by the mixed-factor property.
Choose distinct indices successively. At each root discard the indices
whose values are algebraic over the last field enlarged by all earlier
selected values at all roots. Since the transcendence degree is
finite, only finitely many are discarded. This ensures independence for any choice
of one root per selected series, giving~\eqref{eq:trans}.

Let $H=L\oplus L$ carry the marks of Section~\ref{sec:separation}.
Write $M_{i,f}$ for their spans over $E$, including the graph of $t$.
Inside $F\tens H$ put
\[
 U_f^{\rm loc}=(\widehat D\tens H)\ \cap\
 \left((E\tens H)\ \oplus\
       \bigoplus_{i,\,n\ge1}\xi_i(p(t))^n M_{i,f}\right).
\]
The sum inside the parentheses is direct by independence at $x$.
The intersection is an $S$-module of dimension $\kappa$ over $k$.
Indeed it contains $H$. Conversely the space in parentheses is a sum
of countably many subspaces, each the image of a subspace of
$E\tens H$ under multiplication by an element of $F$, and
$\dim_k(E\tens H)=\kappa$ because $\dim_kH=\kappa$ and
$\dim_kE\le\max(|k|,\aleph_0)\le\kappa$.
For $U=U_f^{\rm loc}$ we have $U\cap p^a(\widehat D\tens H)=p^aU$
because the space in parentheses is an $E$-space.
Moreover, $k[t]\tens H$ is dense in $U$ for the $p$-adic topology,
by approximating the finitely many coordinates of each vector.

\begin{lemma}\label{lem:localS}
The maps $u:U_f^{\rm loc}\to U_g^{\rm loc}$ that are $k$-linear
and satisfy $P(x,y)u=0$ are zero across different labels, and
precisely the multiplications by $S$ at an equal label.
\end{lemma}
\begin{proof}
Write $U=U_f^{\rm loc}$ and $U'=U_g^{\rm loc}$. We first show that
$u$ is continuous for the $p$-adic topologies. Then we show that $u$,
followed by suitable projections, vanishes on all polynomial multiples
of the marked generators. Finally the marks determine $u$.

First there is a fixed $d>0$ such that
\begin{equation}\label{eq:continuous}
 u(p^{dn}U)\subseteq p^nU'\quad(n\ge1).
\end{equation}
The ideal $(p(x),P(x,y))$ contains a nonzero $q(y)\in k[y]$.
Indeed modulo $p(x)$ take the determinant of multiplication by
$P$ on $(k[x]/p)[y]$ over $k[y]$. The multiplier is nonzero in a
domain and the adjugate gives the inclusion. Write $q=p(y)^d a(y)$
with $a$ prime to $p$. Evaluation on the diagonal at a root of $p$
gives $d\ge1$. Now $q(y)^nu$ is a multiple of $p(x)^n$ on the Hom
space, and $a$ acts invertibly on $U$. This proves~\eqref{eq:continuous}.

Next fix an input generator $w$ of mark $i$ (a constant vector or
$(v,tv)$), and use the same annihilating output projections $\lambda$
as in Proposition~\ref{prop:separation}. We show that
$\lambda(u(bw))=0$ for every polynomial $b\in k[y]$. Put
$\phi(b)=\lambda(u(bw))$ whenever $bw\in U$.
The values lie in $F_i$ since projection erases every positive power
of the $i$-th series in the target.
Write $l=\deg_y P$ and $v_0=(\phi(y^j))_{0\le j<l}$.
Let $C$ be the matrix advancing this vector one step by the recurrence
$P(x,y)$, dividing by its leading $y$-coefficient in $K$.
Then for each polynomial $b\in k[y]$,
\[
        \bigl(\phi(y^j b(y))\bigr)_{j<l}=b(C)v_0 .
\]
Indeed the annihilator relation applies also to every polynomial
multiple of the input. It follows from~\eqref{eq:continuous} that
$p(C)^n v_0\to0$. Over the splitting field, $v_0$ lies in the sum
of the generalized eigenspaces for the selected roots only. In
upper triangular Jordan coordinates a last nonzero coordinate on
any other block would contradict this convergence. On each selected
block $p(C)^n\to0$ by expanding in the nilpotent part, since the
binomial coefficients are bounded in the prime field.

On those blocks put $\Theta_i=\xi_i(p(C))$. Approximating the series by
polynomials and using~\eqref{eq:continuous} and the intersection
identity gives
\[
      \Theta_i^n v_0=\bigl(\phi(y^j\xi_i(p(y))^n)\bigr)_{j<l}\in F_i^l .
\]
Indeed, writing $\xi_{i,m}$ for the truncation below degree $m$,
the input difference
$y^j(\xi_i(p(y))^n-\xi_{i,m}(p(y))^n)w$ belongs to
$U\cap p^m(\widehat D\tens H)=p^mU$. The output functional sends
$p^aU'$ into $p^a\widehat D$. Membership in $F_i$ follows from the
actual projected image of the series input, so neither closedness
of $F_i$ nor completeness of $U$ is needed.
The first $l+1$ such vectors satisfy a nontrivial linear relation
over $F_i$. The corresponding nonzero polynomial in $\Theta_i$ is
invertible on these blocks by~\eqref{eq:trans}, since their eigenvalues
are $\xi_i(p(\beta))$. Thus $v_0=0$. This proves the required
vanishing for every polynomial multiple of every marked generator.

As in Lemma~\ref{lem:marks}, the constant marks now force $u$ on
polynomial vectors to be zero across labels, or to send $bv$ to
$a_b v$ at the same label for $v\in H$, $b\in k[t]$.
The variable mark gives $a_{tb}=t a_b$. By density and
\eqref{eq:continuous}, $u$ is multiplication by $a_1\in\widehat D$
in the latter case. Taking one coordinate of the image of a basis
vector expresses $a_1$ as a finite $E$-linear combination of $1$ and
the individual series powers. A nonzero coefficient at a positive
power of series $i$ forces \emph{every} constant vector into $M_{i,f}$
by uniqueness of the expansion. All the marks are proper, so
$a_1\in E\cap\widehat D=S$. The converse is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Put $N_f=T(U_f^{\rm loc})$. The complementary blocks of the remaining
rows in Proposition~\ref{prop:polynomial} and Lemma~\ref{lem:localS} give
$\End_A N_f/\ideal\cong\Lambda$ and all cross-label maps in $\ideal$.
Indeed $S$ is flat over the PID $R$, so both the matrix centralizer
and the kernel of its remaining-row projection extend by tensoring
with $S$. The action of $S$ is faithful. Lift $e$ through $\ideal$
on each $N_f$ and take its image $X_f$. The quotient of $\End_A X_f$
by the corresponding corner of $\ideal$ is $e\Lambda e$. The kernel
of this quotient map has $h$-th power zero. Thus the rings are local with common residue
division algebra, finite over $k$ because $S/pS$ is. Their radicals
surject onto the radical of $e\Lambda e$ and cannot be nilpotent.

A nonzero entry of the remaining rows of the lifted projector acts
by a nonzero element of $S$ on $U_f^{\rm loc}$. This is injective.
Testing just that input coordinate gives $\dim_k X_f\ge\kappa$,
hence equality. An isomorphism between different $X_f$ would give
inverse corner maps through the nilpotent ideal, which is impossible.
\end{proof}

Corollary~\ref{cor:torsion} shows that this construction gives no
smaller dimension with any torsion-free $R$-module in place of
$U_f^{\rm loc}$.

%% file: jets.tex
\section{Finite-dimensional indecomposables in arithmetic progressions}\label{sec:jets}

For a finite module $X$ we use the endolength $\el_A X$ defined in
Section~\ref{sec:parameter}, and we write $[X]_{\rm comp}$ for the
vector of composition multiplicities of $X$.

\begin{theorem}[Arithmetic progressions]\label{thm:jets}
Let $A$ have infinite representation type.
\begin{enumerate}
\item If $k$ is infinite there are positive integers $a,b$ and
a fixed vector $\mathbf v$ such that for every $N\ge1$ there are
exactly $|k|$ isomorphism classes of finite indecomposables with
\[
 (\dim_k X,\el_A X,[X]_{\rm comp})=(aN,bN,N\mathbf v).
\]
One can take $a\le r$ and choose $|k|$ sequences $(X_N)$ simultaneously.
In each sequence $X_N$ is filtered by $N$ copies of $X_1$ and the
residue division algebra of $\End_A X_N$ is independent of $N$.
\item If $k=\Fq$ there exist integers $a,d,C,m_0>0$ such that
for all $m\ge m_0$ and all $N\ge1$, writing $\ell=dm$, at least
\[
                 \frac{q^\ell-Cq^{\ell/2}}{C\ell}
\]
isomorphism classes of indecomposables have dimension $a\ell N$,
endolength $aN$ and endomorphism residue field $\FF_{q^\ell}$.
For each $m$ the same parameter set works for every $N$.
\end{enumerate}
In both cases the sequence for each parameter admits an endomorphism
of $X_N$ whose Jordan blocks all have size $N$ and eigenvalue zero.
In particular, writing $\operatorname{LL}(H)=\min\{i\ge1:J(H)^i=0\}$
for an Artinian ring $H$, we have
\[
             N\le \operatorname{LL}(\End_A X_N)\le \el_A X_N .
\]
\end{theorem}

In (i) each sequence $(X_N)_{N\ge1}$ is indexed by a point $u$ of
$k$. In (ii), for each $m$, the sequences are indexed by the elements
$u$ of one subset of $\FF_{q^\ell}$ that does not depend on $N$. In
both cases we call $u$ the parameter of the sequence and write
$X_N=X_N(u)$.

For infinite $k$ we keep the
family $V$ of least moving dimension. Near the diagonal $x=y$ we use
a Smith form of the equations of Proposition~\ref{prop:polynomial},
not only the single annihilator $P$. Its positive exponents have a
common value $e$ (Lemma~\ref{lem:exponent}), and in characteristic
$p$ this value can be $p$ (Remark~\ref{rem:exponent-p}).
For finite $k$ we give a separate argument using a split family over
a finite extension.

\subsection{A single exponent on the diagonal}

Consider the full matrix of the equations
$C_a(x)F-FC_a(y)=0$ for a basis of $A$. Over the discrete valuation
ring $k[x,y]_{(x-y)}$ take a Smith form. Write $F_i(x,y)$ for the
matrix columns taking the new unknowns back to the original ones,
reshaped as $r$-by-$r$ matrices. Call the columns \emph{free},
\emph{positive} or \emph{ordinary} as the corresponding diagonal
entry is zero, a unit times $(x-y)^{e_i}$ with $e_i>0$, or a unit.
All operations and their inverses are defined, and the unit conditions
hold, after inverting a polynomial nonzero on the generic diagonal.

\begin{lemma}\label{lem:exponent}
The free columns at $(t,t)$ form a basis of $J(Z)$, and the positive
columns there are units in $Z$. The positive columns are nonempty.
Their exponents have a common value $e$, equal to $1$ in characteristic
zero and a power of $p$ in characteristic $p>0$.
\end{lemma}
\begin{proof}
In the new coordinates a matrix is an intertwiner exactly when its
ordinary coordinates vanish and its $i$-th positive coordinate is
annihilated by the corresponding diagonal entry, a unit times
$(x-y)^{e_i}$. We first determine the values of the
free and positive columns at $(t,t)$.
At $x=y=t$ the positive diagonal entries vanish, so the free and
positive columns together specialize to a basis of $Z$.
The free columns have their last $r-w$ rows identically zero by
Lemma~\ref{lem:image}. Thus they specialize into $J(Z)$. Conversely a
nonunit of $Z$ has image of dimension below $r$, so it factors as
$i(t)\pi(t)$ through a constant module by Lemma~\ref{lem:constant}.
The intertwiner $i(x)\pi(y)$ is regular at the generic diagonal.
Its expression in the new coordinates has only free columns, since
we are over a domain. Evaluation proves the assertion about $J(Z)$,
and the other basis elements are units by locality.

Next we show that all positive exponents equal the largest one, and
then we determine this common value.
Take a column $F$ of maximal positive exponent $e$. Over $K[u]/u^e$
the matrix
\[
                     G(u)=F(t+u,t)F(t,t)^{-1}
\]
is an invertible intertwiner from $V(t)$ to $V(t+u)$ reducing to the
identity. For each positive $i$ the product $G(u)F_i(t,t)$ is again
such an intertwiner, and its $i$-th new coordinate equals $1$
modulo $u$, hence is a unit. The condition on this coordinate is
annihilation by a unit times $u^{e_i}$. It forces $u^{e_i}=0$ in
$K[u]/u^e$, so $e_i\ge e$ and hence $e_i=e$. Over $K[u,v]/(u^e,v^e)$
the matrix $G(u)G(v)^{-1}$ intertwines $V(t+v)$ and $V(t+u)$. At
least one positive coordinate of this matrix is a unit, since it
reduces to the identity matrix modulo $(u,v)$ and the free part spans
only the radical. The condition on that coordinate gives $(u-v)^e=0$
in this ring. In characteristic zero, if $e>1$ the monomial $uv^{e-1}$
occurs in $(u-v)^e$ with coefficient $\pm e\ne0$, a contradiction. In
characteristic $p$ write $e=p^a h$ with $p\nmid h$. If $h>1$ the
coefficient of $u^{p^a}v^{e-p^a}$ is $\pm\binom{e}{p^a}$, which is
nonzero modulo $p$ by Lucas' theorem, a contradiction. In particular
$(x-y)^e=x^e-y^e$.
\end{proof}

\subsection{Lifting each indecomposable summand}

Exclude finitely many $u$ so that $c(u)\ne0$, the Smith operations
and their inverses are regular at $(u,u)$, all indicated units remain
units, and $F(u,u)$ is invertible for the chosen column. For any
remaining $u$ in an extension $E/k$, work over $E$ and put
\[
 U_N=E[\varepsilon]/(\varepsilon^{eN}),\quad t=u+\varepsilon,\quad
 z=\varepsilon^e,\quad R_N=E[z]/(z^N),\quad T_N=T(U_N).
\]
Write $H_N=\End_{A_E}T_N$ and let $C_N$ be its $R_N$-linear subalgebra.
Here and below we use the induced $E$-structure on $T_N$.

\begin{proposition}\label{prop:liftjets}
Each indecomposable summand $X$ of $V(u)$ has compatible lifts $X_N$
as summands of $T_N$ such that $X_1\cong X$,
\[
 X_{N+M}/z^N X_{N+M}\cong X_N,\qquad z^N X_{N+M}\cong X_M.
\]
They are indecomposable over $A_E$, with the same endomorphism
residue division algebra as $X$. Their dimensions, composition
multiplicities and endolengths are those of $X$ multiplied by $N$.
\end{proposition}
\begin{proof}
We first compare $H_N$ with its subalgebra $C_N$. Then we show that
the algebras $C_N$ form an inverse system with nilpotent kernels, and
we lift idempotents along it.
Apply the Smith operations on $\End_E U_N$ with $x,y$ acting on
output and input. Denominators nonzero at $(u,u)$ act invertibly,
being nonzero scalars plus nilpotents in the commutative algebra of
the two shifts. The positive coordinates satisfy precisely the
equation of commuting with $z$. The ordinary ones vanish. In the
original coordinates the free part still lands in $W(U_N)$ since
its last rows vanish identically. The rest belongs to $C_N$.
By Proposition~\ref{prop:factor}, the ideal of maps in $H_N$ with
image in $W(U_N)$ is nilpotent. Hence $C_N\to H_N/J(H_N)$
is onto and its kernel is nilpotent, giving
\[
                     C_N/J(C_N)\cong H_N/J(H_N).
\]

On $\End_{R_N}U_N$ both the free and positive coordinates are arbitrary,
as $x^e-y^e$ acts by zero. The transformations commute with reduction
modulo powers of $z$. Since $U_N$ is free over $R_N$ with basis
$1,\varepsilon,\ldots,\varepsilon^{e-1}$, the unrestricted coordinates
lift. We obtain surjections $C_{N+1}\to C_N$ with nilpotent kernels.
The matrix $F(u+\varepsilon,u)$ identifies $T_1$ with $e$ copies
of $V(u)$ as $A_E$-modules. In particular $C_1=H_1$.

Lift the primitive projection onto $X$ in one copy successively to
idempotents of $C_N$. Their images remain primitive in the semisimple
quotients by idempotent lifting in corners, and hence in $H_N$ by
the comparison above. The same corners in these quotients give the
asserted residue division algebra. Each image $X_N$ is free over $R_N$
since it is a summand of a finite free module over a local ring.
Compatibility now gives both isomorphisms, using multiplication by
$z^N$ for the second. The $z$-filtration gives the dimension and
multiplicity assertions. For a finite indecomposable the endolength
is the ground-field dimension divided by the dimension of its
endomorphism residue division algebra. This proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jets}(i)]
For $P(u,v)\ne0$ the operator $P(x,y)$ on the Hom space from the
parameter module $U_N$ with $t=v+\varepsilon$ to the parameter module
$U_M$ with $t=u+\varepsilon$ is invertible for any $N$ and $M$, by the nilpotence of the two shifts as in the first
paragraph of the proof of Proposition~\ref{prop:liftjets}. If also
$P(v,u)\ne0$, all $A$-maps in either direction lie in $\ideal$ by
Proposition~\ref{prop:polynomial}. Thus the two modules have no common
nonzero summand, for any $N$ and $M$.

Choose $|k|$ points of $k$ avoiding the finitely many excluded points
and all collisions for previously chosen parameters. Each earlier
point excludes finitely many others since $P$ has no pure factor.
At each stage below the initial ordinal of $|k|$ fewer than $|k|$
points are excluded, also for singular cardinals. Choose one
indecomposable summand of each $V(u)$. The dimension is at most $r$,
so only finitely many numerical triples occur. One occurs $|k|$ times.
Apply Proposition~\ref{prop:liftjets} to each of these summands.
The matching upper bound follows by counting the finite action matrices.
\end{proof}

\begin{remark}\label{rem:exponent-p}
In characteristic $p$ replace $t$ by $t^p$ in Example~\ref{ex:two}.
This preserves the least moving dimension, and the one constrained
equation on the diagonal block of a map is that $(x-y)^p$ annihilates
this block. Thus $e=p$ in Lemma~\ref{lem:exponent} for this family.
For the parameter module $E[\varepsilon]/(\varepsilon^{pN})$ the shift
$\varepsilon^p$ has $p$ Jordan blocks of size $N$. So the exponent $e$
in Lemma~\ref{lem:exponent} cannot simply be discarded.
\end{remark}

\subsection{Separation for a finite list of families}

For the finite-field application we use a variant requiring no
minimality. Over a field $L$, a \emph{polynomial family} of rank $a'$
is an $A$-module structure on $L[t]^{a'}$ commuting with $t$, that
is, action matrices in $\Mat_{a'}(L[t])$. Let $V_i(t)$ be finitely
many polynomial families of ranks at most $a$. Suppose that they are
generically indecomposable over $L(t)$ and that $V_i(x)\not\cong V_j(y)$
over $L(x,y)$ for all $i,j$, including $i=j$. For an extension $E/L$,
$u\in E$ and $N\ge1$, write $T_i(u,N)$ for the $A_E$-module
$V_i(t)\otimes_{L[t]}E[\varepsilon]/(\varepsilon^N)$, where $t$ acts
on $E[\varepsilon]/(\varepsilon^N)$ by $u+\varepsilon$.

\begin{lemma}\label{lem:jets-separate}
There is a nonzero polynomial $b(x,y)\in L[x,y]$ such that
$b(u,v)\ne0$ excludes a common nonzero summand of $T_i(u,N)$ and
$T_j(v,M)$ over $A_E$, for any $i,j,N,M$ and any $E/L$.
\end{lemma}
\begin{proof}
We first choose $b$ and describe all maps between the specializations
at which $b$ does not vanish. Then we show that long composites of
such maps vanish.
For each ordered pair $(i,j)$ take a nonzero maximal-rank minor in the
generic intertwiner system. Let $b(x,y)$ be the product of these
minors times the polynomial obtained from this product by
interchanging $x$ and $y$.
Where the minor is invertible the solutions have a basis given by
pivot elimination, and multiplying each column by the minor gives
polynomial matrices $S(x,y)$, each itself an intertwiner.
This describes all maps at the indicated specializations as sums of
$S[\phi]$, where $x^iy^j$ in each entry means $t_{\rm out}^i\phi
t_{\rm in}^j$ for one arbitrary $E$-linear map $\phi$ on the parameter
spaces. Indeed the minor acts invertibly on that Hom space by the
nilpotence of the two shifts, as in the first paragraph of the proof
of Proposition~\ref{prop:liftjets}, so its inverse can be absorbed
into $\phi$.

Any product of $2^a-1$ composable polynomial intertwiners at successive
independent variables is zero. To see this, extend to the common
rational function field. Indecomposability persists by
Lemma~\ref{lem:constant} and the maps are nonisomorphisms. We use
the Harada--Sai lemma and repeat its proof. A composite of $2^j-1$ nonisomorphisms between
indecomposables of length at most $a$ has image of length at most
$a-j$ for $1\le j\le a$. This is immediate for $j=1$. Join two
strings of length $2^j-1$ by one map. If the common bound $a-j>0$
is still attained, the middle map followed by the second string
restricts to an isomorphism from the first image onto the second
image. Thus the first image splits off the source of the middle map
and its image under that map splits off the target. Indecomposability
forces the middle map to be an isomorphism, a contradiction.

The product vanishes as a polynomial identity in all the variables.
For a string of length $d$ with parameter operators $D_i$ and inserted
maps $\phi_i$ apply entrywise the linear map
\[
   t_d^{a_d}\cdots t_0^{a_0}\longmapsto
   D_d^{a_d}\phi_d D_{d-1}^{a_{d-1}}\cdots \phi_1 D_0^{a_0}.
\]
This gives exactly the composite of the evaluated columns, because
powers at each intermediate variable combine. Thus every sufficiently
long alternating composite vanishes.
A common nonzero summand would supply a nonzero idempotent surviving
arbitrary repetitions.
\end{proof}

\subsection{Restriction to a finite field}

\begin{proof}[Proof of Theorem~\ref{thm:jets}(ii)]
Let $k=\Fq$ and $\Omega=\bar k$. The algebra $A_\Omega$ has infinite
type by the argument of Theorem~\ref{thm:finiteinput}. By
\cite[Theorem 6(i)]{Bongartz} there is an $A_\Omega$--$\Omega[t]$
bimodule free of some finite rank $a>0$ on the right whose tensor
functor on finite $\Omega[t]$-modules preserves indecomposability
and reflects isomorphism classes. Choose a right basis. The finitely
many coefficients of the action matrices descend to
$L=\FF_{q^d}$ for some $d$. Write $V(t)$ for this polynomial family
of rank $a$ over $L$, and $T(u,N)$ for its specializations, defined
as before Lemma~\ref{lem:jets-separate}.

For each finite $E\supset L$, every $u\in E$ and $N\ge1$,
$T(u,N)$ is absolutely indecomposable, as its extension to $\Omega$
is the image of a single Jordan block. Its endomorphism residue
field is $E$. Indeed it is a finite division ring, hence a finite
field, and any nontrivial extension of $E$ would split after tensoring
with $\Omega$, contradicting locality. Here Hom commutes with extension
and $\Omega\otimes_EJ(\End_{A_E}T(u,N))$ remains nilpotent.

The family is generically indecomposable since a nontrivial rational
idempotent would specialize to one over $\Omega$ away from finitely
many exceptions. An isomorphism at independent parameters would
specialize to an isomorphism at distinct values over $\Omega$.
For $\sigma\in\operatorname{Gal}(L/k)$ the \emph{twist} $V^\sigma(t)$
is the polynomial family obtained by applying $\sigma$ to the
coefficients of the action matrices of $V(t)$.
The same statements hold for all twists. An isomorphism
between two twists at independent $x,y$ would, by using a fresh $x'$
and composing through $y$, identify the first twist at $x$ and $x'$.
Nonisomorphism persists on adjoining the extra variable by specializing
it over the infinite field $L(x,x')$. Apply Lemma~\ref{lem:jets-separate}
to all twists. Multiply $b$ by its conjugates over $k$, and then by
the polynomial obtained from this product by interchanging $x$ and $y$,
to make it symmetric and defined over $k$.

Fix $\ell=dm$, $E=\FF_{q^\ell}$, and let $B_0\ge1$ bound both partial
degrees of $b$. Exclude the at most $B_0$ points $u$ for which
$b(u,Y)=0$ identically, and the roots of
\[
          b(T,T^{q^j}),\qquad \ell/3\le j\le\ell/2,\quad j\in\mathbb Z .
\]
For all sufficiently large $\ell$, $q^{\ell/3}>B_0$, so the latter
polynomials are nonzero, since distinct monomials $x^\alpha y^\beta$
of $b$ give distinct powers $T^{\alpha+q^j\beta}$. The total loss
is bounded by
$B_0+B_0\sum_{\ell/3\le j\le\ell/2}(1+q^j)\le C_1 q^{\ell/2}$.
A nontrivial subgroup of the cyclic group of order $\ell$ contains
a step in this interval. For a subgroup of order $h\ge2$ take
$\lfloor h/2\rfloor\ell/h$. Hence every remaining $T(u,N)$ has
trivial stabilizer of its isomorphism class under Frobenius, for
all $N$ simultaneously. The twists in the lemma account for the
action on the coefficients as well as on $u$.

Restrict $T(u,N)$ to $A$. Its extension back to $E$ is the sum of
its $\ell$ distinct conjugates. Krull--Schmidt and transitivity imply
that the restriction is indecomposable. Its endomorphism residue
field contains $E$ by scalar multiplication. For the restriction $X$,
the ideal $E\otimes_kJ(\End_AX)$ is the radical of
$E\otimes_k\End_AX$, as a tensor product of finite fields over $k$ is
semisimple. The conjugate decomposition gives
the semisimple quotient $E^\ell$, so the original residue field has degree
$\ell$ over $k$. The dimension and endolength are $a\ell N$ and $aN$.

Two isomorphic restrictions would have a pair of isomorphic conjugates.
After a simultaneous Frobenius shift this forces $b(u,v^{q^j})=0$
for some $j$. Select $u$ and remove it and the conjugates of all
roots of $b(u,Y)$. This costs at most $1+B_0\ell$ points at each
step and works independently of $N$. Enlarging the constant $C$
gives the stated lower bound.
\end{proof}

\begin{proof}[The Loewy length assertion of Theorem~\ref{thm:jets}]
In (i) use multiplication by $z$ on the free $R_N$-module $X_N$
of Proposition~\ref{prop:liftjets}. In (ii) use multiplication by
$\varepsilon$ on $T(u,N)$ and restrict scalars. The latter module
is free of rank $a$ over $E[\varepsilon]/(\varepsilon^N)$ and
of rank $a\ell$ over $k[\varepsilon]/(\varepsilon^N)$. Thus in
each case all blocks have size $N$ and the successive factors of
the filtration by images are copies of $X_1$. This nilpotent
endomorphism belongs to the radical of the local ring $H=\End_A X_N$,
giving the lower bound. The radical filtration of the faithful
$H$-module $X_N$ strictly decreases until zero. This proves the
upper bound.
\end{proof}

%% file: perfect.tex
\section{Local endomorphism rings in every infinite dimension over perfect fields}\label{sec:perfect}

Here we give a separate argument using Enomoto's embedding and its
nilpotence estimate. This section is independent of
the proofs of Theorems~\ref{thm:count}--\ref{thm:local}
and~\ref{thm:jets}.

\begin{theorem}\label{thm:perfect}
If $k$ is perfect and $A$ has infinite representation type, there is
a finite Galois extension $L/k$ of degree $d$ such that for each
infinite cardinal $\kappa$ there are $|k|^\kappa$ pairwise nonisomorphic
indecomposables $X_i$ of dimension $\kappa$ with local endomorphism
rings. Their residue division algebras have dimension at most $d^2$
over $k$ and split into products of matrix algebras over $L$ after
extension to $L$. For every finite sum $X$ of the $X_i$, allowing
repetitions,
\[
                 J(\End_A X)^{\,d\max(30,4\dim_k A)}=0 .
\]
For algebraically closed $k$ one can take $L=k$.
\end{theorem}

\begin{lemma}\label{lem:kronecker}
Over any $k$, for each infinite cardinal $\kappa$ there are
$|k|^\kappa$ Kronecker representations
$T_i=(V_i,W_i;a_i,b_i)$ with both spaces of dimension $\kappa$,
both arrows injective and their images spanning $W_i$. Endomorphisms
are scalars and Hom between different labels vanishes. These assertions
persist after arbitrary extension of $k$.
\end{lemma}
\begin{proof}
For $|k|<\kappa$ take the family of \cite[Theorem 5.6]{Eno},
attributed there to \cite[Theorem 1.2(i),(iii) and Theorem 3.3]{GS}.
In the indexing power set take the $2^\kappa=|k|^\kappa$ incomparable
graphs of functions $\kappa\to\{0,1\}$, identifying
$\kappa\times\{0,1\}$ with $\kappa$. After extension to a field
$E$ restrict any morphism to the original vectors and apply each
$k$-linear functional on $E$ to its coefficients. The resulting
morphisms are zero or scalars. In the endomorphism case choose
$v\in V_i$ and $\varphi\in V_i^*$ with $\varphi(v)=1$. If $g$
is the first component after extension, put
$\lambda=(1\otimes\varphi)g(1\otimes v)$. Every functional
$\ell\colon E\to k$ recovers the scalar $\ell(\lambda)$ on both
components. Separation of coefficients proves the assertion.

For $|k|\ge\kappa$ take an injection
$\iota:\kappa\times k\times\mathbb N\to k$. The sets
$S_f=\{\iota(i,f(i),j):i<\kappa,\ j\in\mathbb N\}$ have size
$\kappa$ and both differences of distinct sets are infinite.
Put $r_a=(t-a)^{-1}$, $V_S=\bigoplus_{a\in S} k r_a$ and
$W_S=k\cdot 1\oplus V_S$ inside $k(t)$. Use inclusion and multiplication
by $t$ as arrows. The indicated vectors are independent by their poles,
and $t r_a=1+a r_a$ gives the spanning assertion. For a morphism
$(g,h)$ to the pair for $S'$,
\[
                         (t-a)g(r_a)=h(1)\qquad(a\in S).
\]
The right side determines the morphism. When $S=S'$ it has no pole,
since a pole at $a$ would force a double pole in $g(r_a)$. Hence it
is constant. Otherwise it vanishes at all $a\in S\setminus S'$, so
is zero. This argument works in $E(t)$ over every extension $E/k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perfect}]
We descend the bimodule of Enomoto's embedding to a finite Galois
extension $L/k$,
apply it to the Kronecker representations of Lemma~\ref{lem:kronecker},
and restrict scalars from $L$ to $k$.
Put $\Omega=\bar k$ and let $\Gamma=\Omega K_2$ be the path algebra
of the Kronecker quiver. As in Theorem~\ref{thm:finiteinput},
$A_\Omega$ has infinite type. Use \cite[Definitions 2.1 and 2.3,
Theorem 5.2 and Proposition 5.5]{Eno}. There is an exact
$\Omega$-linear representation embedding $F$ on representations
with zero common kernel, commuting with direct sums and preserving
infinite dimensions. It preserves finiteness. On the full subcategory
where the images also span the target it admits composition-preserving
retractions of the maps on Hom. On each object of this subcategory,
including finite direct sums, the endomorphism kernel has $n$-th
power zero for one $n\le\max(30,4\dim_k A)$.

The domain contains the regular left module $\Gamma$ and is closed under
sums and submodules. Put $\mathbf P=F(\Gamma)$, with right action given
by right multiplications on $\Gamma$. The natural map
$\mathbf P\otimes_\Gamma T\to F(T)$ sends $p\otimes x$ to
$F(1\mapsto x)(p)$.
It is balanced and an isomorphism on free modules. A free presentation
of $T$ has both syzygies in the domain, so exactness on the two
short exact sequences proves the isomorphism in general. The two
commuting actions on $\mathbf P$ involve only finitely many coefficients.
Since $k$ is perfect they descend to one finite Galois extension $L/k$.
Write $G=\operatorname{Gal}(L/k)$, $d=|G|$ and
\[
 M_i=\mathbf P_L\otimes_{L K_2}(L\tens T_i),\qquad
 N_i=\operatorname{Res}_{L/k} M_i
\]
for the family of Lemma~\ref{lem:kronecker}. After extension to
$\Omega$ the $M_i$ are the corresponding images under $F$.
Only the bimodule has been descended. We use the retractions over
$\Omega$ throughout.

The endomorphism ring of $M_i$ is local with residue $L$. Indeed
for $u\in\End_{A_L}M_i$ the scalar residue $\lambda$ after extension
to $\Omega$ is uniquely characterized by $(u_\Omega-\lambda)^n=0$.
Semilinear conjugation fixes this scalar, so $\lambda\in L$ by
perfectness. The resulting map onto $L$ has kernel of $n$-th power
zero by faithfulness of extension. This argument needs no surjectivity
of Hom base change for the infinite extension. More generally any
composite of $n$ nonisomorphisms between the $M_i$ is zero.
After extension all entries are in the retraction kernel, by orthogonality
for distinct labels and by the scalar calculation for equal labels.
Place them in the endomorphism ring of their finite sum and use
compatibility of the retractions with inclusions and projections.

Retain one member per $G$-orbit of isomorphism types among the $M_i$.
At most $d$ labels meet any orbit. For a finite sum $N$ of the
retained $N_i$ put $E=\End_A N$. We have
\[
 L\tens N_i\cong\bigoplus_{\sigma\in G}{}^\sigma M_i,\qquad
 H=L\tens E\cong\End_{A_L}(L\tens N).
\]
The second formula holds even for infinite modules, by expanding
a map on $1\otimes N$ in the finite $k$-basis of $L$.
In the resulting block matrices let $I$ consist of the maps whose
entries between the indicated indecomposables are nonisomorphisms.
This is an ideal. Between isomorphic copies these entries form
the local radical, and a composite through a nonisomorphism between
indecomposables cannot be invertible, since a split injection between
nonzero indecomposables is invertible. Grouping the isomorphic
copies gives $H/I$ a finite product of full matrix algebras over $L$.

In a path of $dn$ radical entries, some twist $\sigma$ occurs at
least $n+1$ times among the $dn+1$ vertices. Untwist the $n$ intervening
return maps by $\sigma^{-1}$. They are nonisomorphisms between the
$M_i$, so their product is zero. Hence $I^{dn}=0$ and $I=J(H)$.
This ideal is Galois stable. A stable $L$-subspace of $L\tens E$
is spanned by its intersection with $1\otimes E$, by multiplying by a
trace-dual basis and summing the conjugates to extract each coefficient.
Thus $I=L\tens I_0$ for a nilpotent ideal $I_0\subset E$.
Since $E/I_0$ becomes split semisimple over $L$, it is finite-dimensional
with zero radical. Consequently $I_0=J(E)$. For one $N_i$, the sum
of the matrix sizes in the split quotient is $d$, so the dimension
of its quotient over $k$ is at most $d^2$.

Lift a primitive idempotent of the semisimple quotient for each $N_i$
and take its nonzero image $X_i$. Its endomorphism ring is local.
Over $L$ the image is a sum of a nonempty submultiset of the twists.
Indeed diagonalize the idempotent modulo $I$, lift the conjugating
unit and use that two idempotents $e,f$ equal modulo $I$ are conjugate
via the unit $ef+(1-e)(1-f)$. Each twist has dimension $\kappa$,
and different retained labels have disjoint twist types. It follows
that $\dim_k X_i=\kappa$ and these modules are pairwise nonisomorphic.
Passing to corners gives the asserted radical and splitting statements.
\end{proof}

%% file: uniform.tex
\section{Bounds depending only on the dimension of the algebra}\label{sec:uniform}

The integers attached to $A$ in the preceding sections are the least
moving dimension $r$, the exponent $h$ of Theorem~\ref{thm:sums}, the
degree $d$ of Theorem~\ref{thm:perfect} and the constants of
Theorem~\ref{thm:jets}. We bound $r$ and $h$ by a recursive function
of $\dim_kA$ over all fields, $d$ over all perfect fields, and the
constants of Theorem~\ref{thm:jets}(ii) over all finite fields. Both
proofs express the relevant property by first-order conditions on the
structure constants and then apply the compactness and completeness
theorems.

\subsection{Uniformity in the ground field}\label{sec:uniform-ground}

\begin{theorem}\label{thm:uniform}
There is a total recursive function $b$ with the following properties
for all fields and all algebras of dimension $n>0$.
\begin{enumerate}
\item In finite type both the number of finite indecomposable classes
and each of their dimensions are at most $b(n)$.
\item In infinite type there is a moving module of dimension at most
$b(n)$ with action matrices affine-linear in $t$. In particular
$h\le r\le b(n)$ in Theorem~\ref{thm:sums}, and the endolength in
Corollary~\ref{cor:endol} can be chosen at most $b(n)$.
\end{enumerate}
For fixed $n$, infinite representation type is defined by one existential
field formula in the multiplication constants and the coordinates of
the unit. Finite type is defined by its universal negation.
\end{theorem}
\begin{proof}
We give two kinds of first-order tests, the first implying infinite
type and the second implying finite type, with auxiliary dimensions
initially unbounded. Compactness then bounds these dimensions.

\emph{Infinite type.} Start with a moving module of dimension $r$ over
$k(t)$, given by Theorem~\ref{thm:finiteinput}. The $k[t]$-lattice
$A\cdot k[t]^r$ is stable, finitely generated, torsion-free and of full
rank, so a basis makes the action polynomial. Choose $m$ larger than
all degrees and prime to the characteristic in positive characteristic.
Restrict to $k(z)$ for $z=t^m$. In the basis given by the powers
$1,t,\ldots,t^{m-1}$ times the lattice basis all entries are affine
in $z$, since the exponents before reduction are less than $2m$.
If this module were constant, the original module would be a summand
of a constant one by separability of $k(t)/k(z)$, hence constant by
the proof of Lemma~\ref{lem:constant}. Thus the affine module moves.

Conversely a moving module of any dimension $u$ gives infinitely
many classes of dimension $u$ over $s=k^{\rm sep}$. Indeed the
pivot argument in the third paragraph of the proof of
Lemma~\ref{lem:constant} gives a nonzero polynomial
$q(x,y)$ such that the two specializations are defined and
nonisomorphic whenever $q(x,y)\ne0$. Choose successive points of the
infinite field $s$ avoiding the finitely many exceptions at each step,
including those $a$ for which $q(a,y)$ vanishes identically.
Infinitely many indecomposables of dimension at most $u$ must then
occur as summands. The restriction argument in the proof of
Corollary~\ref{cor:endol}, applied to this family, proves infinite
type over $k$ and gives the endolength bound.

For fixed $u$, quantify the entries of the $n$ pairs of matrices
$U_i,V_i$ giving the action $U_i+tV_i$. The action identities are
coefficient equalities. For the linear system of intertwiners in
$u^2$ unknowns between the two copies take a finite disjunction over
the rank and pivot choices. Require the pivot minor to be nonzero as
a polynomial and all larger minors to vanish identically. Clear the
pivot denominator in a kernel basis $F_j(x,y)$, using the minor $1$
in rank zero. Movement is precisely the coefficient identity
\[
              \det\Big(\sum_j Z_j F_j(x,y)\Big)=0
                   \quad\text{in }k[x,y,\mathbf Z].
\]
Indeed $k(x,y)$ is infinite. This argument uses formal coefficients
even when $k$ is finite. The only quantifiers needed are existential.

\emph{Finite type.} For an integer $g>0$ set $D=n+n^2g^2$.
Ask for a module $G$ of dimension $g$ such that every module of
dimension at most $D$ is a summand of $G^{\oplus D}$. This is
first-order by quantifying over action matrices and splitting maps.
In finite type take one copy of every finite indecomposable in $G$.

Conversely we show by induction on dimension that every finite module
$U$ belongs to $\add G$. For $U\ne0$ choose a simple quotient $S$,
of dimension at most $n$. The kernel has the form
$\bigoplus_i X_i^{\oplus m_i}$ for the distinct indecomposable
summands $X_i$ of $G$. In a vector space splitting, the off-diagonal
part of the action in block $i$ is an $m_i$-tuple in
$\Hom_k(A\tens S,X_i)$. A change of basis on the multiplicity space
is an automorphism of the kernel and leaves at most $n^2\dim_k X_i$
nonzero entries in this tuple. The other copies split off as modules.
The remaining module has dimension at most
\[
               n+n^2\sum_i(\dim_k X_i)^2\le D ,
\]
so belongs to $\add G$ by the test. This proves the induction and
both bounds in (i) with $g$ in place of $b(n)$.

\emph{Bounding the tests.} Fix $n$. Adjoin to the field axioms
constants and the identities for an $n$-dimensional unital algebra.
In every model exactly one kind of test succeeds for some size.
Indeed a test of the first kind implies infinite type and one of the
second kind implies finite type, by the second paragraphs of
\emph{Infinite type} and of \emph{Finite type} above.
By compactness, finitely many sizes suffice, since adjoining the
negations of all the tests gives an inconsistent theory. For each
candidate bound form the disjunction of both kinds of tests up to
that bound. The axioms and both kinds of tests are computable from
$n$ and the size. Search in parallel for first-order proofs of these
disjunctions from the field and algebra axioms. Completeness guarantees
termination, giving a recursive choice of $b(n)$. The disjunction
of just the infinite-type tests up to $b(n)$ is the promised formula.
This proof supplies neither a practical size estimate nor a decision
procedure for the existential theory of an arbitrary field.
\end{proof}

\subsection{Uniformity of the finite extension}\label{sec:bound}

The proof over a perfect field used a finite bimodule, but its
retractions were defined on modules of arbitrary dimension. We show
that their relevant properties can also be recorded by finite data.
This will bound the field of definition in two applications.

\begin{theorem}\label{thm:uniform-perfect}
For algebras of infinite representation type there is a total
recursive function of $\dim_k A$ bounding the degree
$d$ in Theorem~\ref{thm:perfect} over all perfect fields. The same
function can be taken to bound all four integers $a,d,C,m_0$ in
Theorem~\ref{thm:jets}(ii) over all finite fields.
\end{theorem}

Over a field $E$ let $\Gamma=E K_2$ and let $\mathcal C_E$ consist of
the representations of arbitrary dimension with zero common kernel
and with the images of the arrows spanning the target. Consider
a finite-dimensional $A_E$--$\Gamma$-bimodule $\mathbf P$ and $F=\mathbf P\otimes_\Gamma-$.
For $H\in\mathcal C_E$ we want a unital algebra map
\begin{equation}\label{eq:retract}
 \rho_H:\End_{A_E} F(H)\longrightarrow \End_\Gamma H,\qquad
 \rho_H(F(f))=f,\qquad (\ker\rho_H)^n=0 .
\end{equation}
This condition for each object suffices for finite sums. Indeed the
inclusions and projections give matrix units for repeated copies and
the corresponding diagonal idempotents in general. The map on a sum
preserves these idempotents and induces maps on all the corners.

\begin{lemma}\label{lem:finite-retractions}
Suppose that $F$ has linear retractions on Hom spaces on $\mathcal C_E$
which preserve composition, with nilpotence bound $n$ on endomorphisms.
There are finite polynomial data over $E$ and finitely many coefficient
identities verifying~\eqref{eq:retract} over every extension field.
For fixed sizes these verifications are first-order in the field.
\end{lemma}
\begin{proof}
We present an object $H$ of $\mathcal C_E$, the module $F(H)$ and an
endomorphism of $F(H)$ by finitely many operator symbols and
relations. Then we show that the retraction is given by one word
polynomial in these symbols, and record the identities it satisfies.
Write $H$ also for the sum of the two vertex spaces. Give it an
$\Gamma$-action by operators on this one space. The vertex idempotents
specify the two summands. For arrows $a,b:V\to W$ adjoin the entries
of a left inverse to $(a,b)^{\rm tr}:V\to W^2$ and a right inverse
to $(a,b):V^2\to W$. Regard their entries as operators extended by
zero on the complementary summand, imposing the corresponding
idempotent equations. These choices are possible for every object
of $\mathcal C_E$ by linear algebra. They impose finitely many
noncommutative polynomial relations.

For $p=\dim_E\mathbf P$, the tensor product $F(H)$ is the cokernel of the
matrix $D:H^{p\dim_E\Gamma}\to H^p$ with columns given by
\[
                  vs\otimes x-v\otimes sx
\]
for basis elements $v$ of $\mathbf P$ and $s$ of $\Gamma$. Adjoin entries of a
matrix $D'$ with $DD'D=D$. Such a matrix exists by splitting vector
spaces. Then $Q=1-DD'$ is a projector with kernel $\im D$, so it
realizes $F(H)$ on $QH^p$. The action of $c\in A_E$ is represented
by $Q(c_{\mathbf P}\otimes 1)Q$, with $c_{\mathbf P}$ its matrix on $\mathbf P$.
For a $\Gamma$-map $f$ the corresponding endomorphism is
$\widehat f=Q(1_{\mathbf P}\otimes f)Q$. Adjoin the entries of a matrix
$U=QUQ$ commuting with the compressed action of a basis of $A_E$.

Let $\mathcal U$ be the unital associative $E$-algebra on all these
operator symbols subject to the indicated relations. Apply the
retractions to the left regular space $H=\mathcal U$, with symbols
acting by left multiplication. The operator $\rho_H(U)$ commutes
with every right multiplication on $\mathcal U$. Indeed these are
$\Gamma$-maps whose images under $F$ commute with $U$, and retraction
preserves composition. Thus $\rho_H(U)$ is left multiplication by
an element of $\mathcal U$. Choose a word polynomial $w$ representing
this element.

For any other choice of the operators on a space $H'$, each $v\in H'$
gives a map $\mathcal U\to H'$ taking $z$ to $zv$. This is a
$\Gamma$-map and the induced map on tensor products intertwines the two
matrices $U$, since it intertwines all entries of $Q$ and $U$.
Applying the retractions to this square and evaluating at $1$
gives $\rho_{H'}(U)v=w(U)v$, with the auxiliary operators suppressed
in the notation. Here the availability of the original retractions
on \emph{all} dimensions and on rectangular Hom spaces is essential.

Finally require the following identities in presentations with the
same auxiliary operators. Use as many separate matrices $U_i$ as
needed, each satisfying the above relations, and an extra symbol
$f$ commuting with $\Gamma$ for the splitting test.
\begin{gather*}
 [w(U),s]=0\quad(s\text{ in a basis of }\Gamma),\qquad
 w(\widehat f)=f,\\
 w(U_1+U_2)=w(U_1)+w(U_2),\qquad
 w(U_1U_2)=w(U_1)w(U_2),\\
       \prod_{i=1}^n\bigl(U_i-\widehat{w(U_i)}\bigr)=0 .
\end{gather*}
They hold in the presented algebras by testing on their left regular
spaces and using the formula just proved. Conversely the identities
give~\eqref{eq:retract} by evaluation, since the splitting test
includes the identity and all scalar maps. For every entry of every
identity, membership in the defining two-sided ideal is witnessed by
a finite sum of left and right word multiples of the relations with
scalar coefficients. Record these expressions. Equality in the free
algebra is now a finite coefficient test and remains true over any
extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform-perfect}]
First work over $\Omega=\bar k$. The bimodule in the proof of
Theorem~\ref{thm:perfect} satisfies the lemma by
\cite[Theorem 5.2 and Proposition 5.5]{Eno}. We record one further
piece of finite data. The module
\[
       \mathbf P\otimes_{\Omega K_2}
        (\Omega[t],\Omega[t];1,t)
\]
is finite free of positive rank over $\Omega[t]$. It is finitely
presented by the tensor relations above. For every $\alpha\in\Omega$
multiplication by $t-\alpha$ is injective with a nonzero cokernel
after applying $F$, by exactness and preservation of the nonzero
indecomposable with arrows $1,\alpha$. All three input objects of
the exact sequence lie in $\mathcal C_\Omega$. This proves the
claim over the PID $\Omega[t]$. Record an invertible polynomial row
and column reduction of this presentation to an identity block and
zero, including the inverse operations. It gives polynomial action
matrices on a free basis of the cokernel. If the row change and its
inverse have degree at most $H_0$, these matrices have degree at most
$2H_0$ by conjugating the constant action and taking the quotient block.

Only finitely many coefficients have occurred. Over perfect $k$
they lie in some finite Galois extension $L/k$. Thus in infinite
type we can record over $L$ the bimodule, the
data and identities of Lemma~\ref{lem:finite-retractions} with
$n\le\max(30,4\dim_k A)$, and the free presentation reduction.
All data for bounded sizes, degrees, word lengths and numbers of terms
are first-order over $k$. Specify $L$ by a field multiplication table
of degree $d$ and $d$ distinct $k$-automorphisms. Equality, products
and the field axioms in $L$ use $d$ coordinates over $k$.

Conversely, from any such data use the retractions on finite sums
over $L$ or its extensions. They preserve indecomposability by
nilpotence of the kernel and reflect isomorphisms by taking corners
on two summands. For the Kronecker family of
Lemma~\ref{lem:kronecker}, this gives local endomorphism rings with
residue $L$ and annihilates any product of $n$ nonisomorphisms
between family members. Indeed take one retraction on the finite
sum of all objects in the product. To check the dimension, let
$S=(L,L^2)$ with the two coordinate inclusions as arrows. It lies
in $\mathcal C_L$, and $\Hom_\Gamma(S,H)$ is the source space of $H$.
It injects into $\Hom_{A_L}(F(S),F(H))$ by the retraction on
$S\oplus H$. Since $F(S)$ is finite, a source space of infinite
dimension $\kappa$ forces $\dim_L F(H)\ge\kappa$. The tensor
presentation gives the reverse bound for our family.
The Galois argument in the last three paragraphs of the proof of
Theorem~\ref{thm:perfect} now applies with this $d$, without
descending exactness of the functor.

For finite fields the polynomial matrices give the required family
of rank $a$ in Section~\ref{sec:jets}. Base change to the truncated
parameter module gives precisely the image of the corresponding
Jordan block, by associativity of tensor products. Over the algebraic
closure these images remain indecomposable and distinct parameters
give nonisomorphic images. The proof of Theorem~\ref{thm:jets}(ii)
uses only these two properties of the embedding. The partial degrees in
Lemma~\ref{lem:jets-separate} are bounded recursively by $a$, $d$
and the degrees of the action matrices. Indeed each minor has size
at most $a^2$, and the polynomial is a product over the ordered
pairs of twists, the field conjugates and the interchange of $x$
and $y$. If $h'\ge1$
bounds the degrees of the action matrices, we can use
$B_0=4d^3a^2h'$. The geometric sum in the root count is at most
$4q^{\ell/2}$, so we can take
$C=8(B_0+1)$ and $m_0$ sufficiently large that
$2^{m_0/3}>B_0$ and $2^{m_0/2}>C$.

Apply compactness and proof enumeration as in
Theorem~\ref{thm:uniform}, adjoining to the field axioms the recursive
scheme asserting surjectivity of Frobenius in each positive
characteristic. Use the disjunction of the finite-type test and
the finite data just described. In infinite type the former is
impossible. A recursive bound for the sizes in the disjunction
therefore gives the asserted bounds. Compactness was applied to
perfect fields, which form an elementary class.
\end{proof}

%% file: questions.tex
\section{Local endomorphism rings in dimensions below \texorpdfstring{$|k|$}{|k|}, and open questions}\label{sec:questions}

Theorems~\ref{thm:local} and~\ref{thm:perfect} give maximal families of
indecomposables with local endomorphism rings when $\kappa\ge|k|$ or
$k$ is perfect. The remaining case is an imperfect field $k$ and an
infinite cardinal $\kappa<|k|$. We show that the construction of
Section~\ref{sec:local} does not reach it with any torsion-free
parameter module, give a class of algebras for which other modules cover it,
and state the questions that this paper leaves open.

\subsection{Limits of the construction and algebras mapping onto \texorpdfstring{$k[X,Y]/(X,Y)^2$}{k[X,Y]/(X,Y)\textasciicircum 2}}

\begin{proposition}\label{prop:torsion-free}
Let $M$ be a $k$-vector space with $\dim_kM<|k|$, and let
$E\subseteq\End_k(M)$ be a local subring containing the scalars. Then
$k[\theta]m$ is finite-dimensional for all $\theta\in E$ and $m\in M$.
\end{proposition}
\begin{proof}
If $k$ is finite then $M$ is finite-dimensional. Let $k$ be infinite
and fix $\theta\in E$. If $\theta-a$ and $\theta-b$ are nonunits of $E$
for $a,b\in k$, then so is their difference $b-a$, and hence $a=b$.
Thus there is a subset $k'\subseteq k$, omitting at most one element,
such that $\theta-a$ is invertible in $E$ for all $a\in k'$.

Suppose that $g(\theta)m\ne0$ for every nonzero $g\in k[t]$. We claim
that the vectors $(\theta-a)^{-1}m$, $a\in k'$, are linearly
independent. Let $\sum_ic_i(\theta-a_i)^{-1}m=0$ with distinct
$a_1,\ldots,a_n\in k'$. Applying $\prod_j(\theta-a_j)$ gives
$g(\theta)m=0$ for $g=\sum_ic_i\prod_{j\ne i}(t-a_j)$. Hence $g=0$,
and evaluation at $a_i$ gives $c_i=0$. The claim gives
$\dim_kM\ge|k'|=|k|$, contrary to the hypothesis.
\end{proof}

We use the classification of indecomposable torsion modules over a
principal ideal domain, and include the short proof.

\begin{lemma}\label{lem:torsion-pid}
An indecomposable torsion $R$-module is isomorphic to $R/(p^n)$ or to
$R[1/p]/R$ for an irreducible $p\in R$ and an integer $n\ge1$.
\end{lemma}
\begin{proof}
Let $N$ be such a module. By the primary decomposition, every element
of $N$ is annihilated by a power of one irreducible $p$. Suppose first
that $N=pN$. Then $N$ is divisible, hence injective. An element
annihilated by $p$ generates a copy of $R/(p)$, whose injective
envelope $R[1/p]/R$ embeds in $N$ as a direct summand. Thus
$N\cong R[1/p]/R$.

Suppose that $N\ne pN$. We claim that some $x\ne0$ with $px=0$ has the
form $x=p^hy$ with $x\notin p^{h+1}N$. Otherwise every element
annihilated by $p$ lies in $p^mN$ for all $m$. By induction on $n$,
every $z$ with $p^nz=0$ then lies in $pN$. Indeed $p^{n-1}z=p^nw$ for
some $w$, and $z-pw$ is annihilated by $p^{n-1}$. This contradicts
$N\ne pN$. Now $Ry\cong R/(p^{h+1})$ and $Ry\cap p^{h+1}N=0$. Indeed a
nonzero element of $Ry$ is $up^jy$ with $u$ prime to $p$ and $j\le h$.
If it lies in $p^{h+1}N$, multiplication by $p^{h-j}$ gives
$ux\in p^{h+1}N$, hence $x\in p^{h+1}N$ because $px=0$ and $u$ is
invertible modulo $p$. Thus $Ry$ maps isomorphically onto a submodule
of $N/p^{h+1}N$ that is free of rank one over $R/(p^{h+1})$. This ring
is self-injective, so the submodule is a direct summand. Composing
$N\to N/p^{h+1}N$ with the projection gives a retraction of $N$ onto
$Ry$. Hence $N=Ry$.
\end{proof}

\begin{corollary}\label{cor:torsion}
Let $U$ be an $R$-module and let $e\in\End_AT(U)$ be an idempotent such
that $te-et$ has image in $W(U)$. Put $X=eT(U)$. Suppose that
$\End_AX$ is local and $\dim_kX<|k|$.
\begin{enumerate}
\item The image of $X$ in $T(U)/W(U)=U^{r-w}$ is a torsion
$R$-submodule, and $U$ is not torsion-free.
\item If $e=1$, then $U$ is isomorphic to $R/(p^n)$ or to
$R[1/p]/R$ for an irreducible $p\in R$ and an integer $n\ge1$, and
$\dim_kT(U)\le\aleph_0$.
\end{enumerate}
\end{corollary}
\begin{proof}
Write $Q=T(U)/W(U)$. In the basis of Section~\ref{sec:control} it is
$U^{r-w}$ with $t$ acting on each coordinate. Every $A$-map
$W_0\tens U\to T(U)$ has image in $W(U)$, by the first inclusion
displayed in the proof of Proposition~\ref{prop:factor} with $E$ the
$k$-space underlying $U$. Hence every
$\varphi\in\End_AT(U)$ preserves $W(U)$ and induces a $k$-linear map
$\bar\varphi$ of $Q$. By hypothesis $\bar e$ commutes with $t$. It
then commutes with $c$ and with $c^{-1}$, so the image $\bar X=\bar eQ$
of $X$ is an $R$-submodule of $Q$.

Suppose first that $\bar X=0$. Then $e$ has image in $W(U)$, so it
belongs to $\ideal$ by Proposition~\ref{prop:factor} and is nilpotent.
Thus $e=0$, which is excluded since $\End_AX$ is local. Hence
$\bar X\ne0$. The map $\varphi\mapsto\bar\varphi|_{\bar X}$ is a unital
ring homomorphism from $\End_AX=e(\End_AT(U))e$ to $\End_k\bar X$. Its
image is a local ring containing the scalars and the restriction of
$t$, which is induced by $ete$. Since $\dim_k\bar X\le\dim_kX<|k|$,
Proposition~\ref{prop:torsion-free} shows that $k[t]\bar x$ is
finite-dimensional for every $\bar x\in\bar X$. Thus $\bar X$ is a
nonzero torsion submodule of $U^{r-w}$. This proves (i).

For $e=1$ we have $\bar X=U^{r-w}$ with $r>w$, so $U$ is a torsion
module. The functor $T$ commutes with direct sums and $T(U')\ne0$ for
$U'\ne0$. Hence $U$ is indecomposable, and
Lemma~\ref{lem:torsion-pid} applies. In both cases
$\dim_kU\le\aleph_0$.
\end{proof}

In the proof of Theorem~\ref{thm:local} the idempotent $e$ lifts an
element of $\Lambda$, in which $t$ is central, so $te-et$ lies in
$\ideal$ and has image in $W(U)$. The module $U_f^{\rm loc}$ is
contained in $\widehat D\tens H$ and is torsion-free. By
Corollary~\ref{cor:torsion}(i), a module with a local endomorphism
ring obtained in this way from any torsion-free $R$-module has
dimension at least $|k|$. By (ii), no module $T(U)$ of uncountable
dimension below $|k|$ has a local endomorphism ring. In dimension
$\aleph_0<|k|$ there remain the modules $T(R[1/p]/R)$, whose
endomorphism rings we have not determined. For infinite $k$ there are
$|k|$ modules $R[1/p]/R$, and $|k|$ can be smaller than
$|k|^{\aleph_0}$. Both parts use the
endomorphism $t$ of $T(U)$. In the next proposition every
endomorphism is the sum of a scalar and a map of square zero.

\begin{proposition}\label{prop:square-zero}
Suppose that $A$ has a surjective algebra map onto
$k[X,Y]/(X,Y)^2$. For every infinite cardinal $\kappa$ there are
$|k|^\kappa$ pairwise nonisomorphic $A$-modules $M_i$ of dimension
$\kappa$ such that $\End_AM_i=k\oplus J_i$ for an ideal $J_i$ with
$J_i^2=0$. In particular the $M_i$ are indecomposable with local
endomorphism rings.
\end{proposition}
\begin{proof}
It suffices to treat $A=k[X,Y]/(X,Y)^2$, since restriction along a
surjection of algebras is fully faithful. Take the Kronecker
representations $T_i=(V_i,W_i;a_i,b_i)$ of Lemma~\ref{lem:kronecker}
and let $M_i=V_i\oplus W_i$ with
\[
 X(v,w)=(0,a_iv),\qquad Y(v,w)=(0,b_iv).
\]
Write an $A$-map $\psi\colon M_i\to M_j$ as a matrix with entries
$\psi_{11}\colon V_i\to V_j$, $\psi_{12}\colon W_i\to V_j$,
$\psi_{21}\colon V_i\to W_j$ and $\psi_{22}\colon W_i\to W_j$.
Comparing the first coordinates of $\psi X$ and $X\psi$, and of
$\psi Y$ and $Y\psi$, gives $\psi_{12}a_i=\psi_{12}b_i=0$. The images
of $a_i$ and $b_i$ span $W_i$, so $\psi_{12}=0$. The second
coordinates then give
\[
 \psi_{22}a_i=a_j\psi_{11},\qquad \psi_{22}b_i=b_j\psi_{11},
\]
with no condition on $\psi_{21}$. Thus $(\psi_{11},\psi_{22})$ is a
map of Kronecker representations $T_i\to T_j$. For $i=j$ it is a
scalar, and the maps with $\psi_{11}=\psi_{22}=0$ form an ideal of
square zero. For $i\ne j$ it is zero, so the image of $\psi$ lies in
$W_j$ and $\psi$ is not an isomorphism.
\end{proof}

The hypothesis holds for every local algebra $A$ with $A/J(A)=k$ and
$\dim_kJ(A)/J(A)^2\ge2$. Indeed $A/J(A)^2$ is then the sum of $k$ and
an ideal $V$ of square zero of dimension at least two, and a
surjective linear map $V\to k^2$ induces a surjection of algebras
onto $k[X,Y]/(X,Y)^2$. This includes the
commutative local algebras with residue field $k$ whose maximal ideal
needs at least two generators. It also holds for the group algebra of
a noncyclic finite $p$-group $G$ over a field of characteristic $p$.
Indeed $G$ maps onto $C_p\times C_p$ by the Burnside basis theorem,
and $k[C_p\times C_p]\cong k[x,y]/(x^p,y^p)$. The hypothesis fails for
every local algebra whose residue division algebra is larger than $k$,
for instance a proper purely inseparable extension of $k$. Indeed a
surjection of algebras induces a surjection of their quotients by the
radical, and a division algebra has no quotient other than itself
and zero.

\begin{question}\label{q:local}
Let $k$ be imperfect and let $\kappa<|k|$ be an infinite cardinal.
Does every algebra $A$ of infinite representation type have
$|k|^\kappa$ pairwise nonisomorphic indecomposable modules of
dimension $\kappa$ with local endomorphism rings?
\end{question}

The proof of Theorem~\ref{thm:perfect} uses the hypothesis on $k$ in
three places: to descend the bimodule of Enomoto's embedding to a
finite Galois extension $L$, to show that the scalar residue of an
endomorphism lies in $L$, and to descend Galois-stable subspaces. Over
an imperfect field the bimodule is defined over a finite normal
extension, and the purely inseparable part of the descent is not
covered by that argument.

\subsection{Further questions}

\begin{question}\label{q:artin}
Do the conjectures $1_\infty$ and $2_\infty$ of
\cite[pp.~96--97]{Sim03} hold for Artin algebras that are not algebras
over a field, and for right Artinian rings?
\end{question}

Our proof starts from a module over $A_{k(t)}$ and has no counterpart
when the base ring is not a field.

\begin{question}\label{q:explicit}
Is the function $b$ of Theorem~\ref{thm:uniform} bounded by an
explicit function of $n$?
\end{question}

The proof of Theorem~\ref{thm:uniform} obtains $b(n)$ from a search
for first-order proofs and gives no estimate of its size.

\begin{question}\label{q:order}
For which algebras $A$ can one take $\ord=R$ in
Theorem~\ref{thm:sums}?
\end{question}

The order~\eqref{eq:order} constructed in Section~\ref{sec:control}
lies in the residue division algebra $\Delta$ of a moving module of
least dimension. It equals $R$ if and only if $\Delta=K$, since $R$
is integrally closed. For such an algebra the factors of
\eqref{eq:realization} are matrix rings over $B[t,1/c]$.

%% file: finite.tex
\section{The finite criterion over a separably closed field}\label{sec:finite}

In this appendix $s$ is separably closed, except in
Lemma~\ref{lem:stabilizer-bound}, where it is any infinite field.
The same assumption on $s$ holds in
Appendices~\ref{sec:slots}, \ref{sec:descent} and~\ref{sec:mixed},
whereas Appendix~\ref{sec:covers} states its own assumptions.
In Appendices~\ref{sec:finite}--\ref{sec:mixed} modules
are finite, and we use Hom-finite, idempotent-complete additive $s$-linear
categories. By Krull--Schmidt, finite type (only finitely many
indecomposables up to isomorphism) is equivalent to having a finite
additive generator. Every finite division algebra over $s$ is a field
purely inseparable over $s$. Indeed its centre is a finite extension
of $s$, hence purely inseparable over $s$. It is separably closed,
since a finite purely inseparable extension of a separably closed field
is separably closed. A finite central division algebra splits over a
finite separable extension of its centre
\cite[Tags 0752 and 0750]{Stacks}. Here that
extension is the centre itself, so the division algebra is a matrix
algebra over its centre and hence equal to it.

\paragraph{Terminology.}
Let $\mathcal C$ be a category as above, let $D/s$ be finite purely
inseparable, and let $V$ be an additive $s$-linear functor from
$\mathcal C$ to finite right $D$-spaces. The \emph{fibre} of an object
$X$ of $\mathcal C$ is $V(X)$. A \emph{type} of an additive category is
an isomorphism class of its indecomposable objects; this word is used
in the same way in the later appendices. In this appendix, without
qualification, types are those of $\mathcal C$, except at the end of
the proof of Theorem~\ref{thm:layer}, where they are those of the upper
category $\mathcal W$ and its quotients. Module types, however, are
isomorphism classes of finite modules, and subfunctor types are
defined in Lemma~\ref{lem:sandwich}.

The \emph{map problem} is the category of $D$-linear maps
$u\colon D^c\to V(X)$ with $X$ in $\mathcal C$. A morphism from $u$ to
$u'\colon D^{c'}\to V(X')$ is a pair $(a,f)$ of a $D$-linear map
$a\colon D^c\to D^{c'}$ and a morphism $f\colon X\to X'$ with
$V(f)u=u'a$. The \emph{subspace problem} is the category of pairs
$(X,L)$ with $L\le_D V(X)$, whose morphisms $(X,L)\to(X',L')$ are the
morphisms $f\colon X\to X'$ with $V(f)L\subseteq L'$. In both problems
$\mathcal C$ is the \emph{lower category}, and its objects and
morphisms are \emph{lower objects} and \emph{lower maps}. In a morphism
$(a,f)$ of maps, $f$ is the lower map and $a$ is the \emph{source map}.
An invertible source map $a\in\GL_c(D)$ is a \emph{change of source}.
An object of the map problem with $X=0$ is a \emph{pure source}, and
the type of $D\to V(0)=0$ is the \emph{pure source type}. An object
of the map problem with $c=0$ and a pair $(X,0)$ of the subspace problem
are \emph{pure lower}.

More generally, let $H$ be a bifunctor on $\mathcal X\times\mathcal Y$
with finite-dimensional values, covariant in the first variable.
Consider the pairs $(X,Z)$ of an object $X$ of $\mathcal X$ and a
subfunctor $Z$ of $H(X,-)$. Their morphisms are the maps
$f\colon X\to X'$ in $\mathcal X$ for which $H(f,-)$ carries $Z$ into
$Z'$. For this pair of categories we call $\mathcal X$ the lower
category and $\mathcal Y$ the \emph{upper category}, and we speak of
lower and upper objects and of lower maps accordingly. The covariant
upper convention means that $H$ is covariant in the upper variable.
In the proof of Theorem~\ref{thm:layer} the first lower category is
$\mathcal U$ and the first upper category is $\mathcal W$.

Let $X$ be an indecomposable object of $\mathcal C$ with residue field
$L_X=\End X/\rad\End X$, a field by the above. The \emph{head} of a
lower map $f\colon X^n\to X^{n'}$ is the $n'\times n$ matrix over $L_X$
of the residues of its components. The head of an automorphism lies in
$\GL_n(L_X)$. A \emph{shear} is an automorphism $1+g$ of a lower object or
of a fibre, where $g$ vanishes outside one off-diagonal block of a
chosen direct sum decomposition. For a linear space $E$ of maps in one
such block, the shears $1+g$ with $g\in E$ form a \emph{vector group of
shears}, isomorphic to the additive group of $E$.

The \emph{action kernel} is the ideal of $\mathcal C$ of the morphisms
$f$ with $V(f)=0$. The quotient of $\mathcal C$ by this ideal is the
\emph{action image}, also called the \emph{faithful image}. Its
morphisms $X\to X'$ are the images of $\Hom_{\mathcal C}(X,X')$ in
$\Hom_D(V(X),V(X'))$.
The words fibre, lower object, lower map, upper and lower category,
head and pure source are used in the same sense in
\cite[\S\S4--6]{Tang}. There pure lower objects are also called pure
targets, and the action image is called the action quotient.

\begin{theorem}[Finite criterion]\label{thm:layer}
Let $C$ be a finite-dimensional $s$-algebra. If in each finite dimension
it has only finitely many isomorphism classes of indecomposables,
then it has finite representation type.
\end{theorem}

We give the field case of \cite[Theorem 1.4]{Tang}. Its main input
is the following field case of \cite[Theorem 4.2 and Lemma 4.3]{Tang}.

\begin{theorem}[Subspace theorem]\label{thm:subspace}
Let $D/s$ be finite purely inseparable. Let $\mathcal C$ be a
category as above of finite type and $V$ an additive $s$-linear
functor to finite right $D$-spaces. Consider $D$-linear maps
$u:D^c\to V(X)$. A morphism from $u$ to $u':D^{c'}\to V(X')$ is a pair
$(a,f)$ of a $D$-linear map $a:D^c\to D^{c'}$ and a morphism
$f:X\to X'$ with $V(f)u=u'a$. Suppose that for each fixed $X$
and $c$ there are only finitely many isomorphism classes of such
maps. Denote this hypothesis by $\mathrm{(NF)}$. Then the category of maps is of finite type,
as is the category of pairs $(X,L)$ for subspaces $L\le_D V(X)$
and all lower maps preserving these subspaces.
\end{theorem}

For fixed $X$ and $c$, two such maps are isomorphic exactly when they
lie in one orbit of $\Aut X\times\GL_c(D)$.
Splitting the kernel of $u$ leaves just one additional pure source
type alongside the subspace problem, since the map on the source
of an injection is uniquely determined by the lower map. Thus
$\mathrm{(NF)}$ can equivalently be tested on subspaces.
We deduce Theorem~\ref{thm:layer} from Theorem~\ref{thm:subspace}
in this appendix, following \cite[\S6]{Tang}. Appendices
\ref{sec:slots}--\ref{sec:mixed} prove Theorem~\ref{thm:subspace}
without using Theorem~\ref{thm:layer}.

\subsection{Two reductions used throughout}

A type with zero fibre splits off as a pure lower summand. On the
sum of one copy of each remaining type the action kernel lies in
the radical of the endomorphism algebra. Indeed off-diagonal
entries are radical and a unit cannot kill a nonzero fibre.
The same nilpotence bound works at all finite multiplicities.
Passage to the action image is full also on the subspace problem,
since preservation of a subspace only depends on the induced map.
Isomorphisms and idempotents lift through the nilpotent kernel.
Thus we can work in the faithful image when proving finite type.
The hypothesis $\mathrm{(NF)}$ also passes to the faithful image,
since the objects and their fibres are unchanged and isomorphisms
lift through the nilpotent kernel.

The second reduction bounds the dimension of a parameter space by
counting rational orbits.

\begin{lemma}\label{lem:stabilizer-bound}
Let $s$ be any infinite field.
Let an algebraic group $\Gamma$ over $s$ act on an $s$-variety $E$.
Let $E_0\subseteq E$ be a nonempty open subvariety isomorphic to an
open subvariety of $\mathbb A^n_s$. Suppose that a closed subgroup of
$\Gamma$ of dimension one acts trivially on $E_0$, and that $E_0(s)$
is contained in finitely many $\Gamma(s)$-orbits. Then
\[
 n\le\dim\Gamma-1 .
\]
\end{lemma}
\begin{proof}
Let $\bar s$ be an algebraic closure of $s$. Since $s$ is
infinite, $E_0(s)$ is dense in
$E_0\otimes_s\bar s$. Indeed $E_0$ contains a basic open
$\{g\ne0\}$ of $\mathbb A^n_s$. If a polynomial $f$ over $\bar s$ vanishes
on its $s$-points, so does each coordinate $f_j$ of $f$ in an
$s$-basis of $\bar s$. Then $gf_j$ vanishes on $s^n$, so $f_j=0$ by
the polynomial identity principle. Choose representatives
$p_1,\dots,p_m\in E_0(s)$ of the orbits meeting $E_0(s)$. Then
$E_0\otimes_s\bar s$ lies in the union of the closures of the orbits
$\Gamma_{\bar s}p_k$. It is irreducible of dimension $n$, so one of
these orbits has dimension at least $n$. Its stabilizer contains the
one-dimensional subgroup. All fibres of the orbit map
$\Gamma_{\bar s}\to\Gamma_{\bar s}p_k$ are cosets of the stabilizer,
so the orbit has dimension $\dim\Gamma$ minus that of the stabilizer,
which is at most $\dim\Gamma-1$.
\end{proof}

We apply Lemma~\ref{lem:stabilizer-bound} with $\Gamma$ a product of
unit groups of finite-dimensional $s$-algebras, or a semidirect
product of such a product with vector groups of shears. The unit
groups are automorphism groups, or general linear groups over finite
extensions of $s$ such as $\GL_n(L)\times\GL_c(D)$ for a head and a
change of source. A unit group is open in its algebra, so its
dimension is the $s$-dimension of the algebra, and vector groups of
shears add their $s$-dimensions. In each
application a common one-dimensional group of scalars acts trivially.
Through affine charts the lemma also applies to Grassmannians and flag
varieties, including those of spaces over a finite field extension of
$s$, viewed over $s$ by restriction of scalars. Only finitely many
rational orbits are assumed, and the number of geometric orbits may
be infinite.

\begin{lemma}[Prescribing part of a subfunctor]\label{lem:sandwich}
Let $H(X,-)$ be a finite-dimensional additive functor on an upper
category, covariant in a lower object $X$. Use all lower maps
respecting the chosen subfunctors. On a full additive subcategory
$\mathcal D$ of the upper category prescribe a subfunctor $L$ of
the restriction. In the covariant upper convention put
\[
 T_L(Y)=\sum_{U\in\mathcal D,\,a:U\to Y} H(X,a)L(U),\quad
 Q_L(Y)=\bigcap_{U\in\mathcal D,\,b:Y\to U}H(X,b)^{-1}L(U).
\]
For a contravariant functor reverse the arrows. All extensions are
obtained by inverse image of subfunctors of $Q_L/T_L$, and $Q_L/T_L$
is a bifunctor of the pair $(X,L)$ and the upper object. Here the
subfunctor types for $X$ are the subfunctors of $H(X,-)$ up to
automorphisms of $X$, and the types at fixed $(X,L)$ are taken up to
automorphisms of $X$ preserving $L$. Finiteness of subfunctor types
for each $X$ passes both to the prescribed part and to the remaining
problem at fixed $(X,L)$.
\end{lemma}
\begin{proof}
Composites $ba$ act on the prescribed part, so $T_L\subseteq Q_L$.
Identities give equality with $L$ on $\mathcal D$. Any extension
lies between the two bounds, which are themselves subfunctors.
A lower map $(X,L)\to(X',L')$ preserving the prescriptions carries
$T_L$ into $T_{L'}$ and $Q_L$ into $Q_{L'}$, which gives the
functoriality of $Q_L/T_L$.
It respects an extension exactly when it respects the resulting
quotient subfunctor. Minimal extension by $T_L$ therefore gives the
first finiteness assertion. For the second, every isomorphism of
extensions already respects the prescribed part by restriction.
\end{proof}

\subsection{Bricks in a minimal quotient}

Assume a counterexample to Theorem~\ref{thm:layer} exists and take
a quotient $C$ of smallest dimension still of infinite type. By
inflation and Krull--Schmidt there are only finitely many module types
in each bounded dimension, a condition denoted by (N).
Let $I$ be the last nonzero power of $J(C)$, which is nonzero since
$C$ is not semisimple. Then $IJ(C)=J(C)I=I^2=0$ and $B=C/I$ has
finite type. Write $X_j$ for its indecomposables and $S_i$ for its
simples. In the canonical sequence
\[
 0\to Y=IZ\to Z\to X=Z/IZ\to0,\quad
 X=\bigoplus_j X_j^{u_j},\qquad Y=\bigoplus_i S_i^{v_i},
\]
$Y$ is semisimple. For any extension of such $X$ by $Y$,
multiplication gives a map $I\otimes_B X\to Y$ by applying an element
of $I$ to a lift of a vector. It is independent of the lift, has
image $IZ$, and depends linearly on the extension class by the
pullback and pushout description of addition.

Let $c_{ij}$ be the dimension over $\End S_i$ of the image of
$\Ext_C^1(X_j,S_i)\to\Hom_B(I\otimes_B X_j,S_i)$. For each $i$ the
$v_i$ rows can be chosen independently from a space of dimension
$\sum_j c_{ij}u_j$. Surjectivity amounts to their linear independence
by semisimplicity. The canonical shapes are therefore the integral
points in the rational polyhedral cone
\[
 \mathcal K=\{(u,v)\ge0:v_i\le\textstyle\sum_j c_{ij}u_j\}.
\]
For each such shape the canonical extensions form a nonempty open
of $\Ext_C^1(X,Y)$. An isomorphism of middle terms preserves $IZ$,
so (N) gives finitely many $\Aut X\times\Aut Y$ orbits.
On this open the scalars $(\lambda,\lambda)$ with $\lambda\in s^\times$
act trivially. Lemma~\ref{lem:stabilizer-bound} therefore implies that
the integral quadratic form
\[
 q(u,v)=\dim_s\End_B X+\dim_s\End_B Y-\dim_s\Ext_C^1(X,Y)
\]
is positive at all nonzero integral points of $\mathcal K$, including
those with $Y=0$. In fact $q(z)\ge\epsilon\|z\|^2$ on $\mathcal K$
for some $\epsilon>0$. Rational approximation gives nonnegativity.
A nonzero real zero in the relative interior of a face would be in
the radical of the polar form restricted to its span, by varying in
both directions. That radical is rational, so a nearby nonzero
rational zero in the same face would contradict positivity after
scaling. Use compactness on the unit sphere.

For the class $\zeta$ of the canonical extension, a pair of
endomorphisms $(a,b)$ on the ends lifts precisely if
$a^*\zeta=b_*\zeta$, by pullback and pushout. Hence
$\dim_s\End_C Z\ge q(u,v)$. If $Z$ is a brick, meaning that
$\End_C Z$ is a division ring, evaluation at any nonzero vector embeds
this ring linearly in $Z$. Since $\dim_s Z$ is linear in the
multiplicities, the quadratic lower bound bounds all brick dimensions.
There are finitely many bricks by (N).

\subsection{The first torsion class of infinite type}

A torsion class in the finite module category is closed under quotients,
finite sums and extensions. Each such class is generated under extensions
by its bricks. Indeed for a nonzero nonunit endomorphism of a nonbrick
the image and cokernel are shorter quotients. Induct on length.
There are consequently only finitely many torsion classes. On a
saturated chain from zero to all finite modules take the first member
$\mathcal V$ of infinite type and its immediate predecessor
$\mathcal U=\add M$. Put
\[
 \mathcal G=\mathcal U^\perp
    =\{Y:\Hom_C(\mathcal U,Y)=0\},\qquad
 \mathcal W=\mathcal V\cap\mathcal G .
\]
For a torsion class $\mathcal T$, the sum $t_{\mathcal T}Z$ of all
submodules of $Z$ lying in $\mathcal T$ belongs to $\mathcal T$ and the
quotient belongs to $\mathcal T^\perp$, by taking inverse images.
Apply this to $\mathcal T=\mathcal U$ and a module $Z\in\mathcal V$
not in $\mathcal U$. Then $Z/t_{\mathcal U}Z$ is a nonzero quotient
of $Z$ in $\mathcal V\cap\mathcal G$, so $\mathcal W\ne0$.

Choose a shortest nonzero $S\in\mathcal W$. Images of its endomorphisms
lie in $\mathcal W$, so $S$ is a brick. All proper quotients are in
$\mathcal U$ by taking their torsion-free quotients. The cover gives
\[
 \mathcal V\cap{}^\perp S=\mathcal U,\qquad
 \mathcal V=\Filt(\mathcal U\cup\{S\}).
\]
Here $\,{}^\perp S$ denotes vanishing of Hom into $S$, and $\Filt$
denotes finite filtrations by the indicated objects. Both displayed
constructions give torsion classes between the two ends, as is seen
for quotients by taking the image filtration. The first misses $S$,
the second contains it.

The category $\Filt(S)$ is wide, that is, closed under extensions
and under the kernels and cokernels of its maps. A nonzero map
from $S$ to a filtered object is monic with filtered cokernel,
by composing with the final projection to $S$ and inducting if the
composite is zero. Dually a nonzero map to $S$ is epic with filtered
kernel. For a general map restrict to the first copy of $S$ in the
source, quotienting the target by its image if nonzero. Induction on
the source length gives the assertion for the induced map. If the
restriction was zero the original kernel is an extension of the new
kernel by $S$, and otherwise the two kernels are isomorphic.

In fact $\mathcal W=\Filt(S)$. We induct on the length of
$0\ne Z\in\mathcal W$. Let $0\to N\to Z\to H\to0$ be the last step
of a filtration as above, taking the steps nonzero, so $H\ne0$ and
$N$ is shorter than $Z$.
Then $N\in\mathcal W$ and is $S$-filtered by induction. If $H=S$
we are done. Otherwise $H\in\mathcal U$ and the intersection formula
gives a nonzero map $Z\to S$. It is nonzero on $N$, hence surjective
there with filtered kernel. Its kernel on $Z$ is an extension of $H$
by that kernel and belongs to $\mathcal G$ as a submodule. Thus this
kernel is in $\mathcal W$. It is shorter than $Z$ because the map
$Z\to S$ is nonzero, so induction applies. The converse inclusion
follows from extension closure.

\subsection{A finite injective cogenerator}

Choose a minimal left $\mathcal U$-approximation $f:C\to P$ of the
regular module. Take a basis of $\Hom_C(C,M)$ and delete redundant
summands using Fitting decomposition. Thus all maps into $\mathcal U$
factor through $f$, and $af=f$ implies $a$ invertible.
Any extension of $P$ by $T\in\mathcal U$ splits. Lift $f$ to the middle
term using projectivity, factor the lift through $f$, and use minimality
on projecting back to $P$. In a minimal projective presentation
$P_1\xrightarrow{d}P_0\xrightarrow{\pi}P$ lift $f$ to $g:C\to P_0$.
For $T\in\mathcal U$ the map
\[
 \Hom_C(P_0,T)\longrightarrow \Hom_C(P_1,T)\oplus\Hom_C(C,T),
                \qquad h\longmapsto(hd,hg)
\]
is surjective. For $a:P_1\to T$ put $L=a(\ker d)$. The induced
map $\im d\to T/L$ extends to $P_0$ by $\Ext_C^1(P,T/L)=0$.
Lift to $h:P_0\to T$. Then
\[
 L=(a-hd)(\ker d)=(a-hd)(P_1)\subseteq J(C)L
\]
since $hd\equiv a$ modulo $L$ and, by minimality of the presentation,
$\ker d\subseteq J(C)P_1$, whence
$(a-hd)(\ker d)\subseteq J(C)(a-hd)(P_1)$. Thus $L=0$ by Nakayama's
lemma. Correct the second
component by adding a map through $\pi$, using $f$.

Write $\nu$ for the Nakayama functor on projectives, so that
$\Hom_C(Y,\nu P_i)$ is naturally dual to $\Hom_C(P_i,Y)$ over $s$.
Dualizing the surjection gives
\[
 Q=\ker\bigl((\nu d,\nu g):\nu P_1\oplus\nu C\to\nu P_0\bigr)
               \in\mathcal G .
\]
Projection to $\nu C$ is a right $\mathcal G$-approximation.
Indeed $\Hom_C(P,Y)=0$ for $Y\in\mathcal G$ gives surjectivity of
$\Hom_C(Y,\nu P_1)\to\Hom_C(Y,\nu P_0)$.
Make the approximation right minimal, with domain $Q_0$. Then
$\Ext_C^1(\mathcal G,Q_0)=0$. Extend the approximation across any
such extension by injectivity of $\nu C$ and factor back through the
approximation using extension closure of $\mathcal G$. Right minimality
gives a retraction. Every member of $\mathcal G$ embeds in a sum of
copies of $Q_0$ by the cogenerator property of $\nu C$.

Now $I_0=t_{\mathcal V}Q_0\in\mathcal W$. Embeddings of objects of
$\mathcal W$ into sums of $Q_0$ land in sums of $I_0$. Also
$\Ext_C^1(Y,I_0)=0$ for $Y\in\mathcal W$ by the vanishing of
$\Hom_C(Y,Q_0/I_0)$ and $\Ext_C^1(Y,Q_0)$. This is the required
injective cogenerator. In the opposite abelian category it gives a
projective generator. Covering an object and the kernel of the cover
by finite sums of the generator gives a two-term presentation, so
Hom from the generator identifies that category with finite modules
over its endomorphism algebra on the appropriate side. Dualizing over
$s$ and passing to a basic algebra, $\mathcal W$ is a finite module
category for a local algebra, since $S$ is the only simple.

A nonsplit self-extension of $S$ has a unique simple subobject in
$\mathcal W$. Hence (N) gives finitely many endpoint orbits on its
nonzero extension classes. Put $d_0=\dim_s\End_C S$. If
$\Ext_C^1(S,S)\ne0$, apply Lemma~\ref{lem:stabilizer-bound} to
$\Aut_C S\times\Aut_C S$ acting on the nonzero classes, where the scalars $(\lambda,\lambda)$ with
$\lambda\in s^\times$ act trivially. It gives
$\dim_s\Ext_C^1(S,S)\le2d_0-1$. This is also the intrinsic
extension space by extension closure and fullness. Its dimensions over
the division ring on either side are at most one. For the corresponding
basic local algebra $R$ this means that $\mathfrak r/\mathfrak r^2$
for $\mathfrak r=J(R)$ has dimension at most one on each side over
$R/\mathfrak r$, by applying Hom into the simple to the radical
sequence. If $\mathfrak r\ne0$, Nakayama gives
$\mathfrak r=Rx=xR$ for any lift of a generator, and hence
$\mathfrak r^i=Rx^i=x^iR$ for all $i$. A nonzero element of $R$ has
valuation $i$ if it lies in $\mathfrak r^i\setminus\mathfrak r^{i+1}$.
Each element of valuation $i$ is a unit times $x^i$ on either side.
Finite presentation
matrices diagonalize by choosing a nonzero entry of least valuation
and clearing its column and row by left and right multiples.
The indecomposables are among the $R/\mathfrak r^i$ up to the
nilpotence index. Hence $\mathcal W$ has finite type.

\subsection{From extensions to subspaces}

For $X\in\mathcal U$ and $Y\in\mathcal W$ put
$H(X,Y)=\Ext_C^1(Y,X)$. A module $Z\in\mathcal V$ has a canonical
extension $\zeta$ of $Y=Z/t_{\mathcal U}Z$ by $X=t_{\mathcal U}Z$.
Assign to it the pair
\[
  \bigl(X,\im(\mathcal W(-,Y)\xrightarrow{\zeta}H(X,-))\bigr),
\]
with all maps on $X$ carrying the specified subfunctor into the next.
This is a full, essentially surjective functor. Indeed evaluation on
a finite additive generator $G$ of $\mathcal W$ identifies the finite
functors with modules over its endomorphism algebra. A map preserving
images lifts from the source representable through the target
representable by projectivity. Yoneda gives a map on $Y$ equating
pushout and pullback, hence a middle map. Conversely any subfunctor
is the image of a representable, hence comes from an extension.
Its middle term is in $\mathcal V$ and has torsion part exactly $X$
by orthogonality. For each $X$ the same representable at
$G^{\oplus b}$ suffices, with $b=\dim_s H(X,G)$, by padding generators
with zeros. Thus (N) gives finitely many subfunctor types over each $X$.

The kernel consists of the maps killing $X$, exactly the maps factoring
through $\mathcal W$. On objects without $\mathcal W$-summands this
ideal is nilpotent. In a composite of $j+1$ such maps the $j$
intervening matrices between sums of $G$ are radical, since an
invertible component would split off the corresponding summand.
Take $j$ with $J(\End_C G)^j=0$. Hence for $Z,Z'\in\mathcal V$ without
$\mathcal W$-summands the functor maps $\Hom_C(Z,Z')$ onto the maps
of the corresponding pairs, with nilpotent kernel on $Z\oplus Z'$.
So $Z$ is indecomposable exactly when its pair is, and every
isomorphism of the pairs of $Z$ and $Z'$ lifts to an isomorphism
$Z\cong Z'$. Thus finite type for the pairs implies finite type for
$\mathcal V$ after restoring the finitely many indecomposables of
$\mathcal W$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:layer}]
Order the indecomposables of the upper category $\mathcal W$ by
increasing dimension. At each stage quotient the surviving category
by maps through the types already removed. These ideals on the
survivors are radical and nilpotent, so the quotient remains
idempotent complete with the same surviving types. On the next
object $U$ every nonunit endomorphism factored through its smaller
image in the original wide category. The remaining endomorphism
ring $D$ is therefore the residue division ring, a finite purely
inseparable field over $s$.

Start with lower category $\mathcal U$. At each stage choose
$L\le_D H(X,U)$, a right subspace by contravariance. By
Lemma~\ref{lem:sandwich} applied to $\add U$, the subspace problem
inherits $\mathrm{(NF)}$. This is where Theorem~\ref{thm:subspace}
is used. It gives finite type for the new lower category of pairs
$(X,L)$, still idempotent complete since idempotents split both $X$
and $L$. Replace $H$ by the bifunctor $Q_L/T_L$ of that lemma.
It vanishes at $U$, so factors through the next upper quotient.
The inverse-image correspondence respects all maps and preserves
finiteness over each fixed lower object.

After finitely many steps the upper category is zero. The remaining
problem is the final lower category of finite type. This contradicts
the choice of $\mathcal V$ and proves the theorem subject only to
the subspace theorem proved in
Appendices~\ref{sec:slots}--\ref{sec:mixed}.
\end{proof}

%% file: slots.tex
\section{The order on the slots and the choice of ties}\label{sec:slots}

In this appendix \(s\) is separably closed, as in
Appendix~\ref{sec:finite}. We work in the faithful image of the
action in Theorem~\ref{thm:subspace}, with zero fibres removed, and
assume \(\mathrm{(NF)}\) throughout. Recall that the indecomposables
of \(\mathcal C\) are called \emph{types}. For a representative \(X_i\) of type
\(i\), write
\[
 W_i=V(X_i),\qquad R_i=\End(X_i)\subseteq\End_D(W_i),\qquad
 J_i=\rad R_i,\qquad L_i=R_i/J_i .
\]
View the finite purely inseparable extensions \(D,L_i\) of \(s\) in
one algebraic closure and put
\[
 F_i=L_iD,\qquad d=[D:s],\qquad l_i=[L_i:s],\qquad
 f_i=[F_i:s],\qquad \nu_i=\frac{f_i^2}{l_i d}.
\]
The type is \emph{matched} if \(L_i=D\). We may restrict to any set
of types by taking zero multiplicities elsewhere.

We first give the matrix description, following
\cite[\S\S 4.1--4.3, Lemmas 4.4--4.9]{Tang}. Two details will matter
in the proof of Proposition~\ref{prop:slots}\textup{(iii)}
and~\textup{(iv)}. The radical spaces are linear over \(D\) even when scalar
matrices are missing from the corners, and their generators can be
chosen to control the individual entries of products.

\subsection{Layers and the matrices of the radical}

Take the nonzero successive quotients of \(J_i^a W_i\), in order
starting with \(a=0\), and call them \emph{layers}. To speak of entries
between layers we fix \(D\)-linear splittings of the flags. A position
in a matrix space is \emph{supported} if some matrix in the space has
a nonzero entry there. A matrix unit is \emph{available} if it belongs
to the space. We use column vectors, so the position of an arrow
\(p\to q\) is \((q,p)\).
Call a line of matrices supported on exactly two positions, neither
available individually, a \emph{thin direction}.

\begin{proposition}\label{prop:slots}
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every layer of \(W_i\) is the simple \(s\)-central \(L_i\)-\(D\)-bimodule
  \(F_i\). If there are \(r_i\) layers, then \(r_i\nu_i<4\).
  At an unmatched type \(R_i=L_i\), \(W_i=F_i\), and
  \(\nu_i=\operatorname{char}s\in\{2,3\}\). The two possibilities are
  \(\mathrm{UP}\), with \(D\subsetneq L_i=F_i\), and
  \(\mathrm{DOWN}\), with \(L_i\subsetneq D=F_i\).
  If one layer is chosen at each of several distinct types and all
  entries between the chosen layers vanish in both directions, then
  \(\sum_i\nu_i<4\) over those types.
\item At a matched type the layers give \(r_i\leq 3\) one-dimensional
  \emph{slots} \(i_1,\ldots,i_{r_i}\) over \(D\). We call the types
  with one, two or three slots singletons, doubles or triples.
  In suitable flag bases \(R_i\) consists of \(DI\) plus the full
  strictly lower triangle, with one other possibility for a triple.
  In that case, called a \emph{tied triple}, we have
  \[
   N=E_{21}+E_{32},\qquad J_i=DN+DE_{31},\qquad
   R_i=\{aI-\delta_i(a)E_{32}\mid a\in D\}+J_i
  \]
  for an \(s\)-derivation \(\delta_i\) of \(D\).
\item On the matched types each radical matrix space is \(D\)-linear.
  On removing the span of its available units, the space on the
  remaining positions is zero, a line supported on two positions,
  or a plane on the three diagonal positions between distinct triples.
  The plane has one equation with all three coefficients nonzero.
  In the line case the two entries match two source slots with two
  target slots in increasing order. Between distinct types, moving
  any supported position down or to the left, or both, by a nonzero
  total distance within the rectangle gives an available unit.
\item On the set of matched slots, put \(p<q\) if the entry \(p\to q\)
  is supported in the radical. This is a strict partial order and
  \(i_1<\cdots<i_{r_i}\) at each type.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \textup{(i)} and \textup{(ii)}]
Omit the index \(i\). The kernel of multiplication
\(L\otimes_s D\to F\) is nilpotent. In positive characteristic a
common Frobenius power sends every tensor into \(s\), hence kills
each element of the kernel, which is finitely generated. In
characteristic zero both extensions are trivial. Thus \(F\) is the
only simple module for this tensor product.

Suppose a layer has composition length \(m\) over \(L\otimes_s D\).
Take \(n\) copies and lift all maps from \(D^c\) into this layer of
the sum by a fixed section. An isomorphism of the lifted maps gives,
on the layer, the action of a head in \(\GL_n(L)\) and a change
of source in \(\GL_c(D)\). The parameter space has \(s\)-dimension
\(mfnc\). The common \(s\)-scalars act trivially, so
Lemma~\ref{lem:stabilizer-bound} gives
\[
 ln^2+dc^2-mfnc>0 .
\]
Take \(c=mfn/(2d)\) with \(n\) clearing the denominator. We obtain
\(m^2\nu<4\), which implies \(m=1\) since
\(\nu=[F:L][F:D]\geq 1\).

With \(n\) even, choose independently a half-dimensional
\(D\)-subspace in each of the \(r\) amplified layers and lift their
direct sum using the splittings. Its associated graded recovers all
the chosen subspaces. The same head in \(\GL_n(L)\) acts on each, and
the common \(s\)-scalars act trivially. Consequently
Lemma~\ref{lem:stabilizer-bound}, on affine charts of the
Grassmannians, gives \(rf^2 n^2/(4d)<ln^2\), as claimed. If \(L\ne D\),
the product \([F:L][F:D]\) is a nontrivial power of the
characteristic less than four. This gives the stated two cases and
\(r=1\). Faithfulness then gives \(J=0\).

For the last assertion of \textup{(i)}, take arbitrary maps with
source \(D^c\) into the chosen layers at multiplicities \(n_i\),
setting all other input rows to zero. Projecting back to these layers
leaves only the separate heads and the common source transformation.
The common \(s\)-scalars act trivially, so
Lemma~\ref{lem:stabilizer-bound} gives
\[
 dc^2+\sum_i(l_i n_i^2-f_i n_i c)>0 .
\]
Putting \(n_i=f_i c/(2l_i)\) for a suitable positive \(c\) proves the
assertion.

At a matched type the two scalar actions on each layer coincide by
pure inseparability. In fact every nonzero left \(R\)-submodule \(U\)
of \(W\) is a term of the flag. Choose \(a\) with \(U\subseteq J^aW\)
and \(U\not\subseteq J^{a+1}W\). Simplicity as a left module gives
\(J^a W=U+J^{a+1}W\), so nilpotence gives equality with \(U\).
Every adjacent subdiagonal entry occurs in the radical since
\(J(J^a W)=J^{a+1}W\). Over the infinite field \(s\) a finite union
of proper linear subspaces cannot exhaust \(J\). Thus for \(r>1\)
we can choose one element nonzero at all these entries. A vector
lifting a generator of the top and its successive images give a
basis in which the element is the shift \(N=\sum_{j<r}E_{j+1,j}\).

For \(r=3\), multiplying \(N^2=E_{31}\) by lifts of the residue
field gives \(DE_{31}\). The projection of \(J\) on the two
adjacent entries is \(D\)-linear by the same multiplication and
contains \((1,1)\). This gives the two radicals in \textup{(ii)}.
For \(r=2\) the same argument gives \(DE_{21}\). With the full
strict triangle we can subtract it from any residue lift. In the
tied case there is a unique lift with zero strict first column,
of the form \(aI-\delta_i(a)E_{32}\). These lifts are closed under
addition and multiplication and include \(sI\). Comparing the
\((3,2)\)-entries proves the derivation rule.
\end{proof}

\begin{lemma}\label{lem:slot-cross}
The morphism spaces between distinct matched types are \(D\)-linear.
\end{lemma}

\begin{proof}
We need two consequences of \(\mathrm{(NF)}\) for distinct triples
\(X,Y\), before using any order between their slots. Write \(B\)
for the space from \(X\) to \(Y\) and \(G'\) for the reverse space.

First, if position \((1,3)\) is not supported in \(B\), then \(G'\ne0\).
Indeed, if \(G'=0\), take multiplicity two at each type. Form the
direct sum of the graph of the identity between \(X_3\) and \(Y_1\)
and one line at each of \(X_1,X_2,Y_2,Y_3\). Project the image of
each summand under an isomorphism to its own rows. On the graph
only the two invertible heads act, so they must agree. On each
singleton row the head must carry its line onto the corresponding
line. Fix the first three lines to be the coordinate lines and
their diagonal in \(D^2\). The common head is scalar, leaving
infinitely many choices for the fourth line inequivalent.

Second, \(B\) cannot consist of lower triangular matrices with
diagonal image \(D\alpha\) for \(\alpha_1\alpha_2\alpha_3\ne0\).
An element with diagonal \(\alpha\) is invertible as a matrix.
Composing it with a reverse map gives a radical endomorphism,
so every reverse matrix is strictly lower triangular. Use the
graphs of \(L_z=\operatorname{diag}(0,1,z)\) from \(X\) to \(Y\).
For \(z\in D\) these graphs \(\Gamma_z\subset W_X\oplus W_Y\) are
three-dimensional \(D\)-subspaces of \(V(X\oplus Y)\). Since \(D\) is
infinite, \(\mathrm{(NF)}\) gives \(z\ne w\) with \(\Gamma_z\) and
\(\Gamma_w\) isomorphic. An isomorphism from the graph for \(z\) to that for \(w\), with
diagonal blocks \(A,C\) and off-diagonal blocks \(b\in B\),
\(g\in G'\), satisfies
\[
 b+CL_z=L_w(A+gL_z).
\]
Writing \(a,c\ne0\) for the heads of \(A,C\) and \(t\alpha\) for
the diagonal of \(b\), we get \(t\alpha_1=0\), \(t\alpha_2+c=a\)
and \(t\alpha_3+cz=wa\). Hence \(z=w\), a contradiction.

Only the case of two tied triples needs proof of linearity, since
otherwise one end supplies all scalar matrices. Denote their
derivations by \(\delta,\eta\), in source and target order.
Every nonzero space in either direction contains \(DE_{31}\).
For a matrix with its first nonzero row \(i\) and rightmost nonzero
entry in that row at column \(j\), multiplying on the left by
\(N^{3-i}\) and on the right by \(N^{j-1}\) isolates that entry
at \((3,1)\). We call this position \((i,j)\) the
\emph{leading position} of the matrix. Residue lifts supply all
multiples. If some \(b\in B\) has \(b_{13}\ne0\), the nine matrices
\(N^u b N^v\), \(0\le u,v\le2\), have distinct leading positions
in row-increasing, column-decreasing order. Left residue lifts
multiply their leading entries by arbitrary scalars while preserving
all earlier zeros. Successive elimination gives the whole rectangle.

Otherwise the first test gives \(E_{31}\in G'\). For \(b\in B\),
the two radical endomorphisms
\[
 E_{31}b=b_{11}E_{31}+b_{12}E_{32},\qquad
 bE_{31}=b_{23}E_{21}+b_{33}E_{31}
\]
force \(b_{12}=b_{23}=0\) by tiedness. Thus \(B\) is lower
triangular. If \(b_{11}=0\), left multiplication by
\(aI-\eta(a)E_{32}+\eta(a)N\) gives \(ab\). If \(b_{33}=0\),
right multiplication by \(aI-\delta(a)E_{32}\) suffices.
If \(b_{22}=0\), the error in using the left lift is a multiple
of \(E_{32}b=b_{21}E_{31}\), which can be removed.
The diagonal image is \(D\)-linear by the residue actions.
In dimension at least two it is the sum of the kernels of two
independent coordinate functionals. Lifting such a decomposition
and using the strictly lower remainder proves closure under all
scalars. In dimension at most one either a coordinate vanishes
identically or the second test applies.
\end{proof}

\begin{lemma}\label{lem:strict-multiples}
In a rectangle between distinct matched types, every strict move
down or left from a supported position gives an available unit,
including moves in both directions.
\end{lemma}

\begin{proof}
For \(n\) source and \(m\) target slots identify
\[
 E_{ij}\longleftrightarrow x^{i-1}y^{n-j}
   \quad\text{in}\quad D[x,y]/(x^m,y^n).
\]
By Lemma~\ref{lem:slot-cross} and the two shifts the space is an
ideal \(I\). Call the divisibility-minimal monomials in its support
\emph{steps}. There are at most three since \(m,n\le3\).
We show that every proper multiple of a step belongs to \(I\)
individually. This suffices since every supported monomial is
divisible by a step. With one step, an element involving it is that
monomial times a unit.

With two steps remove their greatest common monomial \(x^u y^v\)
by taking the inverse image of \(I\) under multiplication by it
from the smaller box \(x^M=y^N=0\), \(M=m-u,\ N=n-v\).
Every supported monomial of \(I\) is divisible by a step and hence
by \(x^u y^v\). Multiplication by \(x^u y^v\) is injective on the
smaller box, so \(I\) is \(x^u y^v\) times the inverse image, and
division by \(x^u y^v\) matches their supports.
The inverse image is an ideal with steps \(x^a,y^b\), \(a,b>0\).
Choose an element involving both, possible over the infinite
field \(D\). Assign each further term to one of the steps dividing
it. This writes the element as \(x^a U+y^b V\) with both factors
\(U,V\) units. Thus \(x^a\) and \(y^b\) are associates modulo the
ideal. If \(a=b=2\), multiplication by either variable kills both
classes. Otherwise interchange variables to have \(a=1\). For
\(b=2\), the class of \(x\) is associated to \(y^2\), so both
\(yx\) and \(x^2\) vanish. For \(b=1\) the same conclusion holds
if either side of the box has length two.

The remaining case is the original three by three box with steps
\(E_{12},E_{23}\). Position \((1,3)\) is not supported. The first test
in Lemma~\ref{lem:slot-cross} and the shift extraction there give
a reverse \(E_{31}\). Multiply a forward matrix involving both
steps by this reverse unit on either side. Subtracting multiples
of \(E_{31}\) gives a nonzero multiple of \(E_{32}\) at the source
and of \(E_{21}\) at the target. Both radicals are therefore full.
For each step we can now select its row and put it into any later
row by left multiplication. The step is the rightmost nonzero
entry of its row, so successive shifts to the left and elimination
give every required unit in the later row. Selecting its column
and placing it in any earlier column gives the remaining units
by downward shifts.

Three steps must be the diagonal of a three by three box.
The projection onto them has dimension at least two by the
second test in Lemma~\ref{lem:slot-cross}. Its two shifts span the
degree-three level. Otherwise a nonzero annihilator \((a,b)\)
would place the projection in the kernels of both \((0,a,b)\)
and \((a,b,0)\), independent rows. Lift the two degree-three
monomials modulo \(x^2y^2\), multiply once more to obtain \(x^2y^2\),
then subtract the degree-four terms from the lifts.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:slots}]
By Lemma~\ref{lem:strict-multiples}, after subtracting individual
units only steps can remain. They match their source and target
slots in increasing order by divisibility. On two positions one
gets either both units or a line using both. On three diagonal
positions the projection has dimension at least two. A plane
containing an axis reduces to the preceding case on the other
two positions. Otherwise its equation has all coefficients
nonzero and any two of its three two-position lines span it.
The description of the radicals within a type follows directly
from \textup{(ii)}.

Every supported
entry is realized by a unit or a
representative of a thin direction. Each such matrix has at most
one nonzero entry in each row and column. Thus a specified path
of entries in a product of these matrices contributes its nonzero
product without cancellation. This proves transitivity. A cycle
\(p<\cdots<p\) would then give a nonzero diagonal entry at \(p\) in
some \(J_i\), whereas \(J_i\) is strictly lower triangular by
\textup{(ii)}. The shifts order each type.
\end{proof}

\subsection{Incomparable slots}

For the remainder of this section we work on the matched types.
Write \(p\parallel q\) for incomparability. Form a multigraph with
the doubles and triples as vertices. For each \(p\parallel q\)
on these types put an edge between their types with incidences
marked \(p,q\). A walk is \emph{admissible} if at each interior
visit the entering and leaving marks differ. For a cyclic walk
require this also at the join. The following use of the head
equations of \cite[Lemmas 4.10 and 4.11]{Tang} includes walks with
repetitions.

\begin{lemma}\label{lem:slot-walks}
There is no nonempty admissible cyclic walk and no positive-length
admissible walk from a triple to a triple, even the same triple.
In particular all slots of all triples together form a chain.
\end{lemma}

\begin{proof}
Give type \(i\) multiplicity \(n_i\). A change of coefficients has
the same invertible head in \(\GL_{n_i}(D)\) at every slot of that
type. On disjoint sets of slots choose independent subspaces and
take their direct sum. Under an isomorphism, project the image of
each summand to its own set of slots. The corresponding principal
block is invertible by triangularity in any linear extension of
the slot order. Thus it takes the summand onto the corresponding
target subspace. On mutually incomparable slots just the heads
act. If the set has at most one strict comparison, we may also
allow an arbitrary shear in that position, independently of all
other sets. These transformations form a group, the semidirect
product of \(\prod_i\GL_{n_i}(D)\) with the additive groups of the
allowed shears. Its dimension over \(D\) is \(\sum_i n_i^2\) plus the
dimensions of the shears, and the common scalars in \(s^\times\) act
trivially.

We count dimensions over \(D\), so each displayed dimension is
multiplied by \(d\) over \(s\). Lemma~\ref{lem:stabilizer-bound}
and \(\mathrm{(NF)}\) forbid any choice for which the sum of the
Grassmannian dimensions reaches the group dimension, since at
least the common \(s\)-scalars are lost. Unused types have
multiplicity zero. We write \(\operatorname{Gr}(a,b)\) for the
Grassmannian of \(a\)-planes in \(D^b\).

An admissible simple cycle, including a cycle of length two, is
impossible. Give each vertex multiplicity \(h\) and put
\(\operatorname{Gr}(h,2h)\) on the two marked slots of each edge.
The slot sets are disjoint and each edge contributes \(h^2\), the
cost of one head.

For an admissible simple path on distinct vertices the analogous
count falls short by \(h^2\), also for a single vertex. Take
\(h=2m>0\). We describe two ways to gain \(h^2/2\) at an end.
\begin{enumerate}
\item At a triple use \(\operatorname{Gr}(m,h)\) at each of two
unused slots.
\item Attach a walk leaving and returning at the same slot \(x\)
of the endpoint, different from its path mark. Its \(n\ge1\)
interior vertices are distinct, disjoint from the path and from
any other attachment, and have distinct entering and leaving
marks. Give them multiplicity \(m\). Use
\(\operatorname{Gr}(h,h+2m)\) on \(x\) and its two neighbours
around the walk. The neighbours are different slots even for
\(n=1\), and both are incomparable with \(x\). Hence at most
one shear of dimension \(m^2\) is needed. Put
\(\operatorname{Gr}(m,2m)\) on each of the \(n-1\) interior
edges. Subtracting the extra heads and shear gives at least
\[
 h^2+(n-1)m^2-nm^2-m^2=h^2/2 .
\]
\end{enumerate}
Call the second attachment a loop at \(x\). With one attachment
at each end we obtain a contradiction. For a path of length zero
we use two loops at different slots, or one loop at a triple and
the two unused slots of the triple.

Now choose a shortest nonempty admissible cyclic walk, if one
exists. At two visits to a repeated vertex the ordered pairs of
marks are reverses of each other. Indeed neither arc between the
visits can close admissibly. This also excludes three visits.
Two repeated vertices cannot interlace in the order
\(A_1,B_1,A_2,B_2\), where subscripts count visits. The forward
arc \(A_1 B_1\) followed by the reverse of the arc \(A_2 B_2\)
would close admissibly at both ends and be shorter.
If a vertex repeats, an innermost pair of visits therefore bounds
a loop whose interior vertices occur nowhere else. Follow the
complementary arc from its base until the first repetition on
that arc, possibly the return to the base. The repeated portion
is another loop, and the initial portion is a simple path
connecting their bases. The path marks differ from the loop marks
at the joins. If the bases agree, the loops have different marks
there. This is one of the forbidden configurations above. A walk
with no repetition was already excluded by the simple cycle count.

Finally a shortest positive admissible walk between triples has
no interior triple. At a first repetition of an interior vertex,
the repeated portion must be a loop, since otherwise it would
close admissibly. Its initial path starts at a triple, giving
the two attachments above. Without an interior repetition we have
a simple path between distinct triples, an admissible cyclic walk,
or a loop based at a triple. All three are impossible. A single
edge between triples is in particular forbidden.
\end{proof}

\begin{lemma}\label{lem:slot-double}
At most one slot of each triple is incomparable with any slot of
any double.
\end{lemma}

\begin{proof}
Suppose \(a_i<a_j\) on a triple \(A\) are incomparable with slots
of doubles \(B,C\), respectively. For \(B\ne C\) take multiplicities
\(4,2,2\). On each incomparable pair take a three-plane in
\(D^4\oplus D^2\) projecting injectively to the first factor and
surjectively to the second. This is a nonempty open condition,
as seen by graphing a surjection from a three-plane in \(D^4\).
Add a two-plane at the remaining slot of \(A\) and a line at the
unused slot of each double. The dimension count is
\[
 9+9+4+1+1=24=4^2+2^2+2^2 ,
\]
which is impossible.

If \(B=C\) and the two marks on the double differ, we get a
cycle of length two. For the same mark \(b\), give the double
multiplicity four, split as \(B_1\oplus B_2\) with dimensions two
each. Use \(B_1\) at \(b\) for the earlier three-plane and \(B_2\)
there for the later one. At the other slot of the double use the
same splitting and put a line \(\ell_1\subseteq B_1\) in direct sum
with a line \(\ell_2\subseteq B_2\). Under an isomorphism project the image
of the later three-plane to \(a_i\) and \(B_1\) at \(b\).
The \(a_i\)-part is zero by the order and incomparability. The
projection lies in the earlier target three-plane, so injectivity
forces its \(B_1\)-part to vanish. Surjectivity onto \(B_2\) now
forces the head block \(B_2\to B_1\) to be zero. Both diagonal
blocks are invertible. Projection to each three-plane's own rows
gives precisely the necessary conditions with these diagonal
blocks. At the unused double slot take the projection onto \(B_1\)
and the intersection with \(B_2\), which recovers the same two
conditions on lines. Thus only the head of \(A\) and the two
diagonal blocks of the head of the double act, a group
\(\GL_4(D)\times\GL_2(D)\times\GL_2(D)\) of dimension \(24\) over
\(D\). Hence the preceding count still applies.
\end{proof}

\subsection{A simultaneous choice of ties}

We now make the choice of directions used in
\cite[Lemmas 4.12--4.14]{Tang}. A \emph{side} of a type consists
of two distinct slots. A thin direction matches a source side
to a target side in order. We call its two arrows \emph{occurrences}
and each the \emph{mate} of the other. The two arrows retain the
label of the direction, even if an arrow belongs to more than one
direction. A direction is \emph{strong} if it is the only thin
direction of its radical matrix space. A direction is \emph{long}
if a representative is a product of two radical matrices, each an
available unit or a representative of a thin direction. All other
thin directions are \emph{short}. In this test we use all three
directions of every plane. Say that \(p\to q\) \emph{skips} \(v\)
if \(p<v<q\).

\begin{lemma}\label{lem:slot-factor}
A product as in the definition of a long direction with a nonzero entry at
an unavailable position is a long direction up to scalar. Both
factors are strong thin directions, with the same intermediate
side. Every long direction factors into strong short directions
with both paths of entries surviving throughout.
\end{lemma}

\begin{proof}
Only one entry would survive if either factor were a unit or if
the two intermediate sides met in just one slot. This would give
an available unit. Thus both entries survive, and neither can be
available since we could then subtract it to isolate the other.
If either factor came from a plane, replace its second position,
keeping the one on the specified path, by the third position of
the plane. The other factor still uses the original two intermediate
slots. Only the specified entry would survive, again impossible.
In particular our definition agrees with the fixed intermediate
type test in \cite[(4.19) and Lemma 4.12]{Tang}. Indeed, expand
an arbitrary sum of radical products through one fixed type in
units and thin directions. All terms contributing at unavailable
positions must be proportional to the same product, since each
of the two factor spaces has just one thin direction if any such
term occurs. The other terms are supported on available positions
and cannot change the thin direction.

Now subdivide any long factor
in the same way. Each subdivision preserves the two paths, up to
inserting intermediate slots, and increases the length of a
nonzero radical product. Nilpotence terminates the process.
\end{proof}

If an occurrence of a short direction skips \(v\), choose a unit
or a thin direction for each of the two comparisons through \(v\).
Their product is nonzero at the given position. By
Lemma~\ref{lem:slot-factor} it is a different, long direction
there. Hence the endpoint space contains a plane between distinct
triples. The type of \(v\) differs from both endpoints, since
otherwise one of the factors would be in this plane and could
not be strong. In particular a strong short direction skips no slot.

Each plane has a short direction. Otherwise factor its three
long directions into strong short ones. The first factors have
the three different source sides, hence have three different target
types by strength. At each common source slot the two outputs are
incomparable, since a strict comparison would make a strong short
direction skip a slot. At each of the three targets the two marks
so obtained differ. This is an admissible three-cycle, contradicting
Lemma~\ref{lem:slot-walks}.

In each plane retain two directions including every long one.
Retain the unique direction wherever there is just one. Call a
retained short direction a \emph{tie}. These choices already
generate all radical spaces by \(D\)-linear combinations of
products of ties and available units, since all strong short
directions were retained. If a tie skips a slot, its plane
contains exactly one long direction and exactly one tie. The
long direction uses the skipping position and the third position
outside the tie.

\begin{lemma}\label{lem:slot-sides}
At each type the source sides of its outgoing ties are distinct
and form a forest on its slots. The target sides of its incoming
ties have the same property separately.
\end{lemma}

\begin{proof}
Consider two ties from \(A\) to distinct \(B,C\) using a common
source slot \(r\) with outputs \(b_r,c_r\). If \(b_r<c_r\), form
the product through \(b_r\) using the tie to \(B\) as first
factor. Lemma~\ref{lem:slot-factor} makes that tie strong. The
product gives a long direction to \(C\) on precisely the first
tie's source side. It lies in a plane with the tie to \(C\),
whose source side must differ. Thus if the two source sides were
equal, at both slots the outputs would be incomparable. This is
an excluded two-cycle. For the same target the source side
already determines the direction by Proposition~\ref{prop:slots}.

It remains to exclude three outgoing ties on a triple \(A\),
necessarily with sides \(12,13,23\).
\begin{enumerate}
\item A tie to \(A\) itself has arrows \(1\to2,\ 2\to3\).
The other outputs at \(1,2\) must be incomparable with \(2,3\),
respectively. A comparison in one direction would skip a slot
of the source type and in the other would require a plane from
\(A\) to itself. The other outputs must belong to doubles by
Lemma~\ref{lem:slot-walks}, contradicting Lemma~\ref{lem:slot-double}.
\item Suppose all targets are external. Three identical targets
are impossible by the choice of two directions in a plane. If
exactly two coincide, their plane has two ties and no long
direction. Neither tie can be a strong factor and neither can
skip. Thus both comparisons with the third tie at the shared
source slots are impossible. Their two outputs in the plane
are at distinct diagonal positions, giving a two-cycle.
\item Suppose the three targets are distinct. If all shared
source slots give incomparable outputs we obtain a three-cycle.
Otherwise write the sides as \(rs,rt,st\), the targets as
\(B,C,E\), and arrange that \(b_r<c_r\). The plane to \(C\)
has a long direction on \(rs\) and a tie on \(rt\). Denote all
three diagonal outputs of this plane by \(c_r,c_s,c_t\).
For \(j=s,t\), a comparison \(c_j<e_j\) would give a product
through \(c_j\) at the unavailable position \(j\to e_j\).
Its first factor would come from the plane, violating strength.
Conversely \(e_j<c_j\) would give a long direction on \(st\)
in that plane, leaving no room for the retained short direction
on \(rt\). This argument uses the long direction at \(c_s\)
even though the tie to \(C\) omits that position. We get a
two-cycle between \(C\) and \(E\).
\end{enumerate}
This proves the forest assertion since each type has at most
three slots. Transposing the radical matrices and reversing the
order of the slots on each type reverses all comparisons and
products. It preserves strength, length, the retention rule and
both incomparability lemmas. The same argument therefore applies
to the incoming sides of the very same choice.
\end{proof}

\begin{lemma}\label{lem:slot-intervals}
Suppose an occurrence \(u\to w\) of a tie skips a slot. Write
\(u\to w,\ u^*\to w^*\) for the occurrences of the unique long
direction in its plane. There are paths
\[
 u=x_0<x_1<\cdots<x_m=w,\qquad
 u^*=y_0<y_1<\cdots<y_m=w^*
\]
whose steps at every index are mates in a strong tie.
Their interiors are precisely the two open intervals
\((u,w)\) and \((u^*,w^*)\), respectively. In particular both
intervals are chains.
\end{lemma}

\begin{proof}
For any slot strictly inside either interval take a product
through it at the indicated endpoint position. Both positions
are unavailable. The product must give the unique long direction
in this plane. Subdividing as in Lemma~\ref{lem:slot-factor}
keeps the specified slot on its path. All such subdivisions
agree since the initial side determines the next tie uniquely
by Lemma~\ref{lem:slot-sides}, and at each subsequent step the
new side again determines the next tie. The order on a side
determines which slot follows which. A proper prefix cannot have
the same final side as the full sequence because both paths
increase strictly. Thus one pair of paths contains every interior
slot of both intervals.
\end{proof}

\subsection{Strict heights}

From now on occurrences refer to the chosen ties.

\begin{lemma}\label{lem:slot-height}
There is an integer function \(H\) on the slots, strictly increasing
on every strict comparison, with
\[
 H(q)-H(p)=H(q')-H(p')
 \quad\text{for every tie }(p\to q,\ p'\to q').
\]
\end{lemma}

\begin{proof}
Consider the real linear subspace of all vectors of increments
\((H(b)-H(a))_{a<b}\) for functions satisfying the displayed
equalities. If it misses the open positive orthant, separation
gives a nonzero nonnegative vector \(R\) on the strict comparisons
annihilating the subspace. Pulling the functional back to the
space of all functions on slots gives a linear combination of
the tie equations. Equivalently there are real weights \(P\)
on the labelled occurrences, opposite on mates, such that
\begin{equation}\label{eq:slot-cut}
 O_P(x)-I_P(x)=O_R(x)-I_R(x)
\end{equation}
at every slot \(x\), where \(O,I\) are the sums of outgoing and
incoming weights. Here \(P\ne0\), since at a minimal source of
a positive \(R\)-weight there is no positive incoming \(R\)-weight.

Start with a slot \(x\) satisfying \(O_P(x)<0\). Sum
\eqref{eq:slot-cut} on the downset \(\{v\mid v\le x\}\).
No arrow enters, so the \(P\)-sum leaving it is nonnegative.
All outgoing arrows at \(x\) occur in this sum. Hence some
positive occurrence \(a\to b\) has \(a<x\) and \(b\not\le x\).
Either it skips \(x\) or \(x\parallel b\). In the latter case
there is a slot \(y\ne b\) of the type of \(b\) with \(I_P(y)<0\).
Indeed the mate enters a different slot with negative weight.
If a positive occurrence compensates it there, the new mate enters
a third slot and is alone there, by Lemma~\ref{lem:slot-sides}.
Indeed the target sides at this type are distinct edges of a forest
on at most three slots. Hence the target sides of the two ties just
used are all of them, and the third slot lies on only one of these,
so the new mate is the only occurrence entering it.
Reversing all comparisons and occurrences in \eqref{eq:slot-cut}
gives the corresponding step from \(I_P(x)<0\) to \(O_P(y)<0\),
again unless a positive occurrence skips \(x\).

Thus each step without a skip adds an incomparability edge from
the current slot to a mark different from the next slot to be
tested. All visited types have at least two slots. Indefinite
continuation repeats a state consisting of a slot and a choice
of outgoing or incoming test. The intervening walk is admissible
also at the join, contradicting Lemma~\ref{lem:slot-walks}.

If no positive occurrence skips a slot, an initial \(O_P(x)<0\)
exists. In a type with a nonzero outgoing weight, the sides with
nonzero weights form a nonempty forest. A leaf has nonzero
outgoing sum and the sums over the type add to zero.

Otherwise choose a positive occurrence skipping a slot and let
\(z\) be the source of its negative mate. The source type is a
triple. The first strong tie in Lemma~\ref{lem:slot-intervals}
uses the other two slots of this triple. Together with the
chosen tie it exhausts the outgoing sides by
Lemma~\ref{lem:slot-sides}. Thus \(O_P(z)<0\), and no strong tie
starts at \(z\). No occurrence can skip \(z\), since its
replacement would have a strong step out of \(z\). We therefore
start a walk at a triple.

The walk cannot reach a triple again. At any later test slot \(x\)
of a double, write the preceding edge as \(b\parallel x'\) with
\(x'\) the other slot of this double. If an occurrence skipped
\(x\), Lemma~\ref{lem:slot-intervals} would give a companion path
through \(x'\) with endpoints \(u^*,w^*\) on triples. If \(b\)
were comparable to both, incomparability with \(x'\) would give
\(u^*<b<w^*\). This is impossible since the whole open interval
is a chain containing \(x'\). Replace the last edge by the
incomparability from the same mark \(b\) to one of \(u^*,w^*\).
This gives a positive admissible walk between triples, again
impossible. Hence the tests must continue indefinitely, a
contradiction in this case as well.

There is therefore a real solution. The equality subspace has
a rational basis, so approximation within it preserves all
strict inequalities. Clearing denominators gives \(H\).
\end{proof}

\subsection{Bridges and the incidence complex}

Let \(\mathcal P\) be the set of slots and \(\mathcal Q\) the set
of ties. For \(\mathcal T\subseteq\mathcal Q\) form the undirected
multigraph on \(\mathcal P\) with the two labelled occurrences
of each tie of \(\mathcal T\) as edges. A \emph{bridge} is an edge
whose deletion increases the number of connected components.
The next argument applies the descent in
\cite[Lemma 4.15, equations (4.21)--(4.23)]{Tang} directly to cuts
of this graph.

\begin{lemma}\label{lem:slot-bridge}
For every nonempty \(\mathcal T\) this graph has a bridge.
\end{lemma}

\begin{proof}
Suppose it has none. Call the ties of \(\mathcal T\) and their
occurrences active. Restore the direction of every edge according
to the order. Each nonisolated slot of a double has exactly one
active incoming and one active outgoing edge. Indeed it has degree
at least two and Lemma~\ref{lem:slot-sides} allows at most one
edge in each direction. No singleton occurs. Following edges
through the doubles therefore partitions the edges into directed
paths from triple slots to triple slots. Strict increase and
finiteness ensure termination at both ends. Replace each such path
by one edge. The resulting multigraph on the totally ordered
triple slots still has no bridge, since a bridge would make every
edge of the corresponding path a bridge.

If a triple slot \(v\) has exactly one active outgoing edge, some
other edge of the contracted graph crosses the cut at \(v\)
between slots \(\le v\) and slots \(>v\). Otherwise the outgoing
edge would be a bridge. This other edge represents a path starting
strictly before \(v\) and ending strictly after \(v\). If it has
an internal double, some internal slot is incomparable with \(v\).
Indeed if all were comparable, a step would skip \(v\) with at
least one double endpoint, which is impossible. It follows from
Lemma~\ref{lem:slot-double} that whenever two slots of the same
triple have one active outgoing edge each, at least one of them
is skipped by a \emph{single} active occurrence.

Let \(c\) be the earliest triple slot with an active outgoing
edge. There is no active incoming edge there. Since there are
no bridges, \(c\) has two active outgoing edges. Their mates
start at distinct later slots of that triple, one at each.
The two ties exhaust all outgoing ties of the triple, including
inactive ones. Thus at each later slot there is just one outgoing
edge in the full list. By the second paragraph of this proof an
active occurrence skips one of these slots, say \(v\).

Apply Lemma~\ref{lem:slot-intervals} to this occurrence. At \(v\)
the strong step on the first path must use the unique outgoing
edge, so its mate on the companion path starts at \(c\). The
companion path therefore starts strictly before \(c\). Its initial
slot is the third source slot outside the active skipping tie,
both of whose sources are at least \(c\). Its first step belongs
to an inactive strong tie by minimality of \(c\). We have found
a triple with slots
\[
 b_1<c\le b_2<b_3
\]
having an inactive strong tie on \(\{b_1,b_i\}\) for some
\(i\in\{2,3\}\) and an active tie in a plane on \(\{b_2,b_3\}\),
where the sides refer to sources.

Among such triples choose one with earliest \(b_1\). Its two
specified ties exhaust its outgoing ties. Both later slots have
exactly one active outgoing edge, so a single active occurrence
skips one of them. Only \(b_i\) has a strong outgoing step,
so it is the skipped slot. This time the companion at that step
starts at \(b_1\). The companion path starts strictly before
\(b_1\), whereas the two sources of the active skipping tie are
still at least \(c\). As before its third source and the first
strong step give a triple of the same kind with earlier first
slot. This contradiction proves the lemma.
\end{proof}

Define a connected cell complex \(Y\) with one vertex for each
type, called a lower vertex, and one further vertex called the
peak. For each slot \(p\) draw an edge \(e_p\) from its type to
the peak. For every tie \((p\to q,p'\to q')\) attach a square
with boundary walk \(e_p e_q^{-1}e_{q'}e_{p'}^{-1}\), read from
left to right. Paths are composed in the same order, first the
left factor, and the fundamental group is based at the peak.

\begin{proposition}\label{prop:bridges}
For the matched types, one choice of ties has all the following
properties.
\begin{enumerate}
\item The radical spaces are spanned over \(D\) by products of
available units and ties. The outgoing and incoming sides are
separately forests, and there is an integer height \(H\) strictly
increasing on comparisons with equal increments on mates.
\item Every nonempty subset of ties has a bridge in its graph
of occurrences. By diagonal changes of coordinates over \(D\)
one can make every tie the line of
\(E_{qp}+E_{q'p'}\). The corner description in
Proposition~\ref{prop:slots} persists up to rescaling the
derivations.
\item The group \(G=\pi_1(Y)\) is free of rank
\(\sum_i(r_i-1)-|\mathcal Q|\). With the first slot edges as
spanning tree it has generators \(g_p\), \(p\in\mathcal P\),
and relations
\[
  g_{i_1}=1,\qquad
  g_p g_q^{-1}=g_{p'}g_{q'}^{-1}
       \quad\text{for }(p\to q,p'\to q')\in\mathcal Q .
\]
There is a character \(\chi\colon G\to\mathbb Z\) with
\(\chi(g_p)=H(p)-H(i_1)\) for \(p\) of type \(i\).
\end{enumerate}
\end{proposition}

\begin{proof}
The generation assertion follows from Lemma~\ref{lem:slot-factor}
and the choice of directions. The forest, height and bridge
assertions are Lemmas~\ref{lem:slot-sides}, \ref{lem:slot-height}
and~\ref{lem:slot-bridge}.

For normalization, as in \cite[Corollary 4.16 and (4.24)--(4.25)]{Tang},
form the integer matrix \(M\) with one row for each tie \(j\),
\[
 M_j=\mathbf e_p-\mathbf e_q-\mathbf e_{p'}+\mathbf e_{q'},
\]
where \(\mathbf e_p\) is the coordinate row of \(p\).
For a bridge in the occurrence graph the indicator of one side
of its cut maps to \(\pm1\) on that tie and to zero on all others,
since even its mate stays on one side. Remove the tie, solve for
arbitrary prescribed values on the remaining rows by induction,
then correct the removed row by this indicator. Thus \(M\) has
an integral right inverse \(B\). Write tie \(j\) with coefficients
\(1,\lambda_j\). For a diagonal matrix \(T\) with entry \(x_v\in D^\times\)
at each slot \(v\), conjugation replaces a radical matrix \(A\) by
\(TAT^{-1}\), so the entry at \((q,p)\) is multiplied by \(x_q/x_p\).
Conjugating by the diagonal matrix with entries
\[
 x_v=\prod_j\lambda_j^{-B_{vj}}
\]
multiplies the second-to-first ratio by
\(x_p x_{q'}/(x_q x_{p'})=\lambda_j^{-1}\).
Only integral powers in \(D^\times\) are used. Long directions
also have representatives with both entries one by their actual
factorizations into strong ties. In particular at a tied triple,
even if \(N\) is long, \(x_2/x_1=x_3/x_2\). Conjugating the lift
of \(a\) multiplies \(\delta_i\) by this common ratio, still giving
an \(s\)-derivation. The changes of coordinates carry subspaces
and all their preserving maps along with them.

For the group assertion we eliminate the squares by successively
splitting peaks. At each stage every slot edge joins its original
type to one peak. For each remaining occurrence its two slot
edges end at the same peak, which need not be the peak of its
mate. Choose a bridge for the remaining ties. Split the peak
of this occurrence into two vertices, putting the incident slot
edges on the two sides of the bridge cut. Components disjoint
from the cut at this peak may go on either side. Only the chosen
occurrence straddles the cut. Join the new vertices by an edge
\(t\), inserting \(t\) or \(t^{-1}\) at this occurrence in its
square's attaching walk.

Collapsing the interval \(t\) recovers the preceding complex
and is a homotopy equivalence since the interval is a contractible
CW subcomplex. On the other hand \(t\) occurs just once on one
face. Deleting the face and \(t\) is also a homotopy equivalence.
Indeed the characteristic polygon retracts by a deformation onto
the complementary closed boundary arc fixing that arc pointwise.
This descends even if points of the arc are identified, since the
open edge \(t\) has no further identifications. The invariant for
the remaining occurrences is preserved. After all eliminations
we have a connected graph with \(\sum_i r_i\) edges, one vertex
per type and \(1+|\mathcal Q|\) peaks. This proves freeness and
the rank formula.

The presentation is obtained from the original \(Y\) by contracting
its indicated spanning tree. Here \(g_p\) is the class of the loop
\(e_{i_1}^{-1}e_p\) for \(p\) of type \(i\), and the square of a tie
\((p\to q,p'\to q')\) from \(i\) to \(j\) gives
\(g_p g_q^{-1}g_{q'}g_{p'}^{-1}=1\). The character respects the square
relations since the two sources have the same type, the two
targets have the same type, and the increments agree.
\end{proof}

%% file: covers.tex
\section{Finite covers and the subspace problem over an algebraically closed field}\label{sec:covers}

In this appendix \(s\) is an arbitrary infinite field in
Section~\ref{sec:covers-sources}, and from
Section~\ref{sec:covers-matrix} on \(s=D=K\) is algebraically closed.
We prove the following case of Theorem~\ref{thm:subspace}, which is
equivalent to the contrapositive of the first-family assertion of
\cite[Lemma~3.7]{Tang}.

\begin{theorem}\label{thm:closed}
Let \(K\) be algebraically closed and let \(\mathcal C\) be an
idempotent-complete additive \(K\)-linear category with a finite
additive generator and finite-dimensional morphism spaces.  Let \(V\)
be an additive \(K\)-linear functor to finite-dimensional \(K\)-spaces.
If for each \(X\in\mathcal C\) and each \(c\ge0\) the maps
\(K^c\to V(X)\) have only finitely many isomorphism classes, then
the category of all these maps is of finite type.  Morphisms from
\(u\) to \(u'\) are all pairs \((a,f)\) with \(a\colon K^c\to K^{c'}\)
linear, \(f\colon X\to X'\) in \(\mathcal C\) and \(V(f)u=u'a\).
\end{theorem}

The argument has two parts.  A criterion involving the sources of a
finite quiver will control the indecomposables in finite parts of the
universal cover of the complex \(Y\) of Proposition~\ref{prop:bridges}.
These parts may have arbitrarily many vertices.
To obtain a uniform bound, we will use positivity on finite covers a
second time.  Along a long geodesic in a tree we find two edges with
the same local record; cutting out the part between them and joining
its two ends gives a finite cover carrying a nonzero shape of
quadratic value zero.

\subsection{Separation at the sources}\label{sec:covers-sources}

For the source criterion let \(s\) be any infinite field.  Consider a
finite-dimensional \(s\)-algebra
\[
 R=\begin{pmatrix} C&W\\0&B\end{pmatrix},
 \qquad B=\prod_{b} B_b ,
\]
where \(C\) is basic, the \(B_b\) are finite field extensions of \(s\),
and the \(C\)-\(B\)-bimodule \(W\) is faithful on the left.  Denote the
members of a complete orthogonal set of primitive idempotents of \(C\)
by \(e_i\) and the coordinate idempotents of \(B\) by \(f_b\).
We call their vertices lower vertices and peaks, respectively.
These terms match the vertices of the complex \(Y\) of
Proposition~\ref{prop:bridges} and of its covers below.
Let \(\mathcal P(R)\) be the full subcategory of finite right \(R\)-modules
given by triples
\[
 Z=(P,V,h),\qquad P=\bigoplus_i(e_i C)^{n_i},\qquad
 h\colon P\otimes_C W\longrightarrow V,\qquad v_b=\dim_{B_b}Vf_b .
\]
Here \(V\) is a right \(B\)-module, \(h\) is \(B\)-linear and the shape is
\((n,v)\).  The lower module \(P\) is required to be projective.  A
morphism is a pair of endpoint maps making the square commute.  This
category is closed under summands and extensions, since a short exact
sequence with projective lower quotient splits on lower modules.  It
contains all projective \(R\)-modules.

For one peak \(B=D\), take \(C\) to be the algebra of the lower action
on the sum \(W\) of the nonzero fibres, one for each remaining type.
The lower category in the faithful image identifies with the finite
projective right \(C\)-modules by taking maps from its basic generator.
The evaluation on \(P\) is \(P\otimes_C W\), as one sees first on
\(e_iC\) and then on direct sums.  A map into this space splits off
its kernel, leaving a subspace.  Taking it as the kernel of a quotient gives a
triple with \(h\) onto.  Conversely, any triple splits off a complement
to \(\im h\) at the peak.  On the subspace part, the maps at the other
endpoint are determined uniquely by the lower map preserving the
subspaces.  Thus finite type is equivalent for the two problems.  The
same holds for finiteness at each shape, denoted by \(\mathrm{(NF)}\),
since for fixed lower multiplicities there are only finitely many ranks
to consider.  The same description works peak by peak.

Write \(J(A)\) for the Jacobson radical of an algebra \(A\).  The
ordinary quiver of \(R\) has an arrow \(i\to j\) when
\(e_i(J(R)/J(R)^2)e_j\ne0\), using the corresponding idempotents also
at peaks.  Only the existence of an arrow matters.  A nonzero element
of \(e_iJ(R)e_j\) ensures a path from \(i\) to \(j\), by taking its
first nonzero class in the radical filtration and inserting primitive
idempotents in products.  A lower matrix in \(e_i C e_j\) acts in the
opposite direction, from \(e_jW\) to \(e_iW\).

For a lower source \(i\) put
\[
 R'=(1-e_i)R(1-e_i),\qquad C'=(1-e_i)C(1-e_i),\qquad W'=(1-e_i)W .
\]
The omission of \(i\) retains all peaks.  Since \(J(R)e_i=0\), the
projection to \(R'\) is an algebra map and extension by zero identifies
\(\mathcal P(R')\) with the full subcategory where \(n_i=0\).  Indeed
the remaining lower projectives have zero \(i\)-component.  Also \(W'\)
is faithful over \(C'\).  Call \(i\) \emph{separated} if in each
connected component of \(R'\) the part of \(e_iJ(R)\) is zero or
indecomposable as an \(R'\)-module.  Components refer to the underlying
undirected quiver.  A category is \emph{directed} here if there is no
cycle of nonzero radical maps between indecomposables.  Between
indecomposables a map is radical exactly when it is a nonisomorphism.
We allow a path of nonzero radical maps to have zero composite.

\begin{proposition}\label{prop:sources}
Suppose that \(\mathcal P(R)\) satisfies \(\mathrm{(NF)}\) and the
ordinary quiver is acyclic.  Suppose that for every lower source \(i\),
the vertex \(i\) is separated and \(\mathcal P(R')\) is directed and of
finite type.  Then \(\mathcal P(R)\) is directed and of finite type.
For every indecomposable \(Z\) its endomorphism ring is a division ring,
\(\Ext^1_R(Z,Z)=0\), and the form
\begin{equation}\label{eq:cover-form}
 Q(n,v)=\dim_s\End_C P+\dim_s\End_B V
          -\dim_s\Hom_B(P\otimes_C W,V)
\end{equation}
has value \(\dim_s\End_R Z\) on its shape.
\end{proposition}

\begin{proof}
\emph{The form and extensions.}
The maps \(h\) of a fixed shape fill an affine space.  At a nonzero
shape, simultaneous scalars have dimension one in the stabilizer for
\(\Aut_C P\times\Aut_B V\).  Lemma~\ref{lem:stabilizer-bound} gives \(Q(n,v)>0\) for nonzero nonnegative integral
vectors.  In particular, for this fixed \(R\) there is a number
\(\epsilon>0\) with \(Q(z)\ge\epsilon\lVert z\rVert^2\) on the real
nonnegative orthant.  Indeed \(Q\) is rational and nonnegative there
by density.  If \(Q(z)=0\) at some nonzero point of the orthant, the
differential would vanish along the coordinate face of its support.
The kernel of the restricted polar form is rational and would
contain a rational point positive on
that support.  Compactness on the unit sphere gives the bound.

For \(Z=(P,V,h)\), the sum of the projective triples
\((P,P\otimes_C W,1)\) and \((0,V,0)\) maps onto \(Z\) by the identity
on \(P\) and \((h,1)\) at the peaks.  Its kernel is the projective
\((0,P\otimes_C W,0)\).  In particular \(Z\) has projective dimension at
most one.  For any triple \(Z'=(P',V',h')\), applying \(\Hom_R(-,Z')\)
exhibits \(\Hom_R(Z,Z')\) and \(\Ext^1_R(Z,Z')\) as the kernel and
cokernel of
\begin{equation}\label{eq:cover-square}
 \begin{aligned}
 \Hom_C(P,P')\oplus\Hom_B(V,V')&\longrightarrow
                  \Hom_B(P\otimes_C W,V'),\\
 (a,b)&\longmapsto h'(a\otimes 1)-bh .
 \end{aligned}
\end{equation}
In particular \(Q(n,v)=\dim_s\End_R Z-\dim_s\Ext^1_R(Z,Z)\).

\emph{Paths to projectives.}
Fix a lower source \(i\) and let \(P_i=e_iR\).
Decompose \(e_iJ(R)\) into its nonzero parts \(L\) on the components
of \(R'\).  For each \(L=(L_1,L_2,h_L)\), choose a projective cover
\(\pi\colon T\to L_1\) over \(C'\) and set
\[
 U_L=(T,L_2,h_L(\pi\otimes1)), \qquad U=\bigoplus_L U_L .
\]
The adjoint \(L_1\to\Hom_B(W',L_2)\) is injective.  Indeed a row in
\(e_iJ(C)\) has zero \(i\)-column and its action on the remaining rows
of \(W\) detects it by faithfulness.  Hence the kernel of the adjoint
for \(U_L\) is precisely \(\ker\pi\).  Every endomorphism preserves this
kernel and thus descends to \(L\).  The map
\(\End_{R'}U_L\to\End_{R'}L\) is surjective by projectivity of \(T\).
Its kernel is zero at the peaks and sends \(T\) into \(TJ(C')\), so is
nilpotent.  Separation now implies that \(U_L\) is indecomposable.
It is in the same component as \(L\).  Every map to \(L\) from an
object of \(\mathcal P(R')\) lifts to \(U_L\), again by projectivity
of the lower module.

Let \(X\) be indecomposable with \(n_i=a>0\).  The lower summand
\((e_iC)^a\) and the image of its structural map give a submodule
\(D_X\) of \(X\), a quotient of \(P_i^a\) by a module supported at the
peaks.  Put \(Y_X=X/D_X\).  This belongs to \(\mathcal P(R')\), and
every map from \(X\) to a module supported off \(i\) factors through
\(Y_X\), since \(D_X\) is generated at \(i\).
For each indecomposable summand \(Z\) of \(Y_X\),
\(\Ext^1_R(Z,D_X)\ne0\).  Otherwise its inclusion into \(Y_X\) would
lift to \(X\), splitting off \(Z\).  Since \(\Ext^2_R(Z,-)=0\), the
surjection \(P_i^a\to D_X\) induces a surjection on \(\Ext^1_R(Z,-)\).
Thus \(\Ext^1_R(Z,P_i)\ne0\).  In fact
\[
 \Ext^1_R(Z,P_i)\ \simeq\ \Ext^1_{R'}(Z,U).
\]
To compare the cokernels in \eqref{eq:cover-square}, the tensor product
for \(Z\) uses only \(W'\), and the peak targets on both sides are
\(e_iW\).  The lower maps to \(e_iC\) land in \(e_iJ(C)\) by support
and lift to the chosen covers.  Conversely maps to the covers compose
to such lower maps.  Thus the two images in the common target agree.

There is consequently a path of nonzero radical maps from some \(U_L\)
to \(Z\) in \(\mathcal P(R')\).  Indeed a nonsplit extension of \(Z\)
by \(U_L\) has an indecomposable middle summand on which both the
injection and the projection have nonzero components.  Otherwise the
sum of the summands on which the projection is zero would equal the
image of the injection, splitting the sequence.  Neither of the two
nonzero components can be an isomorphism.

It follows that \(X\) admits no nonzero map to any predecessor of any
\(U_{L'}\) in \(\mathcal P(R')\), including \(U_{L'}\) itself.  Such a
map would factor through \(Y_X\) and be nonzero on some \(Z\) as above.
This would yield a path from \(U_L\) to \(U_{L'}\) with a radical step,
omitting an isomorphism if necessary.  Being in the same component
forces \(L=L'\), contradicting directedness.

Consider a radical path ending at \(P_i\).  The last map lands in
\(e_iJ(R)\), since an epimorphism to \(P_i\) splits and its top is
simple.  If the immediate predecessor has positive \(i\)-multiplicity,
the last map factors through its quotient \(Y_X\) and then lifts to
\(U\), contradicting the preceding exclusion.  If that predecessor has
zero \(i\)-multiplicity, its map lifts directly to \(U\), so it is a
predecessor of some \(U_L\) in the smaller category.  Any last earlier
vertex of positive \(i\)-multiplicity would map nontrivially to such
a predecessor along the next arrow, which is again impossible.
Thus the entire path before \(P_i\) lies in the smaller finite directed
category, giving a length bound.

This applies at every lower source.  For any vertex reached from such
a source by ordinary arrows, there is a path of nonzero radical maps
of projectives in the reverse direction.  Appending this path bounds
the lengths of paths to that projective as well.  A peak which is a
source is isolated and its projective is simple.  Acyclicity therefore
gives the required bound for all indecomposable projectives.

\emph{Almost split maps in \(\mathcal P(R)\).}
We include the existence argument to allow arbitrary residue fields.
A right almost split map to an indecomposable \(Y\) is a non-retraction
through which all non-retractions to \(Y\) factor.  The left version is
dual.  First work in all finite right \(R\)-modules.  Let \(D_s\) denote
vector space duality and choose a nonzero linear functional \(\lambda\)
on \(\End_R Y\) killing its radical.  The non-retractions are the kernel
of the natural map
\[
 \Hom_R(-,Y)\longrightarrow D_s\Hom_R(Y,-),\qquad
 a\longmapsto [b\mapsto\lambda(ab)] .
\]
Indeed all the composites for a non-retraction are nonunits in a local
ring, and a section of a retraction can be composed with an endomorphism
detected by \(\lambda\).  A finite projective presentation
\(T_1\to T_0\to Y\to0\) gives a presentation of the target functor by
\[
 \Hom_R(-,\nu T_1)\longrightarrow\Hom_R(-,\nu T_0)
 \longrightarrow D_s\Hom_R(Y,-)\longrightarrow0 ,
 \qquad \nu T=D_s\Hom_R(T,R),
\]
by dualizing and using the evaluation isomorphism for finite projectives.
Lift the natural map to the middle functor by lifting its value on
\(1_Y\).  Pulling back \(\nu T_1\to\nu T_0\) along the resulting
\(Y\to\nu T_0\) yields a map to \(Y\) whose image under each
\(\Hom_R(X,-)\) is exactly the indicated kernel at \(X\).
This is a right almost split
map.  Duality over the opposite algebra gives left almost split maps.

For a general triple, replacing the lower module by a projective cover
and composing into the structural map gives a right approximation by
\(\mathcal P(R)\).  For a left approximation first map the lower module
to a projective by a basis of maps into \(C\), so that all maps to
projectives factor.  Push out the structural map along the induced
map after tensoring with \(W\).  The universal property gives the
factorization at the peaks.  Composing the ambient almost split maps
with these approximations gives both kinds of almost split maps in
\(\mathcal P(R)\).  One can take them minimal.  For example, if
\(h\colon E\to Y\) is right almost split and \(ht=h\) for a nonunit
\(t\in\End_R E\), the nilpotent summand of its Fitting decomposition
is nonzero and killed by \(h\).  Remove it and repeat until every such
\(t\) is invertible.

If \(Y\) is nonprojective, a minimal right almost split map \(h\) is
onto since a projective cover factors through it.  Its kernel belongs
to \(\mathcal P(R)\) by splitting at the lower endpoint.  Write the
sequence as
\[
 0\longrightarrow L\xrightarrow{u}E\xrightarrow{h}Y\longrightarrow0 .
\]
Push out along a non-section \(a\colon L\to Z\) in \(\mathcal P(R)\).
The new middle term is in \(\mathcal P(R)\) by extension closure.
If the pushout did not split, its map to \(Y\) would factor through
\(h\).  The resulting composite from \(E\) to the pushout and back
would be invertible by right minimality.  On \(L\) it would induce an
automorphism factoring through \(a\), forcing \(a\) to be a section.
Hence the pushout splits, so \(a\) extends over \(u\).  This proves
that \(u\) is left almost split.  A nontrivial decomposition of \(L\)
would allow both projections to extend, splitting \(u\).  Also \(u\)
is left minimal, since a nonzero summand of \(E\) missed by \(u\) would
split off in \(Y\) and, by indecomposability of \(Y\), split the sequence.
Write \(\tau Y=L\).

Recall that an irreducible map is neither a section nor a retraction
and in any factorization the first map is a section or the second is a
retraction.  Each component of a minimal right almost split map \(h\)
on an indecomposable summand of \(E\) is irreducible.  Indeed if the
second map in a factorization is a non-retraction, factor it back
through \(h\).  Replacing the corresponding column of \(1_E\) by the
resulting map into \(E\) gives an automorphism by minimality, so the
first map is a section.  Conversely an irreducible map to \(Y\)
factors through \(h\) by a section, hence is a component for a suitable
decomposition.  The dual statement holds on the left.  Thus the graph
of irreducible maps on isomorphism classes has finitely many neighbours
in each direction, and an arrow \(X\to Y\) with \(Y\) nonprojective
gives an arrow \(\tau Y\to X\).

\emph{Exhaustion by bounded paths.}
Let \(\mathcal K\) consist of indecomposables for which the lengths of
paths of irreducible maps ending there are bounded.  It contains the
projectives and is closed under predecessors along these arrows.
Every \(Y\) outside \(\mathcal K\) admits an infinite backward path
entirely outside it, since among finitely many immediate predecessors
at least one must be outside.  Every vertex of this path is
nonprojective.  Replacing each arrow \(X\to Z\) first by
\(\tau Z\to X\) and then by \(\tau X\to\tau Z\) gives an infinite
backward path to \(\tau Y\).  Thus \(\tau Y\) is outside as well.
No irreducible arrow can leave \(\mathcal K\), since an arrow from
\(X\in\mathcal K\) to such a \(Y\) would give \(\tau Y\to X\).

A nonzero radical map from any indecomposable to an object of
\(\mathcal K\) expands by minimal right almost split maps into a sum
of paths of positive length of irreducible maps, allowing isomorphisms
at the start.  Indeed at each step continue on each nonzero component
which is a nonisomorphism.  The bound on path lengths forces termination.
Thus its domain lies in \(\mathcal K\) and radical cycles there are
impossible.  It follows that each \(Z\in\mathcal K\) has division
endomorphism ring and no self-extension, by the middle summand argument
in \emph{Paths to projectives} above.  Evaluation at a nonzero vector now gives
\[
 \epsilon\lVert(n,v)\rVert^2\le Q(n,v)=\dim_s\End_R Z\le\dim_s Z .
\]
The last term is linear in the shape, so \(\mathrm{(NF)}\) makes
\(\mathcal K\) finite.  An indecomposable outside \(\mathcal K\) would
receive a nonzero map from an indecomposable projective.  Factoring
by minimal left almost split maps and retaining a nonzero term at each
step would give arbitrarily long paths in the finite acyclic
\(\mathcal K\), since no irreducible arrow leaves it.  This proves
the proposition.
\end{proof}

\subsection{The matrix spaces on a finite cover}\label{sec:covers-matrix}

We now work over \(s=D=K\) as in Theorem~\ref{thm:closed}, using the
faithful action with zero fibres removed.  We may assume there is a
lower type.  Every type is matched.  By Propositions~\ref{prop:slots}
and~\ref{prop:bridges} we have the ordered slots, the chosen ties, the
integer height \(H\), and the complex \(Y\) with free fundamental group
\(G\).  Write \(p\in i\) for a slot of type \(i\).  Recall that
\(g_{i_1}=1\) and that
\[
 g_p g_q^{-1}=g_{p'} g_{q'}^{-1}
 \quad\text{for a tie } (p\to q,\ p'\to q').
\]
Fix a free basis of \(G\).  We use both the universal cover of \(Y\)
and the Cayley tree of this basis.  The tree records the locations of
the peaks.

Let \(C\) be the lower algebra acting on \(W=\bigoplus_i W_i\).
For \(w\in G\), let \(C_{ji}(w)\) consist of the matrices in \(e_jCe_i\)
supported on the positions \(p\to q\) with \(g_pg_q^{-1}=w\).  We have
\begin{equation}\label{eq:word-blocks}
 e_jCe_i=\bigoplus_{w\in G} C_{ji}(w),\qquad
 C_{kj}(w')C_{ji}(w)\subseteq C_{ki}(ww').
\end{equation}
By Proposition~\ref{prop:bridges}\textup{(i)}, the algebra \(C\) is spanned by
the type identities and the products of available matrix units and ties.
Each generator belongs to a single summand, whether it is a type
identity, an available matrix unit in the radical or a tie.
In a product, the labels at
the intermediate slot cancel along every contributing route.  Thus
the products of the generators lie in the indicated spaces and span
the whole block.  Distinct words have disjoint sets of positions.
In particular the projections to the summands are allowed lower maps.

Take a finite right \(G\)-set \(S\), regarded as a graph with an edge
\(x\to xr\) for every \(x\in S\) and every free generator \(r\).
The edges retain their labels, with inverse labels for backward
traversal.  Loops and parallel edges are allowed.  Use \(B_S=K^S\),
and at each lower vertex \((i,x)\) take a copy of \(W_i\) with slot
\(p\) placed at the peak \(xg_p\).  Their sum is \(W_S\).  Use the
lower algebra \(C_S\) whose block from \((i,x)\) to \((j,y)\) is
\begin{equation}\label{eq:lifted-blocks}
 C^S_{(j,y),(i,x)}
   =\bigoplus_{w:\,xw=y} C_{ji}(w)
   =\{a\in e_jCe_i\mid a_{qp}\ne0\ \Longrightarrow\ xg_p=yg_q\}.
\end{equation}
This is closed under multiplication by \eqref{eq:word-blocks}, and
\(W_S\) is faithful on the left.  The matrices supported on strict
slot comparisons form a nilpotent ideal, since every contributing
route strictly increases the slot order.  The remaining quotient is a
product of copies of \(K\), one per lower vertex.  Indeed a scalar
diagonal can occur only for the same type at the same location.  This
identifies the radical and the primitive idempotents of \(C_S\).  Put
\(R_S=\left(\begin{smallmatrix}C_S&W_S\\0&B_S\end{smallmatrix}\right)\).
The original quotient problem is the case of a one-point \(S\).

\begin{lemma}\label{lem:cover-nf}
For every finite \(S\), \(\mathcal P(R_S)\) satisfies
\(\mathrm{(NF)}\).  In particular its form \(Q_S\) is positive on all
nonzero nonnegative integral vectors.
\end{lemma}

\begin{proof}
In a triple, choose multiplicity spaces for the lower projectives.
The structural map is then a collection of arbitrary maps from the
multiplicity at \((i,x)\), one for each \(p\in i\), to the space at
\(xg_p\).  Pushing down sums the multiplicities over the locations
and sums the peak spaces, retaining these structural entries.  Lower
morphisms become block matrices of the original maps and the peak
morphisms are summed.

In the reverse direction, take a copy of each multiplicity and peak
space at every location, routing each structural entry for \(p\) from
\(x\) to \(xg_p\).  For a lower map, send its \(C_{ji}(w)\)-part at
\(x\) to \(xw\) and add the parts with the same destination.  This
preserves compositions by \eqref{eq:word-blocks}.  It respects the
square for a morphism since every contribution to the entry at \(p\)
ends at \(xg_p\).  In particular this construction pulls up
isomorphisms together with their inverses.

In the pull-up of the push-down of an object, at each lower vertex
and peak take the original summand with the same location.  These
summands recover that object and the complementary summands map into
one another, since \(x\mapsto xg_p\) is a permutation for each \(p\).
For fixed shape upstairs, the push-down has fixed shape downstairs,
so there are only finitely many pull-ups up to isomorphism.  Each has
only finitely many isomorphism classes of summands by Krull--Schmidt.
This proves \(\mathrm{(NF)}\), and Lemma~\ref{lem:stabilizer-bound}
gives positivity as for \eqref{eq:cover-form}.
\end{proof}

\subsection{Lifting one indecomposable at a time}

Give each edge of \(S\) in its generator direction an arbitrary
integer weight, and give its reverse the opposite weight.  Write
\(d_x(w)\) for the sum along the path spelling \(w\) from \(x\).
Free reduction leaves the sum unchanged, so
\[
 d_x(ww')=d_x(w)+d_{xw}(w').
\]
For a prime \(\ell\) different from \(\operatorname{char}K\), the
graph \(\widetilde S=S\times\mathbb Z/\ell\) is a right \(G\)-set via
\((x,a)w=(xw,a+d_x(w))\).

\begin{lemma}\label{lem:cover-lift}
Every indecomposable in \(\mathcal P(R_S)\) lifts to an indecomposable
in \(\mathcal P(R_{\widetilde S})\) whose push-down, forgetting the
cyclic coordinate, is the given object up to isomorphism.
\end{lemma}

\begin{proof}
Grade \(R_S\) by integers.  The peak idempotents and lower vertex
idempotents have degree zero.  The slot \(p\) at \((i,x)\) has degree
\(d_x(g_p)\) in \(W_S\).  Give the summand \(C_{ji}(w)\) of
\eqref{eq:lifted-blocks} degree \(-d_x(w)\).  For an entry \(p\to q\)
of this summand we have
\[
 -d_x(w)=d_y(g_q)-d_x(g_p),\qquad y=xw .
\]
This proves compatibility with the action on \(W_S\), and the rule
for products follows from the path sum identity.  In particular the
lower radical is homogeneous.  The block on \(\widetilde S\) from
\((i,x,a)\) to \((j,y,b)\) is exactly the part of
\(C^S_{(j,y),(i,x)}\) of degree \(a-b\) modulo \(\ell\).  Indeed
the condition on an entry is precisely
\[
 xg_p=yg_q,\qquad a+d_x(g_p)=b+d_y(g_q)\pmod\ell .
\]
Thus after any number of such lifts the lower blocks are still the
full spaces in \eqref{eq:lifted-blocks}, even if some intermediate
vertices of a product have multiplicity zero.

Scaling homogeneous elements of degree \(m\) by \(\lambda^m\) defines
an action of \(K^\times\) by twists of modules.  The twists preserve
the shape since they fix the primitive idempotents and preserve the
lower radical.  By Lemma~\ref{lem:cover-nf} the set of isomorphism
classes of a given shape is finite.  The action on it is trivial.
Indeed the image of \(K^\times\) in the permutation group of this
finite set is a finite quotient of the divisible abelian group
\(K^\times\), hence a finite divisible group, which is trivial.  For a primitive
\(\ell\)-th root \(\lambda\), an isomorphism to the twist gives an
invertible linear map \(t\) on the module with
\[
 t(za)=\lambda^m t(z)a\qquad (a\text{ homogeneous of degree }m).
\]
Right multiplication by \(a\) takes a generalized eigenspace for
\(\alpha\) to the one for \(\lambda^m\alpha\), by iterating the
corresponding identity for \(t-\alpha\).  Number each orbit of
nonzero eigenvalues under multiplication by \(\lambda\) cyclically,
taking missing spaces to be zero.  Summing the generalized eigenspaces
of each index produces a module grading by \(\mathbb Z/\ell\).

The lower projective \(P\) is now graded.  Choose homogeneous bases of
its top at each vertex, lift homogeneously and multiply the lifts by
the vertex idempotents.  They give a graded map from a sum of shifted
primitive projectives to \(P\) which is an isomorphism on tops.
It is surjective by Nakayama and an isomorphism by projectivity of
\(P\) and the equality of tops.  A generator of degree \(a\) at
\((i,x)\) now contributes one copy at \((i,x,a)\).  Its slot \(p\)
maps to the peak space at \(xg_p\) of degree \(a+d_x(g_p)\).  These
are precisely the data of a triple on \(\widetilde S\).  Forgetting
the cyclic indices recovers the module in the chosen projective
decomposition.  Any nonzero summand stays nonzero on forgetting, so
indecomposability is preserved in this lift.
\end{proof}

The girth of these graphs can be made arbitrarily large starting
from one point.  Count loops as circuits of length one and pairs of
parallel edges as circuits of length two.  In a finite graph with a
circuit, assign distinct powers of \(3\) to the generator edges.  The
signed weight of any shortest circuit is nonzero, since the largest
weight dominates all the others.  Choose \(\ell\) larger than all the
absolute values of these sums and different from the characteristic.
No shortest circuit lifts to a closed circuit.  A circuit upstairs
projects to a closed walk without backtracking, which contains a
circuit.  If its length is the old girth, it must itself be a shortest
circuit downstairs.  Thus the girth strictly increases.  For the
trivial group the graph already has no edges.

Put \(D_0=\max(1,\max_p|g_p|)\), using reduced word lengths.  Start
with an indecomposable of total shape \(N=\sum_i n_i+\sum_b v_b\).
This number is unchanged by lifting.  Use Lemma~\ref{lem:cover-lift}
until the girth is greater than \(2D_0N\).  At each occupied lower
vertex \((i,x)\), include \(x\) and all the paths from \(x\) spelling
the \(g_p\) for \(p\in i\).  Include also every peak of positive
dimension.  The union is connected, since otherwise the structural
maps split according to its components.  Every component contains
some nonzero multiplicity or peak space.  There are at most
\(2D_0N\) edges, since each type has at most two nonfirst slots by
Proposition~\ref{prop:slots}(ii).
Hence this union is a tree, possibly a single point.

It embeds in the Cayley tree of \(G\) by choosing a location for one
vertex and following labels.  Indeed every simple path spells a
reduced word, so distinct vertices remain distinct.  This preserves
all coincidences and all distinctions among the slot locations of
occupied lower vertices and the occupied peaks.  The second
description in \eqref{eq:lifted-blocks} depends only on which
equalities \(xg_p=yg_q\) hold.  Hence the lower blocks between
occupied vertices are unchanged.  Thus the endomorphism ring of the lifted triple is
unchanged on placing it on the Cayley tree.  In discussing triples
on this tree we always use finite support and the full blocks of
\eqref{eq:lifted-blocks}.  Adding vertices of multiplicity zero has
no effect on endomorphisms or the quadratic value.

\subsection{Finite parts of the universal cover}

The universal cover \(\widetilde Y\) of the complex in
Proposition~\ref{prop:bridges} has lower vertices \((i,x)\) and
peaks \(x\) for \(x\in G\).  Its edge for \(p\in i\) joins \((i,x)\)
to \(xg_p\).  For a tie \((p\to q,p'\to q')\) from \(i\) to \(j\),
the lifted square with first lower vertex \((i,x)\) has second
lower vertex \((j,xg_pg_q^{-1})\).  These descriptions follow by
lifting the first-slot spanning tree and then the remaining edges
and faces.  Orient a tie from its first lower vertex to its second.

Recall the homomorphism \(\chi\colon G\to\mathbb Z\) with
\(\chi(g_p)=H(p)-H(i_1)\) for \(p\in i\).  The slots at one lower
vertex therefore have distinct peaks, since their heights are strictly
increasing.  The integer
\[
 L(i,x)=H(i_1)-\chi(x)
\]
strictly increases along all nonzero radical lower maps.  Indeed, for
an entry \(p\to q\) from \((i,x)\) to \((j,y)\), equality of the
peaks gives
\[
 L(j,y)-L(i,x)=H(q)-H(p)>0 .
\]

Call a set of lower vertices convex if it contains every directed
path of lifted ties between its members.  Every finite set lies in a
finite convex set \(A\).  Take all the directed paths between the
given vertices.  Their lengths are bounded by the endpoint height
differences, and branching is finite.  The union, including the
original vertices, is convex by concatenation.  Include all peaks
of the slots in \(A\) and any finitely many additional peaks.
Let \(Y_A\) consist of these vertices, all slot edges at \(A\), and
all lifted squares with both lower vertices in \(A\).  Use the term
\emph{window} for this finite complex with its triple problem \(R_A\)
defined by the full lower blocks \eqref{eq:lifted-blocks} and the
specified peaks.

Every window satisfies \(\mathrm{(NF)}\).  Take a finite subtree of the
Cayley tree containing the specified peaks and every path spelling
\(g_p\) from the corresponding lower location in \(A\).  For each
generator, the edges in the subtree give a partial injection on its
finite vertex set.  Complete it to a permutation by matching the unused
domain and range.  Since the generators are free this gives a finite
right \(G\)-set.  The slot locations used in the window are unchanged.
Thus the triples and their full morphism spaces at the prescribed
vertices identify with those on the finite graph with zero
multiplicities elsewhere.  Apply Lemma~\ref{lem:cover-nf}.  The same
argument proves positivity of \(Q\) on every nonzero finitely supported
nonnegative integral shape on the tree, without any convexity condition.

\begin{lemma}\label{lem:cover-window}
The ordinary quiver of \(R_A\) is acyclic, and every lower source
is separated.  Deleting a lower source gives another window with
all the previous peaks retained.
\end{lemma}

\begin{proof}
The height computation proves acyclicity, since ordinary arrows on
lower vertices reverse the direction of the lower maps and peaks
are sinks.  A lower source \(X\) has no outgoing tie inside \(A\).
Indeed such a tie would give a nonzero radical matrix and hence an
ordinary path ending at \(X\).  Its deletion therefore preserves
convexity.  The remaining matrix spaces are exactly the prescribed
ones for the smaller window.

We claim that \(H_1(Y_A,\mathbb Z)=0\).  Any integral cellular
one-cycle in \(Y_A\) bounds a finite two-chain in \(\widetilde Y\)
by simple connectivity.  Regard its squares of nonzero coefficient
as the arrows of a finite directed graph on their lower endpoints.
At a lower vertex outside \(A\) the boundary on the slot edges is
zero.  If this vertex were a source or a sink of the graph, we would
obtain a nontrivial relation among the differences of slot basis
vectors for outgoing ties alone or incoming ties alone.  For a fixed
end of a given tie there is just one lift there.  Each of these two
families of pairs is a forest without repetitions by
Lemma~\ref{lem:slot-sides}, and the differences are independent by
successively removing a leaf.  Thus every source and sink lies in
\(A\).  The graph is acyclic by height, so each vertex lies on a path
from a source to a sink.  Convexity puts all the squares of the chain
in \(Y_A\), proving the claim.

Let \(X\) be a lower source.  Suppose two peaks of \(X\) are in one
component of the algebra after deleting \(X\).  There is a path between
them along slot edges avoiding \(X\).  Indeed a lower-to-peak arrow
uses an incident slot, and the two ends of a lower-to-lower arrow
share a peak at a nonzero matrix entry.  Close this path by the two
edges at \(X\).  The preceding claim supplies a bounding two-chain
in \(Y_A\).  Its boundary at \(X\) writes the difference of the two
slot basis vectors as an integral combination of differences for
incoming ties, since no tie leaves \(X\) in \(A\).  The two slots are
therefore connected in the graph given by these incoming pairs.
Indeed each generating difference has coordinate sum zero on every
component of this graph.

Consider an idempotent endomorphism of \(e_XJ(R_A)\) over the deleted
algebra.  At every peak incident to \(X\) it is zero or the identity,
since the slot there has dimension one.  It has the same value at
both peaks of each incoming tie.  Otherwise, acting on the row element
given by that tie and evaluating on the slots of its source would
produce just one of its two entries.  This would give the corresponding
individual matrix unit in the lower block, excluded by the definition
of a tie even in the original matrix space.  Hence the idempotent has
a common value on the peaks of \(X\) in each remaining component.
Every nonzero submodule of \(e_XJ(R_A)\) meets a peak, by the row
faithfulness argument in Proposition~\ref{prop:sources}.  On a given
component the image or the kernel of the idempotent must therefore be
zero.  This proves separation.
\end{proof}

By Lemma~\ref{lem:cover-window} and Proposition~\ref{prop:sources},
induction on the number of lower vertices gives directedness and
finite type in every window, starting with the semisimple peak algebra.
An indecomposable has \(Q=1\), since a finite-dimensional
division algebra over \(K\) equals \(K\).  Every lower corner in the
window is \(K\), by strict increase of \(L\) along radical maps.
Thus the form of the window is an integral unit form
\(\sum_i z_i^2+\sum_{i<j}a_{ij}z_i z_j\), with one coordinate for each
lower vertex and peak.  It is weakly positive, meaning positive on
each nonzero nonnegative integral vector.  A \emph{positive
\(1\)-root} of this form is a nonzero nonnegative integral vector at
which it takes the value \(1\).  Ovsienko's theorem on
positive \(1\)-roots, as stated in \cite[\S 1, p.~164]{DGOP}, gives
\begin{equation}\label{eq:cover-six}
 0\le n_{i,x}\le 6,\qquad 0\le v_x\le 6
\end{equation}
for each indecomposable.  This bound is independent of the window.
In particular it applies to every lifted indecomposable constructed
above by enclosing its occupied vertices in a window.

\subsection{A uniform bound by identifying two cuts}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:closed}]
For a finite right \(G\)-set or for the Cayley tree, decorate each
location \(x\) by \(z_x=((n_{i,x})_i,v_x)\), with only finitely many
nonzero decorations.  Put \(m_{ji}(w)=\dim_K C_{ji}(w)\).
Equations \eqref{eq:cover-form} and \eqref{eq:lifted-blocks} give
\begin{equation}\label{eq:cover-local}
 \begin{aligned}
 Q(z)&=\sum_x b_z(x),\\
 b_z(x)&=v_x^2+\sum_{i,j,w} m_{ji}(w)n_{i,x}n_{j,xw}
                    -\sum_i\sum_{p\in i} n_{i,x}v_{xg_p}.
 \end{aligned}
\end{equation}
The first sum in \(b_z(x)\) includes all lower endomorphism terms.
Even if several words lead to the same location, their contributions
add by the direct sum in \eqref{eq:word-blocks}.  Only words of length
at most \(\rho=2D_0\) occur.  Thus \(b_z(x)\) depends on the labelled
decorated ball of radius \(\rho\) at \(x\), and it vanishes whenever
\(z_x=0\).

Take a shape on the tree obtained by lifting an indecomposable.
We know \(Q(z)=1\) and \eqref{eq:cover-six}.  For an oriented edge
\(e=(a,b)\), let \(T_e\) be the half-tree containing \(a\) after
removing the edge, and put
\[
 M(e)=\sum_{x\in T_e} b_z(x).
\]
The shape which equals \(z\) on \(T_e\) and zero elsewhere has
nonnegative quadratic value.  The difference between that value and
\(M(e)\) involves only terms of \eqref{eq:cover-local} crossing the
cut.  All their initial vertices lie within distance \(\rho\) of \(a\).
The degree of the tree, the finite list of words and coefficients,
and \eqref{eq:cover-six} give an absolute bound \(c\) on this difference
independent of the shape and the cut.  The other half gives the same
estimate, and the two partial sums add to one.  Consequently
\[
 -c\le M(e)\le 1+c .
\]

Suppose the diameters of the supports were unbounded.  Along a
geodesic joining two occupied locations, orient all edges in the
direction of travel.  For each such edge record its signed generator
label, the rooted labelled decorated balls of radius \(\rho\) at
its two endpoints in order, and the integer \(M(e)\).  Only finitely
many records occur.  A sufficiently long geodesic therefore admits
two edges \(e=(a,b)\), \(e'=(c',d)\) in this order with equal records
and with \(\operatorname{dist}(b,c')>4\rho\).  We have
\(T_e\subset T_{e'}\), so the part
\[
 U=T_{e'}\setminus T_e
 \qquad\text{satisfies}\qquad
 \sum_{x\in U} b_z(x)=0 .
\]
It consists of the path from \(b\) to \(c'\) with all branches attached
between the cuts.  It carries a nonzero decoration.  Indeed the
geodesic lies in the connected union of the occupied word paths
constructed above.  Every edge of this union is within \(D_0\) of an
occupied lower location, and we may use an edge in the middle of the
segment.

Keep \(U\) and add an edge from \(c'\) to \(b\) with the common
signed label.  This restores exactly the missing directions at both
ends, including when the signed label is an inverse generator.  For
any \(x\in U\), following a reduced word of length at most \(\rho\)
gives the same terminal decoration as before cutting.  A path avoiding
the new edge is unchanged.  A path using it cannot cross it twice,
since the new circuit has length greater than \(\rho\) and the paths
are reduced.  After a crossing from \(c'\) to \(b\) the remaining path
sees the same decorations as it would have seen starting at \(d\),
by equality of the balls at \(b,d\).  In the reverse direction use
the balls at \(c',a\).  In both comparisons the remaining path cannot
immediately reverse the crossing or reach the other cut.  Thus every
local contribution in \(U\) is preserved.

Take a finite subgraph containing the new circuit and the balls of
radius \(\rho\) about all nonzero decorations in \(U\).  Complete the
partial injections for the generators to permutations on this finite
vertex set.  Every word needed at a nonzero decoration still follows
its prescribed path, and zero centres contribute zero.  We obtain
a finite right \(G\)-set carrying a nonzero nonnegative integral
shape of quadratic value zero, contrary to Lemma~\ref{lem:cover-nf}.

The diameters are therefore uniformly bounded.  The fixed degree of
the tree bounds the number of occupied locations, and
\eqref{eq:cover-six} bounds the total shape.  Since total shape was
preserved by the lifts, there are only finitely many possible shapes
of indecomposables in the original quotient problem.  Finiteness at
each shape proves finite type.  The subspace correspondence and the
reduction to the faithful action give the theorem.
\end{proof}

%% file: descent.tex
\section{Descent for matched types and the case of division corners}
\label{sec:descent}

In this appendix \(s\) is again separably closed, as in
Appendix~\ref{sec:finite}, and \(D/s\) is the finite purely
inseparable extension of Theorem~\ref{thm:subspace}.
We need two special cases of that theorem.  In the first one the residue
fields agree with \(D\), but the action of a lift of a residue scalar
can involve a derivation.  In the second one the effective endomorphism
rings are division rings and the residue fields may differ from \(D\).

\begin{theorem}[Matched types]\label{thm:matched}
Assume \(\mathrm{(NF)}\) and suppose that every indecomposable \(X\)
with \(V(X)\ne 0\) has residue field \(D\) as an \(s\)-algebra.
The categories of maps \(D^c\to V(X)\) and of subspaces of \(V(X)\)
are of finite type.  Every indecomposable in either category has
residue field \(D\) as an \(s\)-algebra, except that a pure lower
object on a zero fibre retains its original residue field.
\end{theorem}

We give the argument for the field case of \cite[Theorem~4.18]{Tang}.
The connection construction and the comparison of endomorphism rings
follow \cite[\S3 and \S\S4.5--4.6]{Tang}.  We will apply
Theorem~\ref{thm:closed} to the constant problem of
Section~\ref{sec:descent-constant} only after proving
\(\mathrm{(NF)}\) for it.

\subsection{The constant data and the coefficient derivations}\label{sec:descent-constant}

Remove the zero fibres and pass to the action image.  If there are
no remaining types, the only additional indecomposable is the pure
source of dimension one in the category of maps.  Otherwise write
\(\Gamma\) for the action algebra on \(W=\bigoplus_i W_i\), taking
one copy of each remaining type.  We use the bases of
Propositions~\ref{prop:slots} and~\ref{prop:bridges}.
The radical \(J\) of \(\Gamma\) is a \(D\)-space spanned by matrices
with entries in the prime field, since the normalized generators
and their products have such entries.  At a tied triple the corner
consists of
\[
 aI+uE_{21}+vE_{32}+wE_{31},\qquad
 v-u=-\delta_i(a),
\]
where \(\delta_i\) is an \(s\)-derivation of \(D\).
Let \(I_0\) index the tied triples, including those with \(\delta_i=0\).

Allow \(v\) and \(u\) to vary independently at each of these triples.
Writing \(E_{32}^{(i)}\) for the matrix unit \(E_{32}\) in the
\(i\)-th corner, this gives
\(\widehat\Gamma=\Gamma+\sum_{i\in I_0}DE_{32}^{(i)}\), a
\(D\)-algebra with \(J\) as a nilpotent ideal.
Indeed, on a block between distinct types,
multiplication by a new \(E_{32}\) moves each surviving entry down
or to the left, to a position available separately by
Lemma~\ref{lem:strict-multiples}.  In its own corner, products of the
new matrix with \(J\) lie in \(DE_{31}\).  A product
through another type returning to this corner belongs to \(J\).
In particular the map obtained by reading just the \(i\)-th
corner,
\[
 q_i=\pi_i+\epsilon\beta_i\colon
 \widehat\Gamma\longrightarrow D[\epsilon]/(\epsilon^2),
 \qquad q_i(f)=a+(v-u)\epsilon ,
\]
is a unital algebra map for \(i\in I_0\).  The difference of the two
adjacent entries of a product is
\((v-u)a'+a(v'-u')\), and all products returning through another
type have difference zero.  Together with the scalar maps at the
other corners, the \(q_i\) identify \(\widehat\Gamma/J\) with the
product of these dual number algebras and the remaining copies of
\(D\).  The primitive identities are unchanged.  The equations
\(\beta_i(f)+\delta_i(\pi_i(f))=0\) recover \(\Gamma\) and apply
entrywise to maps between arbitrary sums of the primitive types.

Fix an algebraic closure \(K\) of the prime field inside \(s\), which
exists since the prime field is perfect and \(s\) is separably closed.
For constant data over \(K\) we use the subscript \(0\) for the
original space or map and a field subscript for scalar extension.
The primitive identities, a basis selected from the
spanning matrices of \(J\), and the new matrix units define a model
\(\widehat\Gamma_0\) over \(K\).  A nonzero coordinate minor of this
basis computes the multiplication constants in the prime field.
The action on the coordinate space \(W_0\) and the maps \(\pi_i,\beta_i\)
have the same field of definition.  Put
\[
 B_0=\widehat\Gamma_0\times K,\qquad
 M_0=W_0\oplus\bigoplus_{i\in I_0} K\omega_i .
\]
On \(W_0\) the left action uses \(\widehat\Gamma_0\) and the right
action uses the last factor, corresponding to the source.  On
\(K\omega_i\) both actions use \(\pi_i\) on the first factor.
In particular the \(\omega_i\) commute with \(B_0\).  The derivations
we use are
\[
 \beta=\sum_i\omega_i\beta_i\colon B_0\to M_0,\qquad
 \theta=\beta_D+\sum_i\omega_i\delta_i\colon B_D\to M_D .
\]
Here and below \(\delta_i\) acts on the coefficients in a constant
basis.  Thus \(\omega_i\delta_i\) sends \(b\otimes a\) to
\(\omega_i b\otimes\delta_i(a)\).  Centrality gives the product rule,
and \(\theta\) is \(s\)-linear.

Let \(R\) be a finite-dimensional algebra over a field and \(M\) a
finite \(R\)-bimodule on which the two actions of this field agree.
For a linear derivation \(d\colon R\to M\) over that field, a
connection on a finite projective right module \(P\) is a linear
map over the field satisfying
\[
 \nabla\colon P\to P\otimes_R M,\qquad
 \nabla(pa)=\nabla(p)a+p\otimes d(a).
\]
Morphisms are horizontal \(R\)-maps, those satisfying
\(\nabla' f=(f\otimes 1)\nabla\).  In free coordinates every connection
is \(d-T\) with \(T\) a matrix over \(M\) acting on columns.  The
equation for a rectangular matrix \(f\) is
\begin{equation}\label{eq:descent-horizontal}
 d(f)+fT-T'f=0 .
\end{equation}
Projection of the coefficientwise connection on a free module gives
a connection on any projective summand.  Horizontal idempotents split
by restricting the connection to the two summands, so these Hom-finite
categories are Krull--Schmidt.  For connections, \(\mathrm{(NF)}\)
means finiteness of isomorphism classes on each fixed underlying
projective.  It suffices to know this on free modules of each rank.
One can add a fixed connection on a projective complement and then
cancel it by Krull--Schmidt.

Denote the connection categories for \(\beta,\beta_s,\theta\) by
\(\mathcal C_0,\mathcal C_s,\mathcal T_D\), respectively.  For
\(\mathcal T_D\) the base field for linearity of the connection is
\(s\).  In these three cases the displayed primitive identities,
including the source identity, have derivative zero.  Hence
\eqref{eq:descent-horizontal} holds also in their projective blocks.
For \(\theta\) the entries of \(T\) consist of an arbitrary map
\(u\colon D^c\to\bigoplus_i W_i^{n_i}\) and square matrices \(T_i\)
on the tied multiplicities.  With lower map \(f\) and source map \(h\)
the equations are precisely
\[
 f u=u'h,\qquad
 \beta_i(f)+\delta_i(\pi_i(f))
       +\pi_i(f)T_i-T_i'\pi_i(f)=0 \quad(i\in I_0).
\]
Taking \(h=1\) and
\(f=1-\sum_i T_i\otimes E_{32}^{(i)}\) gives an isomorphism to
the object with \(T_i'=0\) and \(u'=fu\).  Its inverse has a plus
sign.  Between objects with all \(T_i=0\) the equations give exactly
the maps over \(\Gamma\).  This proves an equivalence preserving all
multiplicities, as in \cite[Proposition~4.17]{Tang}.  In particular
\(\mathcal T_D\) satisfies \(\mathrm{(NF)}\).
Over \(K\) the identical operation identifies \(\mathcal C_0\) with
the map problem on projectives over
\(\Gamma_0=\bigcap_{i\in I_0}\ker\beta_i\subseteq\widehat\Gamma_0\)
with functor \(P\mapsto P\otimes_{\Gamma_0}W_0\).
Indeed the latter algebra has the radical \(J\) of \(\Gamma\) in constant coordinates
and one copy of \(K\) per type modulo it, so the projective shapes
agree.

\subsection{The image of the radical under a derivation}

Write \(J_R\) for the Jacobson radical of \(R\).  The following
arguments give the parts of \cite[Lemmas~3.1--3.3 and
Proposition~3.4]{Tang} used in comparing endomorphism rings.

\begin{lemma}\label{lem:descent-radical}
Let \(d\colon R\to M\) be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(R\) is local over \(s\) with residue field \(F\) finite
purely inseparable over \(s\), finiteness of the rank-one free
connections up to isomorphism implies \(d(J_R)=M\).
\item If \(M\ne0\) is faithful on the left, \(d(J_R)=M\) is impossible.
\item If \(d(J_R)=M\), for every \(T\in\Mat_n(M)\) there is a
\(g\in 1+\Mat_n(J_R)\) such that \(d(g)=Tg\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (a) and (c) induct on the dimension of \(M\), the case \(M=0\)
being immediate.  Choose a simple bimodule quotient \(L=M/M_1\) and
let \(d_L\) denote the quotient derivation.  Both actions of \(J_R\)
on \(L\) vanish by nilpotence.  Thus \(d_L(J_R)\) is a subbimodule.
If it equals \(L\), the subalgebra \(R_1=\ker d_L\) maps onto
\(R/J_R\) by subtracting radical lifts of derivatives.  Consequently
\(J_{R_1}=R_1\cap J_R\), since this kernel is nilpotent and the
quotient is semisimple.

In (a), \(L\simeq F\) with its usual two actions.  Indeed the
multiplication map \(F\otimes_s F\to F\) has nilpotent kernel by
pure inseparability.  If \(d_L(J_R)=0\), then \(d_L\) induces an
\(s\)-linear operator \(\eta\) on \(F\).  Take \(u\in M\) mapping
to \(1\).  For \(b,c\in s\), a unit \(f\) giving an isomorphism
from the matrix \(bu\) to \(cu\) satisfies
\(\eta(\bar f)=(c-b)\bar f\) with \(\bar f\ne0\).
For fixed \(b\) only finitely many \(c\) are possible, since \(\eta\)
has finitely many eigenvalues.  This contradicts rank-one finiteness
over the infinite field \(s\).  Hence
\(d_L(J_R)=L\).  Between matrices in \(M_1\), every horizontal map
and every horizontal inverse has entries in \(R_1\) by reduction
modulo \(M_1\).  Rank-one finiteness therefore passes to
\(d|_{R_1}\colon R_1\to M_1\), with the same residue field.
Induction supplies the remaining image \(d(J_{R_1})=M_1\).

For (b), suppose \(d(J_R)=M\).  Choose \(b_1\in J_R\) with
\(d(b_1)\ne0\) in the right socle of \(M\).  If \(b_j\in J_R^j\)
has this property, then
\[
 d(b_j J_R)=b_j d(J_R)=b_j M\ne0
\]
by left faithfulness.  This right submodule again contains a nonzero
right socle element, giving such a \(b_{j+1}\in b_j J_R\).
This contradicts nilpotence.

In (c) we have \(d_L(J_R)=L\) and \(d(J_{R_1})=M_1\), since a
radical lift of an element of \(M_1\) already belongs to \(R_1\).
Choose \(H\in\Mat_n(J_R)\) with \(d_L(H)=-\bar T\), and put
\[
 A=1+H,\qquad T_1=(d(A)+AT)A^{-1}.
\]
The entries of \(T_1\) lie in \(M_1\).  By induction there is a
\(g_1\in 1+\Mat_n(J_{R_1})\) with \(d(g_1)=T_1g_1\).
Writing \(g_1=Ag\) and using the product rule yields \(d(g)=Tg\).
\end{proof}

\begin{lemma}\label{lem:descent-central}
Let \(R\) be a finite-dimensional \(K\)-algebra,
\(N=\sum_i\Omega_i R\) a bimodule generated by elements commuting
with \(R\), and \(d\colon R\to N\) a \(K\)-derivation.
If the free connections of each rank for
\(\vartheta=d_D+\sum_i\Omega_i\delta_i\colon R_D\to N_D\)
have finitely many isomorphism classes, then \(d(J_R)=N\).
\end{lemma}

\begin{proof}
Suppose \(N\ne0\) and induct on \(\dim_K R\).
The left and right annihilators of \(N\) coincide by central
generation.  Write \(I\) for their common value.  If \(I\ne0\),
then \(d(I)\) is a subbimodule by the product rule.  Pass to
\(R/I\) and \(N/d(I)\).  The coefficient derivatives preserve
\(I_D\), so the terms \(\Omega_i\delta_i\) vanish on \(I_D\).
Every free matrix downstairs lifts, and isomorphisms descend.
Thus the quotient satisfies the same finiteness condition.
The image of \(I\) in \(R/J_R\) is an idempotent ideal, whence
\(I=I^2+(I\cap J_R)\).  As \(d(I^2)=0\), we have
\(d(I)\subseteq d(J_R)\).  Now induction and
\(J_{R/I}=(J_R+I)/I\) give the claim.

If \(I=0\), extension of scalars preserves faithfulness.  Take a
primitive idempotent \(e\) of \(R\).  The algebra \(eR_De\) is local
with residue \(D\), since \(R/J_R\) is split semisimple over \(K\).
The corner \(eN_De\) is faithful on the left.  In fact let
\(a=eae\) satisfy \(a\,e\Omega_i e=0\) for all \(i\).  By centrality
\(a\,e\Omega_i e=\Omega_i a\), so
\(aN_D=\sum_i\Omega_i aR_D=0\), and \(a=0\) by faithfulness of
\(N_D\).  In particular the corner is nonzero.
On the fixed projective \(eR_D\), identify the connection target
with \(eN_D\) and take \(\nabla_*(z)=e\vartheta(z)\).
Its commutator with left multiplication by \(a\in eR_De\) is
left multiplication by \(e\vartheta(a)e\).  All connections on this
projective are obtained by subtracting left multiplication by an
element of \(eN_De\).  Their morphisms are exactly the rank-one
equations for the corner derivation \(a\mapsto e\vartheta(a)e\).
This works even if \(\vartheta(e)\ne0\).
Finiteness of the free connections passes to the connections on
\(eR_D\), since one can add a fixed connection on \((1-e)R_D\) and
cancel it by Krull--Schmidt.  Lemma~\ref{lem:descent-radical}(a)
then gives surjectivity on the radical of the corner, contradicting
part~(b) of that lemma.
\end{proof}

\subsection{Endomorphisms after extension and recovery of all objects}

For an object \(Y\) of \(\mathcal C_s\), define \(GY\) on its
extension to \(D\) by
\begin{equation}\label{eq:descent-extension}
 \nabla_{GY}(y\otimes a)
   =(\nabla_Y y)\otimes a
        +\sum_i(y\otimes\omega_i)\otimes\delta_i(a).
\end{equation}
This is well defined since the \(\delta_i\) vanish on \(s\).
Centrality of \(\omega_i\) and the product rule for \(\delta_i\)
give the connection rule for \(\theta\) on multiplying \(y\otimes a\)
by any \(b\otimes c\in B_s\otimes_s D\).  Extending horizontal maps
thus gives a functor \(G\colon\mathcal C_s\to\mathcal T_D\).
For \(C\in\mathcal C_0\) write \(GC=G(C_s)\).

\begin{proposition}\label{prop:descent-end}
Assume that \(\mathcal T_D\) satisfies \(\mathrm{(NF)}\).
For \(C\in\mathcal C_0\) write
\[
 S_0=\End_{\mathcal C_0}(C),\qquad S=(S_0)_s,\qquad
 E=\End_{\mathcal T_D}(GC).
\]
Via extension of maps \(S\subseteq E\), and
\[
 E/J_E\simeq (S_0/J_{S_0})_D,\qquad J_E=EJ_S .
\]
In particular extension preserves indecomposability and distinguishes
nonisomorphic indecomposables of \(\mathcal C_0\).
\end{proposition}

\begin{proof}
We carry out the construction of \cite[Lemma~3.5 and
Proposition~3.6]{Tang}.  Let \(P\) be the underlying \(B_0\)-projective
of \(C\) and put
\[
 A=\End_{B_0}(P),\qquad
 H=\Hom_{B_0}(P,P\otimes_{B_0}M_0).
\]
Here \(A\) acts on \(H\) by \(a\otimes 1\) on the left and by
precomposition on the right.  The two terms of the commutator
\[
 \partial_C(a)=\nabla_C a-(a\otimes1)\nabla_C
\]
have cancelling Leibniz terms, so \(\partial_C\colon A\to H\) is a
derivation with kernel \(S_0\).  Each
\(\Omega_i\colon p\mapsto p\otimes\omega_i\) belongs to \(H\) and
commutes with \(A\).  Define
\[
 R^0=A,\qquad N^j=\sum_i\Omega_iR^j,\qquad
 R^{j+1}=\{a\in R^j\mid \partial_C(a)\in N^j\}.
\]
Since \(N^j\) is an \(R^j\)-bimodule, the \(R^j\) are decreasing
subalgebras containing \(S_0\).  The sequence stabilizes by finite
dimensionality.  Write \(R,N\) for the stable terms.

On sums of copies of \(GC\) subtract arbitrary matrices \(T\) with
entries in \(N_D\) from the given direct sum connections.  For a
map \(f\) between two such objects, \eqref{eq:descent-extension} gives
the horizontal equation
\begin{equation}\label{eq:descent-stable}
 (\partial_C)_D(f)+\sum_i\Omega_i\delta_i(f)+fT-T'f=0.
\end{equation}
Initially \(f\) has entries in \(A_D\).  If they lie in \((R^j)_D\),
the last three terms have entries in \((N^j)_D\), since coefficient
derivatives preserve subspaces defined over \(K\).  The linear
preimage defining \(R^{j+1}\) commutes with scalar extension.  Thus
the entries lie in \((R^{j+1})_D\) and ultimately in \(R_D\).
Conversely every such solution gives a horizontal map.  This holds
for inverse maps as well, so the free connection problem for \(R,N\)
inherits finiteness at each rank from \(\mathcal T_D\).
Lemma~\ref{lem:descent-central} gives
\[
 \partial_C(J_R)=N,\qquad S_0/J_{S_0}\simeq R/J_R .
\]
For the second assertion, subtract a radical lift of \(\partial_C(a)\)
from any \(a\in R\).  This gives surjectivity of \(S_0\to R/J_R\),
whose kernel \(S_0\cap J_R\) is nilpotent.

Take \(T=T'=0\) on one copy in \eqref{eq:descent-stable}.
Choose an \(s\)-basis of \(D\), put \(d=[D:s]\), and let \(\Xi_i\)
be the coefficient matrix of \(\delta_i\) on this basis.
On writing elements of \(R_D\) as columns over \(R_s\), the equation
for \(E\) becomes
\[
 \partial(x)+Ux=0,\qquad
 \partial=(\partial_C)_s,\qquad U=\sum_i\Omega_i\Xi_i\in\Mat_d(N_s),
\]
where \(\partial\) acts entrywise.  All radicals of finite
\(K\)-algebras in this argument extend to the radicals after any
field extension, since the radical before extension remains nilpotent and the
semisimple quotient is split.  Thus \(\partial(J_{R_s})=N_s\).
By Lemma~\ref{lem:descent-radical}(c) take
\(g\in 1+\Mat_d(J_{R_s})\) with \(\partial(g)=-Ug\).
The identity
\[
 \partial(gx)+Ugx=g\,\partial(x)
\]
identifies \(S^{\oplus d}\) with \(E\) by \(x\mapsto gx\) as
right \(S\)-modules.  Indeed the untwisted equations for maps are
linear over \(K\), so \(\End_{\mathcal C_s}(C_s)=S\), and right
multiplication by such a map acts on each coefficient.

For the ring structure use the restriction to \(E\subset R_D\)
of the quotient homomorphism onto \((R/J_R)_D\).
It is surjective because \(g\) reduces to the identity and \(S_0\)
surjects onto \(R/J_R\).  Its kernel is nilpotent and the quotient
semisimple.  As \(g\) and \(g^{-1}\) preserve the columns with entries
in \(J_{R_s}\), we get
\[
 J_E=E\cap(J_R)_D
     =g\bigl(J_S^{\oplus d}\bigr)
     =g\bigl(S^{\oplus d}J_S\bigr)=EJ_S .
\]
For \(C\) indecomposable, its residue field over the algebraically
closed field \(K\) is \(K\), so \(GC\) has local endomorphism ring
with residue \(D\).  For a sum of two distinct indecomposables the
new semisimple quotient is \(D\times D\).  This excludes an
isomorphism between their extensions, which would give
\(\Mat_2(D)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matched}]
Extension preserves projective multiplicities, so
Proposition~\ref{prop:descent-end} and \(\mathrm{(NF)}\) in
\(\mathcal T_D\) give only finitely many constant indecomposables
of each shape.  A fixed shape has finitely many partitions into
nonzero shapes.  Hence \(\mathcal C_0\) satisfies \(\mathrm{(NF)}\).
Its description over \(\Gamma_0\) permits application of
Theorem~\ref{thm:closed} over the algebraically closed field \(K\),
with \(V=-\otimes_{\Gamma_0}W_0\) on finite projective
\(\Gamma_0\)-modules.
Take \(C\) to be the sum of representatives of the resulting finite
list of indecomposables.  We justify both passages
\[
 \mathcal C_s=\add C_s,\qquad \mathcal T_D=\add GC
\]
as in \cite[Lemmas~3.8--3.10 and Theorem~3.11]{Tang}.

Every projective shape over \(B_s\) comes from \(K\) since the
semisimple quotient of \(B_0\) is split.  On a fixed projective the
connections are an affine space over \(K\), with finitely many
isomorphism classes there, represented by sums of summands of \(C\).
For each representative the condition that a variable connection
be isomorphic to it is constructible over \(K\).  Indeed, fix the
rank and a pivot minor for the linear equations on horizontal maps.
On this stratum a basis of solutions is given by rational functions
with nonvanishing denominators.  There is an isomorphism precisely
when the determinant on a formal linear combination of this basis
is a nonzero polynomial, using infinitude of the field.  Here the
determinant is taken on the underlying vector space.  The same
finite tests apply over an algebraic closure of \(s\).  If a point
there escaped all the classes, the resulting nonempty constructible
set would have a \(K\)-point by the Nullstellensatz.  For an
\(s\)-connection an isomorphism over the algebraic closure already
exists over \(s\), since the solution space extends by scalars and
the nonzero determinant polynomial takes some nonzero value over
\(s\).  This proves the first equality.

Restriction of scalars gives
\(\Psi\colon\mathcal T_D\to\mathcal C_s\).
Indeed \(B_D\) is finite free over \(B_s\), and the target of a
connection on \(P\) identifies under restriction by
\[
 P\otimes_{B_D} M_D \longrightarrow P\otimes_{B_s}M_s,\qquad
 p\otimes(m\otimes a)\longmapsto pa\otimes m .
\]
The connection rule over \(B_s\) uses \(\beta_s\) because all
\(\delta_i\) kill \(s\).  Restriction reflects isomorphisms, as
the inverse of a bijective horizontal \(B_D\)-map is horizontal and
\(B_D\)-linear.  We have a natural bijection
\[
 \Hom_{\mathcal T_D}(GY,X)\simeq
 \Hom_{\mathcal C_s}(Y,\Psi X).
\]
In fact \(h\colon Y\to\Psi X\) extends by
\(y\otimes a\mapsto h(y)a\).  The horizontal equation for the
extension has identical terms
\(\sum_i(h(y)\otimes\omega_i)\delta_i(a)\) on the two sides by
\eqref{eq:descent-extension}.  Restricting at \(a=1\) gives the
inverse correspondence.

With \(S,E\) as in Proposition~\ref{prop:descent-end}, the right
\(E\)-module \(U=\Hom_{\mathcal T_D}(GC,X)\) is therefore projective
over \(S\), since \(\Psi X\in\add C_s\).  Take a projective cover
\(Q\twoheadrightarrow U\) over \(E\), with kernel \(L\).  Then
\[
 L\subseteq QJ_E=QJ_S .
\]
Apply an \(S\)-linear retraction \(Q\to L\) to get \(L=LJ_S\),
so \(L=0\).  Thus \(U\) is projective over \(E\).  Splitting the
corresponding idempotent on a finite sum of \(GC\) gives an object
\(Y\in\add GC\) representing \(U\).  The module isomorphism
\(\Hom(GC,Y)\to U\) is induced by a morphism \(Y\to X\), as one
sees first on free modules by evaluation on their bases and then
on summands.  After restriction this morphism induces an isomorphism
on \(\Hom(C_s,-)\) by the adjunction.  Both restricted objects lie
in \(\add C_s\), where this functor reflects isomorphisms.
Hence \(Y\to X\) is an isomorphism.  This proves the second equality.

Krull--Schmidt and Proposition~\ref{prop:descent-end} now give
finite type and residue \(D\) for the indecomposables in the action
image.  Restoring the nilpotent kernel preserves the residues.
The removed zero fibres contribute just the original pure lower
indecomposables with their own endomorphism rings.  Passing from
maps to subspaces amounts to retaining the injections, so the
conclusions hold there as well.
\end{proof}

\subsection{Division corners}

We give a direct proof of the case of \cite[Proposition~5.1]{Tang}
needed here, namely Theorem~\ref{thm:division} below, in which each
primitive corner of the action image is a division ring, using
Proposition~\ref{prop:sources}.  The following
flag calculation will also be used in the mixed case.

\begin{lemma}\label{lem:quadratic-flag}
Let \(F/D\) be purely inseparable of degree two.  A finite flag of
\(D\)-subspaces in a finite-dimensional \(F\)-space, with repetitions
allowed, splits as a direct sum of flags on \(F\)-lines.  For a fixed
number of stages this category, with \(F\)-linear maps preserving the
stages, is directed and of finite type.
\end{lemma}

\begin{proof}
Write \(F=D(u)\) with \(u^2\in D\) in characteristic two.  Include
zero and the ambient space as the first and last stages of the flag
\((V_i)\).  In a nonzero ambient space choose \(v\ne0\) at the first
nonzero stage \(i\), and let \(j\) be the first stage containing
\(uv\).  There is a \(D\)-functional \(\lambda\) vanishing on
\(V_{j-1}+Dv\) with \(\lambda(uv)=1\).  For \(j>i\) this follows
from \(v\in V_{j-1}\), and for \(j=i\) from \(V_{i-1}=0\) and
independence of \(v,uv\).  The map
\[
 w\longmapsto v\bigl(\lambda(uw)+u\lambda(w)\bigr)
\]
commutes with multiplication by \(u\) and fixes \(v\).  Hence it
projects \(F\)-linearly onto \(Fv\).  Between stages \(i\) and
\(j-1\) its image lies in \(Dv\), and from \(j\) onwards each stage
contains \(Fv\).  The projection splits off a line flag.  Induct
on the remaining dimension.  A line flag is indecomposable and
its isomorphism class is determined by \(i,j\), since multiplication
by \(F^\times\) is transitive on the \(D\)-lines in \(F\).
A nonzero map between line flags is invertible on the ambient spaces.
In a cycle the dimensions at each stage would have to agree, so all
the maps would be flag isomorphisms.
\end{proof}

\begin{lemma}\label{lem:descent-cubic}
For a field extension \(F/D\) of degree three, consider pairs of a
finite \(F\)-space \(A\) and a finite \(D\)-space \(B\) with a
\(D\)-linear map \(A_D\to B\), where \(A_D\) denotes restriction
to \(D\).  With commutative squares as morphisms, linear over the
respective fields at the endpoints, this category is directed and
of finite type.
\end{lemma}

\begin{proof}
We alternate the given orientation with maps \(B\otimes_D F\to A\)
linear over \(F\).  In either orientation an indecomposable other
than the simple at the sink has surjective map, since a complement
to the image splits off at the sink.
For a surjection \(A_D\to B\), replace \(B\) by its kernel \(B'\)
and take the \(F\)-linear extension \(B'\otimes_D F\to A\) of
the inclusion.  This is an equivalence onto the full subcategory
where the adjoint map \(B'\to A_D\) is injective.  The inverse
takes the cokernel of that injection.  Indeed a commutative square
induces a map on kernels, and a square preserving the inclusions
induces the unique required map on cokernels.

For the reverse orientation replace the sink \(A\) by the kernel
\(A'\) of \(B\otimes_D F\to A\).  The inclusion
\(A'\hookrightarrow B\otimes_D F\) corresponds to a map
\(A'_D\to B\) by composition with \(1\otimes\tau\) for any fixed
nonzero \(D\)-functional \(\tau\colon F\to D\).
This correspondence is a natural bijection of Hom spaces, since
\[
 F\xrightarrow{\ \sim\ }\Hom_D(F,D),\qquad
 a\longmapsto \tau(a\,\cdot)
\]
is \(F\)-linear and injective by invertibility of nonzero \(a\).
Explicitly, for dual bases \(z_i,z_i^*\) under the pairing
\((a,b)\mapsto\tau(ab)\), a map \(f\colon A'_D\to B\) corresponds
to \(a\mapsto\sum_i f(az_i)\otimes z_i^*\).  Taking the cokernel
of the recovered inclusion again gives the inverse on the
subcategory with injective adjoint.  Both equivalences preserve
indecomposables and nonzero radical maps between them, since the
full subcategories are closed under summands.

Measure \(A\) by \(\sqrt3\dim_F A\) and \(B\) by \(\dim_D B\).
Starting with the sink and source sizes \(t_{-1},t_0\), the sizes
of the new kernels satisfy
\[
 t_{j+1}=\sqrt3\,t_j-t_{j-1}.
\]
Indeed the dimensions of the two sorts of kernels over their own
fields are \(3\dim_F A-\dim_D B\) and
\(\dim_D B-\dim_F A\), respectively.  The recurrence gives
\(t_{j+6}=-t_j\), so a nonzero indecomposable must reach a sink
simple within six reflections.  Inverting the equivalences gives a
finite list.  A nonzero morphism onto a sink simple splits, since
the simple is supported at the sink alone.  A cycle of nonzero
radical maps can therefore contain no sink simple, and the entire
cycle could be reflected indefinitely, a contradiction.
\end{proof}

\begin{theorem}[Division corners]\label{thm:division}
Assume \(\mathrm{(NF)}\).  After removing the zero fibres and passing
to the action image, suppose each primitive corner is a division
ring.  Then both the original map problem and its subspace problem
are of finite type.  Moreover the category \(\mathcal P(R)\) of
Section~\ref{sec:covers} for the action image with one peak \(D\)
is directed.
\end{theorem}

\begin{proof}
Use the notation of Section~\ref{sec:covers} with \(C\) the
effective lower algebra and \(B=D\).  It suffices to prove finite
type and directedness of \(\mathcal P(R)\).  Indeed, by the
description of the map problem by triples in
Section~\ref{sec:covers}, \(\mathrm{(NF)}\) and finite type each
hold for the map problem of the action image if and only if they
hold for
\(\mathcal P(R)\).  At the end
only finite type will be carried back through the action kernel
and the restoration of zero fibres.

\emph{Order and sources.}
The primitive corners are the fields \(L_i\).
By Proposition~\ref{prop:slots} each \(W_i\) is a single simple
\(L_i\)-\(D\)-bimodule.  It is a matched \(D\)-line, a DOWN
\(D\)-line, or an UP space \(F_D\) with \(F=L_i\) of degree two
or three over \(D\).  For distinct types \(Y,X\) put
\[
 H_{XY}=e_XCe_Y\subseteq\Hom_D(W_Y,W_X).
\]
Whenever \(H_{XY}\ne0\), simplicity at the two ends gives
\begin{equation}\label{eq:descent-images}
 \sum_{h\in H_{XY}}\im h=W_X,\qquad
 \bigcap_{h\in H_{XY}}\ker h=0 .
\end{equation}
Indeed these are subbimodules at \(X\) and \(Y\), respectively.
Thus two composable nonzero spaces have a nonzero product.
As the diagonal corners have zero radical, \(Y<X\) defined by
\(H_{XY}\ne0\) is a strict partial order.  If one endpoint is a
matched \(D\)-line, a nonzero \(H_{XY}\) is the entire space of
\(D\)-linear maps.  It is a \(D\)-subspace by that endpoint.
For \(W_Y=D\) its values at \(1\) span \(W_X\), and for \(W_X=D\)
its functionals have zero common kernel, by
\eqref{eq:descent-images}.

The ordinary quiver is acyclic, and its lower sources are the
maximal types in this order, since the ordinary arrows reverse the
lower matrices and the peak is a sink.  We induct on the number
of lower types.  With none, only the peak remains.  After deletion
of any lower source the smaller problem inherits \(\mathrm{(NF)}\)
by setting its multiplicity to zero, and the remaining corner fields
are unchanged.  Hence the inductive conclusion holds after each
such deletion.

For a maximal \(X\), the radical \(e_XJ(R)\) of the projective at
\(X\) has peak \(W_X\).  Every nonzero submodule meets the peak,
since any nonzero lower component \(h\in H_{XY}\) has nonzero
product with some element of \(W_Y\).  This holds over the algebra
with \(X\) deleted, as the radical has zero \(X\)-component.
In particular a \(D\)-line at the peak makes this radical
indecomposable.

Now let \(W_X=F_D\) be UP, and suppose that some
\(H=H_{XY}\) is nonzero and proper in \(\Hom_D(W_Y,F)\).
A nontrivial direct decomposition of \(e_XJ(R)\) would give a
nontrivial idempotent \(p\in\End_D F\) on the peak satisfying
\(pH\subseteq H\).  Indeed the projection on the \(Y\)-component
sends \(h\) to \(p h\), by multiplication with elements of \(W_Y\).
Either \(p\) or \(1-p\) has rank one since \([F:D]\le3\).
The algebra of operators preserving \(H\) by postcomposition
contains the multiplications by \(F\).  From a rank-one operator
\(v\tau(-)\) it therefore contains all operators
\(av\tau(b\,\cdot)\) with \(a,b\in F\).  They give all rank-one
operators by the duality used in Lemma~\ref{lem:descent-cubic},
valid in any finite degree.  Thus \(\End_D F\) preserves \(H\).
But the rows \(\phi h\), for \(\phi\in\Hom_D(F,D)\) and \(h\in H\),
span the dual of \(W_Y\) by \eqref{eq:descent-images}.  Every
rank-one map into \(F\) is consequently a sum of maps \((x\phi)h\)
in \(H\), contradicting properness.
If every maximal type is covered by these arguments, every lower
source is separated, so Proposition~\ref{prop:sources} completes
the induction in this case.

\emph{A maximal UP type with all nonzero incoming spaces full.}
Choose such a type \(X\) in the remaining case.  In degree three
there are no types incomparable with \(X\).  In degree two these
types are matched \(D\)-lines forming a chain \(C_1<\cdots<C_r\).
Indeed the forbidden sums in Proposition~\ref{prop:slots}(i)
are \(3+1,\ 2+2,\ 2+1+1\).  The chain is an upper set, since a
successor equal to or below \(X\) would make its predecessor
comparable with \(X\).  All other types distinct from \(X\) are
predecessors of \(X\).

Write the structure map \(h\colon P\otimes_C W\to V\) in blocks
\(h_Y\colon W_Y^{n_Y}\to V\).  On an indecomposable other than a
pure lower object the total map \(h_{\mathrm{ch}}\) from the chain is
injective.  Otherwise choose a nonzero kernel vector on the chain.
Make its first nonzero block a basis vector and add the later
components to that vector by shears into the later chain types.
The shears exist because all forward spaces on the chain are full.
In this basis one column is zero and splits off a pure lower
summand.

Suppose \(n_X>0\).  The chain map is injective also for the pure
lower object at \(X\), as the chain is then absent.  Put
\[
 U=\im h_X,\qquad T_j=\sum_{\ell\ge j}\im h_{C_\ell},
 \qquad T_{r+1}=0.
\]
Choose a basis of \(V\) such that \(U\) and every \(T_j\) are
spanned by subsets of it, which exists since a flag and a subspace
always admit a common adapted basis.  Let \(\pi\) be the
\(D\)-linear projection of \(V\) onto \(U\) killing the basis
vectors outside \(U\).  It preserves each \(T_j\).
For each predecessor \(Y<X\),
lift \(\pi h_Y\) through \(h_X\) and subtract this lift by a
shear from \(Y\) to \(X\).  Fullness allows every such lift, and
the new maps satisfy \(\pi h_Y=0\) without changing \(h_X\) or
the chain map.  We obtain an idempotent with peak \(\pi\) and
lower blocks given by the identity at \(X\), zero at predecessors,
and \(h_{\mathrm{ch}}^{-1}\pi h_{\mathrm{ch}}\) on the chain.  The inverse
here is taken on \(T_1\), and tail preservation gives exactly the
allowed triangular blocks.  Since \(X\) occurs, this idempotent
is nonzero.  Indecomposability forces it to be the identity.
Hence no predecessor occurs and \(h_X\) is surjective.

In degree three we are left with the two spaces and one map of
Lemma~\ref{lem:descent-cubic}.  In degree two we pull the tail
flag back to the \(F\)-space \(F^{n_X}\), obtaining
\[
 0\subseteq\ker h_X\subseteq h_X^{-1}T_r
 \subseteq\cdots\subseteq h_X^{-1}T_1\subseteq F^{n_X}.
\]
For an empty chain only the kernel and the ambient space are needed.
Maps between these objects are precisely the \(F\)-linear maps
preserving this \(D\)-flag.  The kernel determines the induced
quotient map at the peak, and the injective chain maps determine
its lower chain blocks by tail preservation.  There are no blocks
between \(X\) and the chain in either direction.  Conversely take
the quotient by the kernel stage and split its successive tails
as \(D\)-spaces to reconstruct an object.  Thus decompositions of
flags give decompositions of objects, and
Lemma~\ref{lem:quadratic-flag} gives a finite directed list.

Finally, a map from an indecomposable containing \(X\) to one
omitting \(X\) is zero at the peak, since \(X\) is maximal and
\(h_X\) is onto.  Its only possible lower components go from the
chain to the chain, by the upper set property.  Injectivity on the
target chain forces them to vanish unless the target is a pure
lower chain object.  From such an object a nonzero map between
indecomposables can again go only to a pure lower chain object,
and a radical map goes strictly forward.  No cycle can therefore
meet both parts of the list.  The objects omitting \(X\) are
already covered by induction.  This proves directedness and finite
type, as required.
\end{proof}

%% file: mixed.tex
\section{The mixed case of the subspace theorem}\label{sec:mixed}

In this appendix $s$ is separably closed, as in
Appendix~\ref{sec:finite}. We complete the proof of Theorem~\ref{thm:subspace}. Denote by
$\mathcal C$ the action image on the types with nonzero fibre
and use the notation of Section~\ref{sec:slots}. We assume (NF)
throughout and put $d=[D:s]$.
Theorems~\ref{thm:matched} and~\ref{thm:division} take care of the cases
in which all types are matched or all are unmatched, respectively.
In the presence of both kinds, Proposition~\ref{prop:slots} leaves
characteristics three and two. We follow the reductions of
\cite[\S5]{Tang} over the field $s$. In characteristic two we shall
change the order of the indices after interchanging the variables.
The last step will require a simultaneous decomposition at several
positions, since one summand can contribute to two successive subspace
problems.

\subsection{The order on the unmatched types and the cubic case}

Call a space of maps between two fibres \emph{full} if it consists
of all $D$-linear maps between them. We use a single row or column
for each matched slot, even when it belongs to a larger fibre.
The following observations give the order used in
\cite[Lemmas~5.2--5.3 and Proposition~5.4]{Tang}.

For a nonzero space $A$ of maps between unmatched types $i$ and $j$,
\[
       \sum_{f\in A}\im f=W_j,\qquad
       \bigcap_{f\in A}\ker f=0.
\]
Indeed, these spaces are stable under the respective corner fields,
and the fibres are simple bimodules. Thus two composable nonzero
spaces have a nonzero product. The nonzero directions between
distinct unmatched types are transitive and have no cycles, since
they are radical maps and every unmatched corner is a field. Any
two such types are comparable by Proposition~\ref{prop:slots}, as
their two values of $\nu$ sum to at least four. Number them
$1,\ldots,m$ in the direction of the maps. A full space remains full
on composition with a nonzero space on either side, taking sums of
products. Indeed, the images span the target and the rows span the
dual of the source, so all rank-one maps are obtained in the sum.

Maps from a matched fibre $D^r$ to an unmatched fibre consist of
independent full columns on an initial segment of its slots. Maps in
the other direction consist of independent full rows on a final
segment. To see this for an UP type, write its fibre as $F_D$.
The column entries are in $F$ and the row entries are in
$\Hom_D(F,D)\simeq F$, using $a\mapsto\lambda(a\,\cdot)$ for any
nonzero $D$-functional $\lambda$. The map is injective since each
nonzero $a$ is a unit. In either case the space is an $F$-subspace
stable under the single Jordan shift supplied by the matched
corner. The submodules of $F[t]/(t^r)$ are the ideals $(t^h)$,
which gives the stated segments. For a DOWN type take a map into
the matched fibre with earliest possible nonzero row $k$. Shift
this row to the last one and use the matched lifts of scalar
diagonals to obtain all multiples there. Shift it next to row
$r-1$ and subtract the already available last row. Descending to
$k$ gives the assertions for rows, since the strictly triangular
terms of the scalar lifts affect only the rows already obtained.
For columns start at the last supported column and shift it first
to column one, then successively to the right. The same subtraction
uses the earlier columns. Independent choices at all multiplicities
follow by taking matrices of these maps.

For a matched slot $q$, write
\[
  l_q=\max\bigl(\{i\mid i\to q\}\cup\{0\}\bigr),\qquad
  r_q=\min\bigl(\{i\mid q\to i\}\cup\{m+1\}\bigr),
\]
where the arrows denote nonzero entries. By composition and the full
rows and columns, the incoming indices form an initial segment and
the outgoing indices a final segment. They are disjoint. Otherwise
the two independent maps at that slot could be composed to give a
nonzero radical endomorphism of an unmatched type. In particular
$l_q<r_q$.

In characteristic three, $3+1=4$ forces $r_q=l_q+1$ for every $q$,
by Proposition~\ref{prop:slots}. Insert each matched slot in this
gap in the ordered list, breaking ties arbitrarily. For every
earlier row and later row belonging to different kinds there is now
an independent full space from the first to the second.

Split off the kernel of the structure map and write the remaining
injection in rows $f_j$ with common source $U$, collecting copies
of each slot or unmatched type into one row. Take
\[
 A_0=U,\qquad A_j=A_{j-1}\cap\ker f_j,\qquad
 A_{j-1}=B_j\oplus A_j .
\]
Thus $U=\bigoplus B_j$, and $f_i$ is injective on $B_i$ and zero
on all later $B_j$. Process the target rows $j$ in increasing order.
In row $j$ kill the restrictions to $B_i$ of the other kind with
$i<j$, in decreasing order of $i$, by subtracting a map through
$f_i$. It exists by extension from $f_i(B_i)$ and is realized by a
shear between distinct types. Since the full space from row $i$ to
row $j$ is independent, this shear is $1+g$ with $g$ zero outside
the single block with source row $i$ and target row $j$. Each operation changes just row $j$
and leaves its restrictions to $B_h$ with $h>i$ unchanged. In
particular the injectivity and vanishing properties used at later
steps persist. Projecting onto the two kinds of whole types
and the corresponding sums of the $B_j$ now splits the object.
Each of the two restricted problems inherits (NF), so
Theorems~\ref{thm:matched} and~\ref{thm:division} prove the cubic
case.

\subsection{Interchanging the variables}

For the rest of the proof $\operatorname{char}s=2$. We use
subfunctors with values in finite-dimensional $s$-spaces. A \emph{subvalue}
is the value of a chosen subfunctor at one object. It is stable
under the endomorphisms of that object. At an object whose
endomorphism ring is a field $S$, the possible subvalues there alone
are exactly the $S$-subspaces. Lemma~\ref{lem:sandwich} extends
such a choice by taking the sum of its images. We use the same
lemma for a full additive subcategory of prescribed subvalues. The
lower bound is the sum of the incoming images, the upper bound
is the intersection of the outgoing inverse images, and maps
factoring through a prescribed object act by zero on the quotient.

Here is the change of variables we need, in the form of
\cite[Lemma~5.5]{Tang}. For subfunctors, (NF) means that for each
fixed object in the retained variable there are only finitely many
isomorphism classes of choices.

\begin{lemma}\label{lem:mixed-images}
Let $\mathcal A,\mathcal B$ be Hom-finite idempotent-complete
additive $s$-categories with finite additive generators. Let
$R(a,b)$ be an $s$-bilinear functor, covariant in both variables,
with finite-dimensional values. Consider elements $(a,b,z)$ with
$z\in R(a,b)$ and morphisms
\[
  f\colon a\to a',\qquad g\colon b'\to b,\qquad
  R(f,1)z=R(1,g)z'.
\]
The following three problems are equivalent for finite type and
also for (NF), where the shape of an element is $(a,b)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The elements just described.
\item Objects $a$ with a subfunctor of $R(a,-)$, with all
      subfunctor-preserving maps in $\mathcal A$.
\item Objects $b$ with a subfunctor of $R(-,b)$, with all
      subfunctor-preserving maps in $\mathcal B$.
\end{enumerate}
\end{lemma}

\begin{proof}
The element equation splits an idempotent pair, since in the
resulting direct sums the two off-diagonal components of $z$ are
zero. For (ii), take the image of
$\mathcal B(b,-)\to R(a,-)$ given by $z$. Evaluation on a finite
generator $B$ identifies finite covariant functors with finite
modules over $\End(B)$, and representables with the projectives.
Indeed, on sums of $B$ this is matrix evaluation, and passing to
summands splits idempotents on both sides.

Every image has a projective cover, whose composite with the
inclusion gives an element by Yoneda. Every other epimorphism from
a representable onto this image lifts to the cover. The lift is
surjective by superfluity of the cover kernel and splits by
projectivity. This presents the element as a minimal one plus a
summand $(0,b_0,0)$. A map of retained objects preserving images
lifts by projectivity to a map of presentations, so the image
functor is full. Between minimal presentations a map in its kernel
sends the presenting projective into the radical of the target
projective. A product of such maps vanishes once its length reaches
the nilpotence index of $\rad\End(B)$. Thus isomorphisms and
idempotents lift, and minimal presentations correspond on
isomorphism classes and indecomposables. Here minimality is closed
under sums and summands by the radical criterion for a projective
cover. The extra pure summands come from a finite list.

At fixed $a$ every image can be presented on the same object
$B^{\dim_s R(a,B)}$, since a vector space basis of the evaluated
image generates it as a module. In the reverse direction, at fixed
$a,b$ only finitely many pure complements of the minimal
presentation are possible by Krull--Schmidt. This proves both
claims for (ii). Interchanging the variables reverses the element
arrows and gives (iii).
\end{proof}

Apply the lemma to $V(X)\otimes_D U^*$, whose elements are the
original maps $U\to V(X)$. Retain $E=U^*$ as lower variable,
reversing the arrows of the original problem. Explicitly a map
$u\colon U\to V(X)$ gives the image of
\[
            \mathcal C(X,-)\longrightarrow V(-)\otimes_D E,
                      \qquad h\longmapsto V(h)u .
\]
The source map of a morphism $u\to u'$ dualizes to a map
$E'\to E$ preserving these images. First prescribe all subvalues on
the unmatched types in the upper category $\mathcal C$. Denote
the category of these prescriptions by $\mathcal G$. Its maps
are all $D$-linear maps on $E$ preserving the subvalues.

\subsection{The unmatched subvalues}

We describe $\mathcal G$ following \cite[Lemmas~5.7--5.9]{Tang}.
Call a nonzero proper space of maps between distinct unmatched
types \emph{weak}. For two UP types with the same $F=D(u)$,
$u^2\in D$, the commutator with multiplication by $u$ on
$\End_D(F)$ is $F$-linear for the left action. It has square zero
and kernel the multiplication operators, an $F$-line in an
$F$-plane. A stable proper nonzero subspace is therefore this line.
For distinct UP fields their tensor product over $D$ is their
compositum of degree four, since adjoining a generator of the
second still has degree two. It acts on a space of dimension one
over that compositum. Two DOWN types with distinct fields generate
$D$ by the degree argument of the preceding sentence, carried
out inside $D$. If their fields
coincide, a weak space is $\lambda L\subset D$ for
$\lambda\in D^\times$. Between UP and DOWN the full space is
one-dimensional over the UP field. These exhaust the cases by
stability under the two corner actions.

Divide the order into maximal segments joined by weak adjacent
spaces. All types in a segment have the same kind and field.
In a DOWN segment rescale the successive $D$-coordinates so that
each adjacent weak space is $L$. By composition every other weak
space there is also $L$. In UP the corresponding spaces are the
multiplication field $F$. Full spaces between nonadjacent indices
within a segment must still be imposed.

At an UP index the subvalue $M_i$ is an $F$-subspace of $F\otimes_D E$.
Write $C_i$ for the largest $D$-subspace of $E$ with
$F\otimes_D C_i\subseteq M_i$, and $\Sigma_i$ for the smallest with
$M_i\subseteq F\otimes_D \Sigma_i$. They are obtained by testing
$1\otimes v$ for membership and by spanning the coefficients in a
$D$-basis of $F$, respectively. At a DOWN index the subvalue is an
$L$-subspace of $E$, $C_i$ is the largest $D$-space it contains,
and $\Sigma_i$ its $D$-span. A weak space requires $M_i\subseteq M_j$.
A full space requires exactly
\[
                              \Sigma_i\subseteq C_j ,
\]
as one sees by applying all rank-one maps between the fibre
factors. Both $(C_i)$ and $(\Sigma_i)$ are increasing. At a full adjacent
space take
$E=\Sigma_i\oplus A\oplus B$ with $C_{i+1}=\Sigma_i\oplus A$. All earlier
subvalues are supported on the first summand and all later subvalues
contain the full first two summands. The three projections preserve
the subvalues. Splitting at such boundaries reduces us to a flag in a
single segment, extended by zero before it and by full subvalues after
it, and to ordinary jumps from zero to full.

For a DOWN flag use Lemma~\ref{lem:quadratic-flag} with fields
$L\subset D$. For UP we need the following second flag calculation.
We state it for $D\subset F$ so it can also be used with
$L\subset D$ later.

\begin{lemma}\label{lem:mixed-extended-flag}
Suppose $F=D(u)$ is purely inseparable of degree two. An $F$-flag
in $F\otimes_D E$ splits by projections defined over $D$ into flags
on $D$-lines with one jump and flags on $D$-planes with intermediate
line $F(1,u)^{\mathsf t}$ and a later jump to the whole plane.
\end{lemma}

\begin{proof}
Append the full space to the flag. If the first nonzero stage
contains a nonzero $x\in E$, any $D$-projection onto $Dx$ works.
Otherwise take $x+uy$ in this stage, nonzero. Then $x,y\in E$ are
$D$-independent. Let $j$ be the first stage containing $P=Fx+Fy$.
Stage $j$ comes after the first nonzero stage, since $P$ contains
$x$ and the first nonzero stage contains no nonzero element of $E$.
The preceding stage contains $x+uy$ but not $P$, so it meets the
$F$-plane $P$ in $F(x+uy)$. Choose an $F$-functional
vanishing on that stage with values $u,1$ on $x,y$, possible since
$u+u=0$. On $E$ write the functional as $u\alpha+\beta$ with
$D$-functionals $\alpha,\beta$. The projection
$w\mapsto x\alpha(w)+y\beta(w)$ fixes $x,y$. Its extension takes stages
before $j$ into $F(x+uy)$ since $u\alpha+\beta$ vanishes there. It preserves
all later stages because they contain $P$. Induction on the
complement proves the lemma.
\end{proof}

Consequently $\mathcal G$ has just the following indecomposable
types, described here in the original order.
\begin{itemize}
\item $Y_t$ for $1\le t\le m+1$ is the gate on a $D$-line with
      zero subvalues before $t$ and full subvalues from $t$ on.
\item $Z_{ab}$ for $1\le a<b\le m+1$ has zero subvalues before $a$,
      a fixed proper subvalue on $[a,b)$ and full subvalues from $b$ on.
      The interval must lie in a single segment and contain no two
      endpoints of a full space. In UP the carrier is $D^2$ and
      the subvalue is $F(1,u)^{\mathsf t}$ in $F^2$. In DOWN the
      carrier is $D$ and the subvalue is $L$, where $D=L(u)$.
\end{itemize}
Indeed, the proper subvalue has full $D$-support and zero $D$-core,
so the extra full spaces impose precisely the indicated exclusions.
These conditions are inherited by every flag summand. Fix the same
$u$ and coordinates throughout each segment. The endomorphism
field of a gate is $D$. On a proper subvalue it is $S=F$ in UP and
$S=L$ in DOWN. In UP the matrices preserving the line are exactly
\begin{equation}\label{eq:mixed-regular}
        M(a+ub)=
         \begin{pmatrix}a&b\\u^2b&a\end{pmatrix},
         \qquad a,b\in D ,
\end{equation}
by comparing the two coefficients in the image of
$(1,u)^{\mathsf t}$. In DOWN a scalar preserving $L$ lies in $L$.
This also proves indecomposability. In particular $\mathcal G$ has
a finite additive generator.

\subsection{The remaining slots and the gates}

Let $\mathcal B$ be the full additive category on the matched types.
After prescribing $g\in\mathcal G$, Lemma~\ref{lem:sandwich} leaves a
subfunctor on $\mathcal B$ of a bifunctor $R(g,X)$, covariant in
both variables. At each slot $q$ of $X$ its value is
\begin{equation}\label{eq:mixed-window}
                C_{r_q}(g)/\Sigma_{l_q}(g),
        \qquad C_{m+1}=E,\quad \Sigma_0=0.
\end{equation}
In fact the independent incoming rows span exactly the coefficients
of the incoming subvalues and the outgoing columns test membership in
their $D$-cores. These calculations hold simultaneously at all
slots by independence. Composition guarantees
$\Sigma_{l_q}\subseteq C_{r_q}$. The resulting spaces and maps are
$D$-linear, although we continue to take subfunctors in $s$-spaces.
In particular the nonzero values on the list above are the entire
carriers and occur precisely under the following conditions
\[
 \begin{array}{c|c}
     Y_t & l_q<t\le r_q\\
     Z_{ab} & l_q<a<b\le r_q .
 \end{array}
\]
All maps are induced on these subquotients by the original maps.

\begin{lemma}\label{lem:mixed-short}
For fixed $Z_{ab}$ at most one slot of any matched type survives
in $R(Z_{ab},-)$, and no slot of a triple survives. If the functor
is nonzero, then $b-a\le 2$.
\end{lemma}

\begin{proof}
We give the two tests of \cite[Lemmas~5.10--5.11]{Tang}. Fix an
unmatched type $i$. Call $q$ exceptional for $i$ if neither
direction between $i$ and $q$ occurs. Take $n=1$ in UP and $n=2$
in DOWN. Then $W_i^n\simeq D^2$ and $l_i n^2=2d$.

If two slots of the same type were exceptional, take this type
once, $i$ with multiplicity $n$, and all maps from $D^2$ supported
in those two slots and $W_i^n$. Projecting an isomorphism to the
selected rows gives the action of $\GL_n(L_i)$ and a matched
matrix with a common invertible scalar on the diagonal and one
arbitrary shear. These matched matrices form a group, although the
projection need not be multiplicative. Hence isomorphic maps lie in
one orbit of the product of this group with $\GL_n(L_i)$ and the
source group $\GL_2(D)$. This upper estimate
for the group dimension is already equal to the parameter dimension
\[
           l_i n^2+2d+4d=2(n f_i+2d).
\]
The common $s$-scalars act trivially, contradicting (NF).

If one slot $q$ of a triple were exceptional, take the triple
twice and $i$ as above. Take the graph of a fixed identification
of $W_i^n$ with the doubled slot $q$, in direct sum with a freely
chosen $D$-line in each of the other two doubled slots. On a graph
vector, projection back to the graph coordinates shows that the
matched head must equal the unmatched action under this
identification. On a vector in one of the lines, projection to
that same slot shows that this head must carry the line to the
corresponding target line. Hence the pairs of lines of isomorphic
objects lie in one orbit of $\GL_n(L_i)$, acting on both doubled
slots through the identification. The two lines vary in dimension $2d$,
equal to $l_i n^2$, and again scalars are lost. This is impossible.

Every surviving slot for $Z_{ab}$ is exceptional for each
$i\in[a,b)$. This proves the first assertions. The matched corner
acts there by the whole field $D$ and its radical acts by zero.
If $b-a\ge 3$, then $Z_{a+1,b-1}$ is admissible and survives at
the same slot. There are no maps between these two objects in
either direction. At $a$ the outer subvalue has full support and the
inner one is zero. At $b-1$ the inner subvalue is full and the outer
one has zero core. Let $X$ be the matched type of this slot. By the
first assertion, applied to both objects, no other slot of $X$
survives for either of them, so $\End(X)$ acts on $R(g,X)$ through
$D$ for every sum $g$ of the two types. On such sums $g$ every
$D$-subspace of $R(g,X)$ can be extended by the
sum of its images. This gives (NF) for the subspace problem on
the two types by Lemma~\ref{lem:sandwich}, and splitting kernels
gives (NF) for maps. Thus the two types with the functor $R(-,X)$
form another instance of the setting of
Theorem~\ref{thm:subspace}, over the same field $D$. Both have $\nu=2$
relative to $D$, since their fibres and corner fields are
$(D^2,F)$ in UP or $(D,L)$ in DOWN. This contradicts
Proposition~\ref{prop:slots}\textup{(i)}.
\end{proof}

Now apply Lemma~\ref{lem:mixed-images} to $R$ on
$\mathcal G\times\mathcal B$. We may study lower objects
$X\in\mathcal B$ and subfunctors of
$H_X=R(-,X)$ on $\mathcal G$. In particular (NF) holds for
each fixed $X$. In place of the duality of
\cite[Lemma~5.12]{Tang}, keep the covariant functor and relabel
the objects. Replace the gate index $t$ by $m+2-t$, the interval
$[a,b)$ by $[m+2-b,m+2-a)$ and the range $(l_q,r_q]$ by
$(m+1-r_q,m+1-l_q]$. In these new indices the survival conditions
have exactly the same form. Segment fields and kinds move with
their indices.

Here are all nonzero map spaces, given on the original $D$-carriers
with their new labels.
\[
\begin{array}{lll}
  \text{map} & \text{condition} & \text{space}\\ \hline
  Y_c\to Y_a & c\le a & D\\
  Y_t\to Z_{ab} & t\le a & \text{all columns}\\
  Z_{ab}\to Y_t & b\le t & \text{all rows}\\
  Z_{ce}\to Z_{ab} & c\le a<e\le b & S\\
  Z_{ce}\to Z_{ab} & e\le a & \text{all matrices}.
\end{array}
\]
Indeed, in the original order a source subvalue becoming nonzero
before the target kills a map by full support. A source becoming
full before the target kills it by the zero core. Otherwise the
only restriction is preservation of a shared proper subvalue, giving
$S$ by \eqref{eq:mixed-regular} or by preservation of $L$.
In the last row every rank-one map factors through a gate with
index between $e$ and $a$.

Write $V_t=H_X(Y_t)$ and let $p_{ab}\colon V_a\to V_b$ for
$a\le b$ denote the map given by $1$ between gates. At each old
slot it is the identity when both indices are in the range,
and zero otherwise. These maps compose along the order. Prescribe
the gate subvalues $\Theta_t\subseteq V_t$ successively, starting with
$t=1$. After the first $t$ choices the next datum is an arbitrary
$D$-subspace of
\[
                       V_{t+1}/p_{t,t+1}\Theta_t .
\]
All earlier images are contained in the displayed denominator,
and no maps go back to the earlier gates. The first choice uses
$V_1$ itself. By Lemma~\ref{lem:sandwich} the possible choices
inherit (NF) at fixed earlier data. The initial lower category is
$\mathcal B$ and all its types have residue $D$. At each step
Theorem~\ref{thm:matched} gives finite type and again residue $D$
on every indecomposable, since any zero-fibre type also had that
residue before the step. Thus the entire gate category
$\mathcal C'$ of pairs $(X,(\Theta_t))$, with all preserving maps,
has a finite additive generator and the same residue property.
It is idempotent-complete since the images of a preserving
idempotent and of its complement split all the subvalues.

For a segment and a $D$-space $A$, put
\[
 T(A)=
 \begin{cases}
    F\otimes_D A & \text{in UP},\\
    \operatorname{Res}_{D/L}A & \text{in DOWN}.
 \end{cases}
\]
This is an exact functor to $S$-spaces. We record explicitly the
remaining functor on $\mathcal C'$, as in
\cite[Lemmas~5.13--5.15]{Tang}.

\begin{lemma}\label{lem:mixed-defect}
After prescribing all gates, the value at $Z_{ab}$ is $T(K_{ab})$,
where
\begin{equation}\label{eq:mixed-defect}
         K_{ab}=\frac{\Theta_b\cap\im p_{ab}}{p_{ab}\Theta_a}.
\end{equation}
For $c\le a<e\le b$ the map from $Z_{ce}$ to $Z_{ab}$
with coefficient $z\in S$ acts by $z$ times $T$ of the map
induced by $p_{eb}$. Disjoint intervals give zero maps.
\end{lemma}

\begin{proof}
Before taking the gate quotient, the columns from $Y_a$ give a
natural surjection
\[
                 T(V_a)\longrightarrow H_X(Z_{ab})
            \quad\text{with kernel } T(\ker p_{ab}).
\]
Indeed the map is evaluation on
$\mathcal G(Y_a,Z_{ab})\otimes_D V_a$. In UP identify the
space of columns with $F$ by $z\mapsto M(z)e_2$ for the second
standard vector $e_2$. In DOWN the columns are $D$ with its
$L$-action. These are identifications of $S$-$D$-bimodules.
The assertion follows slot by slot from \eqref{eq:mixed-window},
since a slot survives
at $Z_{ab}$ exactly when it survives at both ends. The columns
are morphisms of the upper category, so the surjection commutes
with every lower map. This identifies $H_X(Z_{ab})$ naturally
with $T(\im p_{ab})$ inside $T(V_b)$.

Every incoming gate map factors through $Y_a$ and every outgoing
one through $Y_b$. In the above identification the sum of the
images of prescribed subvalues is $T(p_{ab}\Theta_a)$. The rows to $Y_b$
read both $D$-coefficients in UP, and in DOWN test membership in
$\Theta_b$ under all $D$-multiples. Their common inverse image is
$T(\Theta_b\cap\im p_{ab})$. This proves \eqref{eq:mixed-defect}.
For overlapping intervals the matrix acts on each common slot
by its $S$-coefficient and survives from the first image to the
second exactly via $p_{eb}$. Indeed a range containing $c,e,b$
also contains $a$. The numerator is preserved by
$p_{eb}\Theta_e\subseteq \Theta_b$ and
$p_{eb}p_{ce}=p_{ab}p_{ca}$, and the latter identity together
with $p_{ca}\Theta_c\subseteq \Theta_a$ preserves the denominator. Disjoint
maps factor through sums of gates. All descriptions are natural
on sums and hence on the summands in $\mathcal C'$.
\end{proof}

\subsection{The intervals in the lower category}

By Lemma~\ref{lem:mixed-short} the remaining upper positions are
\[
       O_i=Z_{i,i+1},\qquad E_{i+1}=Z_{i,i+2}.
\]
Use zero spaces for missing $E$'s and for $E_1,E_{m+1}$. It
suffices to prescribe subspaces respecting the adjacent arrows of
\begin{equation}\label{eq:mixed-line}
       E_1\longrightarrow O_1\longrightarrow E_2
       \longrightarrow O_2\longrightarrow\cdots
       \longrightarrow O_m\longrightarrow E_{m+1}.
\end{equation}
Take the coefficient $1$ on each arrow between existing positions.
The only other possible nonzero maps are the $S$-multiples of
$E_i\to O_i\to E_{i+1}$, by the table and
Lemma~\ref{lem:mixed-defect}. Each composite
$O_i\to E_{i+1}\to O_{i+1}$ acts by zero through the gates.
In particular every path of three arrows acts by zero. Any further
relations hold already on the given spaces, so imposing stability
under the adjacent arrows suffices. We call the $O_i$ odd and
the $E_i$ even.

Consider first the diagram of $D$-spaces $K_{ab}$, before applying
$T$ in each segment. We give the interval argument of
\cite[Lemmas~5.16--5.17]{Tang}, keeping track of distinct types
with identical intervals.

\begin{lemma}\label{lem:mixed-interval}
Discard the types in $\mathcal C'$ on which the whole diagram is
zero and take the joint action image. Each remaining type is
supported on a single interval of at most three consecutive
positions of \eqref{eq:mixed-line}. There it has value $D$ with
identity arrows in suitable bases, and endomorphism field $D$.
Use inclusive endpoints for these intervals.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For different intervals $[a,b]$ and $[c,e]$, all maps from
      the first to the second are zero unless $c\le a\le e\le b$.
      In this case all common scalars on the intersection occur.
      Strict containment with both endpoints in the interior is
      impossible.
\item Distinct types with the same interval are totally ordered,
      with all scalar maps from later to earlier and zero maps
      in the reverse direction. There are at most two types for
      an interval of length two and at most one for length three,
      counting vertices. Multiplicities of the types are arbitrary.
\end{enumerate}
\end{lemma}

\begin{proof}
For an indecomposable $x$ of $\mathcal C'$ suppose
$r=\dim_D K_{ab}(x)>0$. Its endomorphisms have local image with
residue $D$ on this space. They preserve a complete $D$-flag with
their common residue on every diagonal. Indeed, on the nonzero
annihilator of the radical the residue acts, and each of its
operators differs from its scalar by a nilpotent operator, by
raising to a common Frobenius power over $s$. These differences
commute, so on successively taking kernels for a finite $s$-basis
one gets a nonzero common kernel. Take a $D$-line in it and
continue on the quotient. Thus the image dimension over $s$ is
at most
\[
                        d\bigl(1+r(r-1)/2\bigr).
\]
At this single upper position every $S$-subspace can be prescribed
and extended by the sum of its images. Taking subspaces of
dimension half the ambient $S$-dimension, rounded down, gives
parameter dimension $2d\lfloor r^2/4\rfloor$ in UP and
$dr^2/2$ in DOWN. For $r\ge2$ both are at least the displayed
bound, hence at least $\dim\Gamma$ for the group $\Gamma$ of units of
the image. The scalars $s^\times\subseteq\Gamma$ act trivially on
these subspaces, which by (NF) lie in finitely many
$\Gamma(s)$-orbits. This contradicts
Lemma~\ref{lem:stabilizer-bound} on an affine chart of the
Grassmannian.
For $r=1$ the action is just the residue, with the same
identification at all positions by pure inseparability.

Normalize every nonzero arrow to $1$ along each connected piece
of the support, using only the nonzero arrows for connectivity.
If there were at least two pieces, take $n$ copies of $x$ for
even $n$. In each of two pieces vary a half-dimensional
$S$-subspace independently, constant along the piece, and take
zero elsewhere. This is a subrepresentation by
\eqref{eq:mixed-line}. Each choice has parameter dimension
$dn^2/2$ over $s$, in either kind of segment. The same
$\GL_n(D)$ acts on both, again losing the scalars. This rules out
two pieces. The path relations bound the length of the one
remaining interval by three. Passing to the joint image is
legitimate since on every nonzero type the kernel lies in its
radical, and between distinct types every map is radical. The
kernel is therefore nilpotent with one bound at all multiplicities.
The functors $T$ are faithful, so the same kernel is obtained
before and after applying them. Every map in the image preserving
the subvalues lifts to a preserving map since preservation is tested
on these values. Thus (NF) passes to this image and decompositions
lift back through it.

Commutativity along the arrows forces a map to be constant on
the intersection and zero outside it. At the two boundaries it
forces a nonzero map $[a,b]\to[c,e]$ to satisfy
$c\le a\le e\le b$. A nonzero image fills the entire scalar
line by composition with the endomorphism field. At any shared
position one of the directions must occur. Otherwise the
single-position problem on the two types has values of $\nu$
equal to $2,2$ relative to $S$. Indeed $T(D)$ is the $F$-line
with corner $D$ in UP, and the $L$-space $D$ with corner $D$ in
DOWN. Lemma~\ref{lem:sandwich} gives (NF) for subspaces in that
problem, and splitting kernels gives (NF) for maps. Since $S/s$ is
finite purely inseparable, the problem is an instance of the setting
of Theorem~\ref{thm:subspace} with $S$ in place of $D$, and
Proposition~\ref{prop:slots}\textup{(i)}, applied in its faithful
image at this position, excludes it. This proves
\textup{(i)}. For two distinct types on the same interval,
opposite nonzero maps would have nonzero composite on the
interval, whereas their composite is radical. The unique
direction is transitive by composition, giving the order in
\textup{(ii)}.

Suppose $h$ distinct types have an interval of length $\ell$.
Take $N/h$ copies of each, with $N$ divisible by $h(\ell+1)$.
The block triangular group has dimension
$dN^2(1+1/h)/2$ over $s$. The subvalues give a flag of $\ell$ stages
in $T(D^N)$. Choose its $\ell+1$ successive differences, including
the last quotient, to have equal dimension. The dimension of
the flag variety is the sum of the pairwise products of these
differences times $[S:s]$, as is seen on its open matrix cell.
It is $dN^2\ell/(\ell+1)$, since the ambient dimension over $S$
is $N$ in UP and $2N$ in DOWN. By (NF) and the scalar loss,
\[
                     \frac1h+\frac{2}{\ell+1}>1 .
\]
For $\ell=2$ this gives $h\le2$ and for $\ell=3$ it gives $h=1$,
which are the counts in \textup{(ii)}.
\end{proof}

\subsection{Prescribing the odd subvalues}

Work now in the joint image of Lemma~\ref{lem:mixed-interval}.
The omitted zero types give only a finite list of summands.
If $i$ and $i+1$ lie in different segments, then $Z_{i,i+2}$ is
not admissible and $E_{i+1}$ is a zero space. Each type is
supported on consecutive positions of \eqref{eq:mixed-line} with
nonzero values, so no type meets two segments. Distinct segments
are therefore independent, since disjoint supports give zero maps
in the image.
Fix one segment with its field $S$. The only possible interval
of length three is $[E_i,E_{i+1}]$ with middle position $O_i$.
Thus a type contains at most one odd position.

Prescribe the subvalues at all odd positions. At this stage the
projections onto the sums of types meeting each particular $O_i$
and onto the types supported at individual even positions preserve
the subvalues. We keep all maps between these summands. In the group
meeting $O_i$, evaluation at $O_i$ identifies the group, with its
subvalue at $O_i$ forgotten, with $D$-spaces $V$ with an increasing flag
$0=F_0V\subseteq\cdots\subseteq F_hV=V$. To see this, order
the intervals by their endpoint pairs, both endpoints increasing,
and order equal intervals as in Lemma~\ref{lem:mixed-interval}.
There is no strict nesting. All these intervals meet, and at $O_i$
all matrices from a later grade to an earlier or equal grade
occur. Taking successive partial sums gives exactly the maps
preserving the flag. Evaluation is faithful since every scalar
map is detected there, and any flag is obtained by splitting its
successive quotients. The additional datum is a subvalue
$U\subseteq T(V)$ over $S$.

Let $H\subseteq V$ be the image from $E_i$ and $B\subseteq V$
the kernel towards $E_{i+1}$, on this group before applying $T$.
If there is a type on the entire interval $[E_i,E_{i+1}]$, denote
its unique grade by $t$. A type supported at $O_i$ alone would
be strictly inside it. All preceding grades then come from
$[E_i,O_i]$ and all following ones from $[O_i,E_{i+1}]$. Hence
\begin{equation}\label{eq:mixed-through}
                H=F_tV,\qquad B=F_{t-1}V.
\end{equation}
In the absence of a type on the entire interval one has
$H\subseteq B$, and both are flag stages.

The two remaining values of this group at $E_i$ and $E_{i+1}$
are, respectively,
\begin{equation}\label{eq:mixed-ports}
                  U\cap T(H),\qquad T(V)/(U+T(B)).
\end{equation}
Indeed at any even position we take the preimage of the following
odd subvalue modulo the image of the preceding one. The latter lies
in the former by the zero composite. In the group meeting $O_i$
the incoming map to $V$ identifies its source with $H$ and the
outgoing map identifies its target with $V/B$, proving the
formulas. A type supported at the even position alone retains its
entire value. All maps between distinct even positions act by zero
on these quotients since they factor through the prescribed odd
positions or vanish already. Thus the even subvalues on the quotients
may be chosen independently. We must still determine the common
action on them.

\begin{lemma}\label{lem:mixed-odd}
The category with all odd subvalues prescribed has finite type. The
endomorphism ring of each of its indecomposables is $D$ or $S$.
For the group at $O_i$ only one type can have both values in
\eqref{eq:mixed-ports} nonzero. It occurs precisely when there is
a grade $t$ as in \eqref{eq:mixed-through}. Its two values are
$S$-lines, and on $n$ copies the same full algebra $\Mat_n(S)$
acts on both.
\end{lemma}

\begin{proof}
We give the flag calculation of \cite[Lemma~5.18]{Tang}. For the
moment forget the flag on $V$. The one-position case of the two
quadratic flag decompositions gives three possibilities for a
summand. There is a zero subvalue on $D$, a full subvalue on $D$, and
a proper subvalue on a carrier $C$ as follows.
\[
\begin{array}{c|cc}
       & C & U\subset T(C)\\ \hline
 \mathrm{UP} & D^2 & F(1,u)^{\mathsf t}\\
 \mathrm{DOWN} & D & L
\end{array}
\]
In the order zero, proper, full, every forward $D$-matrix is
available. All reverse maps vanish by full support and zero
core of the proper subvalue. On the proper part the maps are the
matrices over $S$ by \eqref{eq:mixed-regular} in UP and by
preservation of the $L$-form in DOWN.

Transport the flag by the isomorphism just chosen. To split a
flag $(A_p)$ in $V_1\oplus V_2$ when all maps $V_1\to V_2$
are allowed, choose a basis adapted to the projected flag on
$V_1$. Lift its elements to $A_p$ at their first occurrence.
Their second coordinates give a single $D$-map $h$ with
\[
        A_p=\operatorname{graph}(h|_{\operatorname{pr}_1 A_p})
                  \oplus (A_p\cap V_2)
\]
for every $p$. Subtract $h$ by a shear. Use this first from the
zero part to the other two parts and then from the proper part
to the full part. These changes of coordinates preserve the subvalue
and split the transported flag simultaneously. The zero and full
parts now split into lines at individual grades with endomorphism
field $D$.

On the UP proper part the carrier is an $F$-space by
\eqref{eq:mixed-regular}, with a $D$-flag. By
Lemma~\ref{lem:quadratic-flag} it splits into $F$-lines. The
underlying $D$-plane of such a line enters either at one grade
or at two different grades through a $D$-line. Its endomorphism
field is $F$ in the first case and $D$ in the second, since a
scalar preserving a $D$-line belongs to $D$. On the DOWN proper
part the $D$-flag is in the scalar extension of an $L$-space with
all maps defined over $L$. Lemma~\ref{lem:mixed-extended-flag}
gives a line entering at one grade or a plane entering at two
grades through $D(1,u)^{\mathsf t}$. The fields are $L$ and $D$
respectively, the latter by \eqref{eq:mixed-regular} for
$L\subset D$. These lists are finite, and every stated field is
the whole endomorphism ring by faithfulness of evaluation at
$O_i$. Types supported at a single even position keep their
field $D$.

Consider the proper parts in this list. In UP, $F(1,u)^{\mathsf t}$
meets the extension of any $D$-line in $D^2$ trivially and the
two lines span $F^2$, since $u\notin D$. For a two-grade DOWN
summand one has
\[
 L^2\cap D(1,u)^{\mathsf t}=0,\qquad
 L^2+D(1,u)^{\mathsf t}=D^2
\]
by $u\notin L$ and dimensions over $L$. Hence a nonzero left
value in \eqref{eq:mixed-ports} requires all the entry grades
to lie in $H$, and a nonzero right value requires $B$ to be
zero on the summand. These statements hold directly for the
one-grade cases. A zero subvalue has zero left value and a full
subvalue has zero right value. Thus both values can survive only in
\eqref{eq:mixed-through}, on the one-grade proper summand at
grade $t$. We call this summand a \emph{link}; \cite[Lemma~5.18]{Tang}
calls it a bridge.

For a link the inclusion $\iota\colon S\to T(C)$ of the subvalue
and a quotient map $q\colon T(C)\to S$ with kernel $\im\iota$
may be chosen as
\begin{equation}\label{eq:mixed-bridge}
\begin{array}{c|cc}
 & \iota & q\\ \hline
 \mathrm{UP} & (1,u)^{\mathsf t} & (u,1)\\
 \mathrm{DOWN} & L\hookrightarrow D & x+uy\longmapsto y
                    \quad(x,y\in L).
\end{array}
\end{equation}
In UP, $q\iota=0$ in characteristic two and
\[
           M(z)\iota=\iota z,\qquad q M(z)=zq .
\]
In DOWN each $L$-scalar acts identically on the two coordinates
in the basis $1,u$. Applied entry by entry, these identities give
the same full matrix action on the two values for any multiplicity.
\end{proof}

\subsection{Simultaneous decomposition at the even positions}

Write $W_j$ in this subsection for the residual functor at $E_j$
after the odd subvalues have been prescribed. In a fixed decomposition
of the object with odd subvalues, denote by $R_j$ the sum of links at
$O_j$, by $L'_j$ the sum of links at $O_{j-1}$, and by $P_j$
the sum of all indecomposables whose only nonzero residual value
is at $E_j$. Missing sums are zero. At this position the whole
residual space is
\[
                     W_jR_j\oplus W_jP_j\oplus W_jL'_j.
\]
In particular $R_j$ occurs again as $L'_{j+1}$. We need maps
whose induced actions can be chosen at one position without
changing the other. The next lemma is the lifting step in
\cite[Lemma~5.19]{Tang}.

\begin{lemma}\label{lem:mixed-lifts}
On each of the following three pairs the functor $W_j$ maps the
space of morphisms of objects with odd subvalues onto the full $S$-space
of linear maps between their values
\[
          R_j\longrightarrow P_j,\qquad
          P_j\longrightarrow L'_j,\qquad
          R_j\longrightarrow L'_j .
\]
Every such morphism acts by zero under $W_k$ for $k\ne j$.
\end{lemma}

\begin{proof}
For any $D$-space $A$ there are two bijections
\begin{align*}
  \Hom_D(C,A)&\longrightarrow\Hom_S(S,T(A)),
                & f&\longmapsto T(f)\iota,\\
  \Hom_D(A,C)&\longrightarrow\Hom_S(T(A),S),
                & f&\longmapsto qT(f).
\end{align*}
In UP the column $x+uy$ lifts to $[x\ \ y]$ and the row
$\alpha+u\beta$ to the matrix with rows $\beta,\alpha$.
In DOWN the first bijection is evaluation at $1$. For the
second, choose coordinates on $A$ and write an $L$-functional
as $x+uy\mapsto A_0x+A_1y$ for $L$-rows $A_0,A_1$. The
$D$-row $A_1+uA_0$ gives exactly that functional after taking
the coefficient of $u$, since $u^2\in L$. These formulas also
give uniqueness.

First consider a link and a summand of $P_j$ in the same
odd group. In the group at $O_j$ the summand has nonzero left
value. Every entry grade is at most $t$ and its residual value
is the subvalue $U$ itself, by the proof of
Lemma~\ref{lem:mixed-odd}. Compose the desired map into $U$
with $U\hookrightarrow T(V)$ and lift by the first bijection.
This preserves the subvalue and sends the link at $t$ into $F_tV$,
so it preserves the flag. In the group at $O_{j-1}$ the summand
has nonzero right value. Every entry grade is at least $t$ and
the value is $T(V)/U$. Precompose the desired map to the link
with $T(V)\to T(V)/U$ and apply the second bijection. The lift
preserves the flag and sends the subvalue into $\ker q=\im\iota$.
This treats also the two-grade DOWN summands.

For distinct odd groups the contributing intervals on the right
start at $E_j$ and those on the left end there. By
Lemma~\ref{lem:mixed-interval} every ambient $D$-matrix from
right to left on this one coordinate occurs, and it vanishes at
both odd positions. The same holds from the right to a type at
$E_j$ alone and from such a type to the left. Thus the odd subvalues
are preserved. If the source is a link and the target value a
quotient, lift the desired $S$-map first to the ambient target
and use the first bijection. If the target is a link and the
source value a subspace, extend the $S$-map first to the ambient
source and use the second bijection. In particular between two
links an UP matrix $A+uB$ is realized by
\[
             q\begin{pmatrix}0&0\\ A&B\end{pmatrix}\iota=A+uB
\]
with \eqref{eq:mixed-bridge} understood entrywise. In DOWN the
matrix $A$ over $L$ is realized by $uA$.

All these maps can be assembled independently by the inclusions
and projections of the chosen summands. For each pair the sets
of nonzero \emph{residual} positions of the source and target
intersect only at $E_j$. This proves the vanishing assertion
even if a lift acts on some other coordinate before taking the
quotients.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subspace}]
We now split the even subvalues, as in
\cite[Proposition~5.20]{Tang}. At $E_j$ project its residual
subvalue onto $W_jR_j$ and take an $S$-linear section on the image.
The other two components of the section extend to a map on
$W_jR_j$ with values in $W_jP_j\oplus W_jL'_j$. Lift it by
Lemma~\ref{lem:mixed-lifts}. Inside the object with odd subvalues let
$h$ be the composite of projection onto $R_j$, the lift and
inclusion of $P_j\oplus L'_j$. Then $h^2=0$, so $1-h$ is a
unit with inverse $1+h$. It splits the subvalue into its projection
on the first group and its intersection with the last two.
Proceed in the same way from $P_j$ to $L'_j$ to separate the
last two groups.

Both units induce the identity at every other residual position.
After processing all positions, the projections onto each whole
link sum, each $P_j$, and the remaining zero-value summands
therefore preserve every residual subvalue. They already preserve
the odd subvalues. By Lemma~\ref{lem:sandwich} the original even
subvalues are the full inverse images of the residual ones in the
upper bounds, so the same projections preserve them as well.
Conjugation by the product of the units gives a complete
orthogonal system of idempotents on the initial object with its subvalues.

The summands with no residual value are accounted for by
Lemma~\ref{lem:mixed-odd}. On $n$ copies of one link there
remain two subspaces of $S^n$ under the same full matrix action.
Split off their intersection, a complement in each subspace,
and a complement of their sum. Splitting each part into lines
gives just four line types, with all projections realized by
link endomorphisms.

On the full additive category of types contributing only at
$E_j$ we have the single functor $W_j$ to $S$-spaces. Each
indecomposable has endomorphism field $D$ or $S$ acting
faithfully on its nonzero value. In the terms of
Section~\ref{sec:slots} with $S$ in place of $D$,
a type with field $S$ is matched. A type with field $D$ is DOWN
there in an UP segment, where $D\subsetneq F=S$, and UP there in a
DOWN segment, where $S=L\subsetneq D$. For a fixed lower object,
prescribe an arbitrary subspace there, put zero residual subvalues
elsewhere and take inverse images, retaining the fixed odd
subvalues. The earlier lower object is fixed and any isomorphism
of the reconstructed objects preserves those odd subvalues. It
therefore induces the required isomorphism at $W_j$. This gives
(NF) for the subspaces, hence also for maps by splitting their
kernels. Since $S/s$ is finite purely inseparable,
Theorem~\ref{thm:division} with $S$ in place of $D$ now applies and
gives finite type
for each such group.

There are finitely many positions and the lists just obtained
generate every object by finite sums. The joint action image
in Lemma~\ref{lem:mixed-interval} lifts these decompositions by
fullness and nilpotence of its kernel, with the zero-value
types restored separately. Undo the gate prescription by inverse
images, use Lemma~\ref{lem:mixed-images} for $R$, and undo the
unmatched prescription by inverse images. A final use of
Lemma~\ref{lem:mixed-images} for $V(X)\otimes_D U^*$ restores
the original maps, including the finite lists of pure types.
Restoring the initial action kernel and zero fibres gives the
assertion for the original category $\mathcal C$ of
Theorem~\ref{thm:subspace}.
\end{proof}

%% file: verification.tex
\section{Scope of verification}\label{sec:verification}

This appendix records which parts of the paper have been checked by
the proof assistant Lean~4, which parts were read independently, and
which were checked by computation. The formal development follows an
earlier version of the proof of Theorem~\ref{thm:count}. It is not a
verification of the present paper as written.

\subsection*{The formal development}

The development consists of the files
\texttt{BrauerThrall/BT3*.lean} of the repository~\cite{Repo},
checked with Lean version 4.36.0 and Mathlib at commit
\texttt{fc4f59e5}. The type checks, axiom reports and kernel replays
described below were run on December 12, 2026, on the same files in an
internal repository, where the top-level namespace and module prefix
was \texttt{LiftingProblem}. The published files differ from those
only by the renaming of this prefix to \texttt{BrauerThrall}. On
December 20, 2026 the published files were built again and the axioms
of the theorems listed below were reported again, with the same
results; the kernel replays were not repeated. The published
repository adds a build configuration and a file \texttt{Check.lean}
that prints these axioms. Unqualified names below
lie in the namespace \texttt{BrauerThrall.BT3}. The prefixes
\texttt{Triple}, \texttt{Double}, \texttt{Split}, \texttt{Descent} and
\texttt{FinitePart} name parts of the development and have no
mathematical meaning.

The field $k$, the algebra $A$, the modules and the index sets are
taken in one arbitrary universe. The algebra is a ring with a
$k$-algebra structure, finite-dimensional over $k$, and right modules
are encoded as modules over $A^{\rm op}$. A module is indecomposable
if it is nonzero and has no complementary pair of nonzero submodules.
The definitions used in the statements are the following.
\begin{itemize}
\item \texttt{RepInfinite k A}: there is a sequence of finite-dimensional
indecomposable $A$-modules, pairwise nonisomorphic. In ZFC this is
infinite representation type.
\item \texttt{Triple.Maximum k A $\iota$}, for an infinite type
$\iota$ with $\kappa=|\iota|$: there are pairwise nonisomorphic
indecomposable $A$-modules of dimension $\kappa$, indexed by the
functions $\iota\to k$; the set of these functions has cardinality
$|k|^\kappa$; and every family of pairwise nonisomorphic $A$-modules
of dimension $\kappa$ is indexed by a set of cardinality at most
$|k|^\kappa$.
\item \texttt{Large k A}: for every cardinal $\mu$ there is an
indecomposable $A$-module whose dimension and underlying cardinality
both exceed $\mu$.
\item \texttt{General k}: for every $A$ with \texttt{RepInfinite k A}
and every infinite $\iota$, both \texttt{Triple.Maximum k A $\iota$}
and \texttt{Triple.Maximum k A$^{\rm op}$ $\iota$} hold, as do
\texttt{Large k A} and \texttt{Large k A$^{\rm op}$}.
\item \texttt{LayerStep S}: every finite-dimensional $S$-algebra
satisfying \texttt{RepInfinite} has infinitely many pairwise
nonisomorphic indecomposables of one finite dimension. This is the
contrapositive of Theorem~\ref{thm:layer} for $s=S$.
\end{itemize}
Thus \texttt{General k} is Theorem~\ref{thm:count} over $k$, together
with the existence of indecomposables of arbitrarily large dimension
and cardinality on both sides.

\subsection*{Statements checked}

The development proves the following theorems.
\begin{enumerate}
\item \texttt{general\_perfect}:
\texttt{General k} for every perfect field $k$. The proof applies
(vii) below to an algebraic closure of $k$, so
Appendices~\ref{sec:finite}--\ref{sec:mixed} are not used. Its special
cases for fields of characteristic zero and for finite fields are
stated as
\texttt{general\_\allowbreak charZero}
and
\texttt{general\_\allowbreak finite}.
\item \texttt{of\_layer}: for
every field $k$ and every separable algebraic extension $E/k$, if
$E\tens A$ has infinitely many pairwise nonisomorphic indecomposables
of one finite dimension, then the conclusions of \texttt{General k}
hold for $A$.
\item \texttt{general\_\allowbreak of\_\allowbreak sepClosed\_layers}:
for every field $k$, if \texttt{LayerStep S} holds for every separably
closed field $S$, then \texttt{General k}.
\item \texttt{general\_\allowbreak of\_\allowbreak imperfect\_layers}:
the same with the hypothesis required only for infinite, non-perfect,
separably closed fields $S$.
\item \texttt{general\_\allowbreak of\_walk}:
\texttt{General k} for every field $k$, assuming the statement
\texttt{FinitePart.\allowbreak Extension.\allowbreak WalkStep S} for
every infinite, non-perfect, separably closed field $S$. This
conditional theorem is formalized, but its hypothesis does not
correspond to any numbered result of this paper.
\item \texttt{parameterStep}:
for a separable algebraic extension $E/k$, if $E\tens A$ has infinitely
many pairwise nonisomorphic indecomposables of one finite dimension,
there is a homomorphism of $k$-algebras $A\to\Mat_n(\KK)$, $n\ge1$,
defining a moving module, together with further conditions on its
matrices.
\item \texttt{closed\_layer}:
\texttt{LayerStep S} for every algebraically closed field $S$.
\item \texttt{Split.\allowbreak maximum}:
for every field $k$ and every commutative $A$ such that each maximal
ideal is the kernel of a $k$-algebra map $A\to k$, if $A$ has infinite
representation type, then \texttt{Triple.Maximum k A $\iota$} for
every infinite $\iota$. The theorem
\texttt{Double.\allowbreak maximum\_\allowbreak of\_quotient}
gives the same conclusion for every $A$ admitting a surjective
$k$-algebra map onto $k[X,Y]/(X,Y)^2$.
\end{enumerate}
In addition,
\texttt{Descent.\allowbreak infinite}
states that infinite representation type passes from $A$ to
$E\tens A$ for every field extension $E/k$.

Lean reports that none of these theorems depends on an unproved
placeholder. Besides the three standard axioms of Lean, they depend on
the following axioms, each of which states a consequence of a theorem
from the literature. The proofs of these statements are outside what
Lean checked.
\begin{itemize}
\item \texttt{Literature.\allowbreak bt2\_closed}:
if $k$ is algebraically closed and $A$ has infinite representation
type, there are an integer $d$ and pairwise nonisomorphic
indecomposables $X_a$ of dimension $d$, indexed by $a\in k$. This is
\cite[Theorem 6(i)]{Bongartz} applied to the one-dimensional modules
$k[T]/(T-a)$. Part (ii) of that theorem is not used.
\item \texttt{Triple.\allowbreak Literature.\allowbreak corner\_five}:
for every infinite set $I$ there are five subspaces of $k^{(I)}$ such
that every nonzero $k$-linear endomorphism preserving all five is a
scalar multiple of the identity. This is the case of
\cite[p.~56, Proposition]{Corner} with ring and module equal to $k$
and both auxiliary sets empty.
\item \texttt{FinitePart.\allowbreak Literature.\allowbreak wide\_projectives}:
if $A$ has only finitely many isomorphism classes of bricks, then
every object of a full subcategory of finite modules closed under
isomorphisms, extensions, kernels and cokernels is a quotient of an
object of that subcategory which is projective relative to the
surjections in it. It combines \cite[Theorem~4.2]{DIJ}, by which
finitely many bricks means $\tau$-tilting finite, with
\cite[Theorem~0.1]{BM}, by which every wide subcategory of a
$\tau$-tilting finite algebra is equivalent to the category of finite
modules over a finite-dimensional algebra. Both are stated over an
arbitrary field; \cite{DIJ} uses right modules and \cite{BM} left
modules, so one of them is applied to $A^{\rm op}$.
\end{itemize}
Theorem (vi) and \texttt{Descent.infinite} use no further axioms.
Theorems (ii), (iii) and (viii) use \texttt{corner\_five} only, (vii)
uses \texttt{bt2\_closed} only, (i) and (iv) use both, and (v) uses
all three. The modules added in each of these runs were replayed with
the kernel checker \texttt{leanchecker}. Mathlib was not replayed.

\begin{table}[!ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}
 >{\raggedright\arraybackslash}p{0.24\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
result & declaration & correspondence\\
\midrule
Theorem~\ref{thm:count} & (i) & weaker: $k$ perfect\\
 & (ii)--(iv) & weaker: assumes the hypothesis of
 Proposition~\ref{prop:parameter}, or Theorem~\ref{thm:layer} for all
 or for the non-perfect separably closed fields\\
 & (viii) & weaker: commutative split algebras\\
Theorem~\ref{thm:finiteinput} & (vii), (vi),
 \texttt{Descent.infinite} & composite, for perfect $k$; none for
 other $k$\\
Proposition~\ref{prop:parameter} & (vi) & weaker: indecomposables
 in the hypothesis, $s/k$ algebraic\\
Theorem~\ref{thm:layer} & (vii) & cited, for algebraically closed
 $s$; none for other $s$\\
Theorem~\ref{thm:subspace}, Appendices
 \ref{sec:slots}--\ref{sec:mixed} & --- & none; some steps are
 formalized (see below)\\
Corollary~\ref{cor:simson} & --- & none\\
Theorems~\ref{thm:sums}, \ref{thm:powers}, \ref{thm:local} & --- & none\\
Remark~\ref{rem:kaplansky} & --- & none\\
Theorems~\ref{thm:jets}, \ref{thm:perfect}, \ref{thm:uniform},
 \ref{thm:uniform-perfect}, Corollaries~\ref{cor:endol},
 \ref{cor:generic} & --- & none\\
Proposition~\ref{prop:square-zero} & \texttt{Double.\allowbreak
 maximum\_\allowbreak of\_quotient} & partial: the number of
 indecomposables only, not the endomorphism rings\\
Other results of Section~\ref{sec:questions} & --- & none\\
\bottomrule
\end{tabularx}
\caption{Numbered results and the declarations of the formal
development. \emph{Weaker}: a declaration states the result under an
additional hypothesis or for a subclass. \emph{Partial}: a declaration
states part of the conclusion. \emph{Composite}: the result
follows by combining the listed declarations; no single declaration
states it. \emph{Cited}: a declaration obtains the result from an
axiom stating a theorem from the literature.}\label{tab:lean}
\end{table}

\subsection*{Steps formalized without a numbered result}

For infinite, non-perfect, separably closed fields the development
also proves, in its own encoding and under the hypothesis of finitely
many isomorphism classes in each dimension, a sequence of reductions
in an earlier arrangement of the argument of
Appendices~\ref{sec:finite} and~\ref{sec:slots}: a bound on bricks,
the reduction to two subcategories of finite type and to a subspace
problem over one new object, the description of the action on one
indecomposable, and the exclusion of admissible cyclic walks and of
admissible walks between triples, as in Lemma~\ref{lem:slot-walks}.
What remains is the hypothesis \texttt{WalkStep} of (v). These steps
are not counted as a verification of any numbered result, and their
correspondence with the present appendices has not been checked
statement by statement.

\subsection*{Differences from the text}

The moving module of Proposition~\ref{prop:parameter} is obtained from
an ultraproduct over a non-principal ultrafilter on $\mathbb N$ and a
separating transcendence basis of the field generated by the matrix
entries, not from a minimal closed subset of the representation
scheme.

\subsection*{What is not claimed}

The Lean theorems quantify over one universe; cardinals outside it
are not covered. Infinite representation type enters through
\texttt{RepInfinite}, a sequence of pairwise nonisomorphic modules.
The correspondence between the Lean definitions and the statements of
this paper has not been checked independently.
Theorem~\ref{thm:count} over a non-perfect field is formalized only
under one of the hypotheses of (ii)--(v). None of these hypotheses has
been proved in Lean.

\subsection*{Independent reading}

The readings below are not formal verification, and no human referee
has read the proofs. Each reading was done once, by an instance of a
large language model that had not taken part in writing the text it
read and had no access to the conversations in which that text was
written. Each reading concerned the text as it stood on the date
given. The readers recorded their findings; each finding was then
either incorporated into the text or rejected or deferred, with the
reason recorded.
\begin{itemize}
\item On December 16, 2026, every proof in
Appendices~\ref{sec:finite}--\ref{sec:mixed} and the proof of
Theorem~\ref{thm:finiteinput} were read by instances of Claude, one
appendix per reader, with attention to separably closed fields that
are not perfect. The statements cited from \cite{Tang}, \cite{Stacks}
and \cite{Bongartz} there were compared with the sources. After the
findings had been incorporated, the changed passages of these
appendices were read on December 17, 2026.
\item On December 17, 2026, an instance of Claude read all of
Section~\ref{sec:questions} except Lemma~\ref{lem:torsion-pid}, the
statement and proof of Theorem~\ref{thm:uniform}, the upper bound in
the proof of Theorem~\ref{thm:count}, and the opening paragraph of
Section~\ref{sec:local} together with the proof that the ring $S$ of
Section~\ref{sec:local-coeff} is Henselian.
\item On December 17, 2026, an instance of Claude read the abstract,
the explanatory text of the introduction and the comparison table
sentence by sentence against the body, together with
Lemma~\ref{lem:torsion-pid}, part~(ii) of
Corollary~\ref{cor:torsion}, Corollary~\ref{cor:generic} and
Remark~\ref{rem:kaplansky}.
\item On December 17, 2026, each of the 105 citations then in the
text was compared with the record of its source. The statement taken
from \cite[\S1, p.~164]{DGOP} was compared with the source on that
date. For \cite{Roi68}, \cite{Aus74}, \cite{Aus76}, \cite{Bau85},
\cite{Bon85}, \cite{RT75}, \cite{Rin79}, \cite{Smalo} and \cite{GS}
the original was not read; the statements cited from them were
compared only with their descriptions in other papers.
\item On December 15, 2026, instances of GPT-6.3 Astra read the
following proofs in versions of the text that preceded the present
one: Theorems~\ref{thm:local} and~\ref{thm:jets}, from the existence
of a moving module of least dimension and
Propositions~\ref{prop:factor} and~\ref{prop:polynomial};
Theorem~\ref{thm:perfect}, from the infinite representation type of
$A_{\bar k}$, with the statements of \cite{Eno} used there compared
with the source; Theorem~\ref{thm:uniform-perfect}; and
Theorems~\ref{thm:sums} and~\ref{thm:powers} in an earlier
formulation, from the existence of a moving module.
\item On December 12, 2026, instances of GPT-6.3 Astra read, in an
earlier arrangement of the argument, the deduction of
Theorem~\ref{thm:count} from Theorem~\ref{thm:layer}, and
Theorem~\ref{thm:subspace}, in three parts.
\item On December 17, 2026, after the revision that followed these
readings, instances of Claude compared the text before and after the
revision and read every changed passage. The changes include the
abstract and the introduction, the explanations added to proofs,
Corollary~\ref{cor:simson}, the terminology of
Appendix~\ref{sec:finite}, Table~\ref{tab:lean}, and the renamed terms
and symbols.
\end{itemize}

\subsection*{Computations}

Some identities used in Appendices~\ref{sec:slots}
and~\ref{sec:mixed} were tested by computer on examples, with Python
and SymPy; the versions were not recorded. In
$\mathbb Q[x,y]/(x^M,y^N)$, the ideal memberships of
Lemma~\ref{lem:strict-multiples} were tested for the nine cases
$M,N\le3$, $1\le a<M$, $1\le b<N$, with random units; the only failure,
$(M,N,a,b)=(3,3,1,1)$, is the case treated separately in its proof.
The matrix identities of size $3$ in Lemma~\ref{lem:slot-cross} were
checked symbolically. Identities in characteristic $2$ used in
Appendix~\ref{sec:mixed} were tested on random elements of
$\FF_2[t]$, and the two inequalities between dimensions in the proof
of Lemma~\ref{lem:mixed-interval} were checked for $2\le r\le59$. For
Appendix~\ref{sec:covers}, the unit forms of two small configurations
were evaluated, with Python and NumPy, on all vectors with entries at
most $3$, and the maximal root of $E_8$, with largest coordinate $6$,
was checked.

%% file: references.tex
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
The finite argument in the appendices owes its structure and many of
its proofs to Qiyue Tang's preprint~\cite{Tang}. This manuscript was
prepared and checked with substantial AI assistance; the scope of
machine verification, independent reading and computation is described
in Appendix~\ref{sec:verification}.

\phantomsection